\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,array,booktabs,enumitem,microtype}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\hypersetup{
  pdftitle={Exact Denominators and Persistent Stringy Hodge Negativity for Weighted Brieskorn-Pham-Dais Completions},
  pdfauthor={Taejun Kim}
}

\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\GGm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\HS}{\mathcal{H}_{\mathrm{st}}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\hst}{h_{\mathrm{st}}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Sing}{\operatorname{Sing}}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\diag}{\mathrm{diag}}

\newcommand{\tot}{\mathrm{tot}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Redge}{\mathcal{R}_{\mathrm{edge}}}

\title[Weighted Brieskorn--Pham--Dais Completions]{Exact Denominators and Persistent Stringy Hodge Negativity\\
for Weighted Brieskorn--Pham--Dais Completions}
\author{Taejun Kim}
\date{15 December 2026}

\subjclass[2020]{14E18, 14J17, 14M25, 14C30, 32S35}
\keywords{Stringy Hodge numbers, weighted Brieskorn--Pham--Dais completions, reduced bivariate denominator, toroidal resolution, Gysin homology}

\providecommand{\ev}{\operatorname{ev}}
\providecommand{\res}{\operatorname{res}}
\begin{document}

\begin{abstract}
We study weighted Brieskorn--Pham--Dais completions with log discrepancy
\(A\ge 2\) and auxiliary complete intersection of positive geometric
genus. We prove that the stringy \(E\)-function has reduced bivariate
denominator \([A]_{uv}=1+uv+\cdots+(uv)^{A-1}\).
A smooth connected projective factor clears this denominator if and
only if its Hodge polynomial is divisible by \([A]_{uv}\). For every
such factor, all nonzero coefficients in the two outermost bands of
the stringy Hodge polynomial of the product are negative. The minimum
dimension of a clearing factor is \(A-1\), attained by \(\PP^{A-1}\).
For a two-weight family we construct an explicit projective toroidal
resolution and determine sharp dimension bounds for products with
negative stringy Hodge numbers.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:intro}

Taking a product with a smooth projective variety can turn a rational
stringy invariant into a polynomial. A further product can even remove
all negative stringy Hodge numbers. We give a geometric condition
under which negativity persists for every factor that clears the
denominator. Under this hypothesis, the terms of largest absolute
Hodge offset in the numerator detect every pole and determine the signs in
the outermost bands after multiplication.

\subsection{Conventions and main results}
\label{subsec:main-results}

We work over \(\CC\). Write \(t:=uv\),
\([k]_z:=\sum_{j=0}^{k-1}z^j\) for \(k\in\ZZ_{\ge 0}\) (with \([0]_z:=0\)),
and \([k]:=[k]_t\). For a complex algebraic variety \(V\), let
\(E(V;u,v)=\sum_{p,q}e^{p,q}(V)u^p v^q\in\ZZ[u,v]\) denote its compactly
supported Hodge--Deligne polynomial and set
\begin{equation}\label{eq:H-norm}
  \HH(V;u,v):=E(V;-u,-v).
\end{equation}
The invariant \(\HH\) is additive under stratification by locally closed
subvarieties and multiplicative on products, with \(\HH(\AAsp^1)=t\). It agrees
with the ordinary Hodge polynomial
\(\sum_{p,q}h^{p,q}(V)u^p v^q\in\ZZ_{\ge 0}[u,v]\) when \(V\) is projective with at most finite quotient
singularities, in particular when \(V\) is smooth and projective.

Let \(Y\) be a normal irreducible projective variety of dimension \(N\)
with Gorenstein canonical singularities. By a
\emph{projective complete exceptional-SNC resolution} \(f\colon M\to Y\) we mean a
projective birational morphism from a smooth variety \(M\) that is an
isomorphism over \(Y_{\reg}\) and whose reduced exceptional locus
\(E=\bigcup_{i=1}^{s}E_i\) is a simple normal crossings divisor. Write
\(K_M - f^*K_Y = \sum_{i=1}^{s}\delta_i E_i\), with discrepancies
\(\delta_i\in\ZZ_{\ge 0}\) and \emph{log discrepancies}
\(\lambda_i:=\delta_i+1\in\ZZ_{\ge 1}\). Batyrev~\cite[Definition~3.1,
Theorem~3.4]{Bat98} defined the resolution-independent
\emph{stringy \(E\)-function}
\[
  \Est(Y;u,v)
  :=\sum_{J\subseteq\{1,\dots,s\}}
    E(E_J^\circ;u,v)\prod_{j\in J}\frac{uv-1}{(uv)^{\lambda_j}-1}
  \in\QQ(u,v),
\]
where \(E_J:=\bigcap_{j\in J}E_j\), with \(E_\varnothing:=M\), and
\(E_J^\circ:=E_J\setminus\bigcup_{i\notin J}E_i\). We use the Hodge sign convention
\begin{equation}\label{eq:Hst-norm}
  \HS(Y;u,v):=\Est(Y;-u,-v)
  =\sum_{J\subseteq\{1,\dots,s\}}
    \HH(E_J^\circ;u,v)\prod_{j\in J}\frac{1}{[\lambda_j]_t}.
\end{equation}
When \(\HS(Y;u,v)\) belongs to \(\ZZ[u,v]\), we call its coefficients
\(\hst^{p,q}(Y):=[u^p v^q]\HS(Y;u,v)\) the \emph{stringy Hodge numbers}
of \(Y\)~\cite[Definition~3.8]{Bat98}. We reserve this terminology for
the polynomial case.

In a Laurent polynomial in \(u,v\), the terms with fixed Hodge offset
\(\delta=p-q\) form a \emph{band} \(w_\delta(u,v)P_\delta(t)\), where
\(w_\delta:=u^{\max(\delta,0)}v^{\max(-\delta,0)}\). We write
\(F_\delta(t)\) for the coefficient of \(w_\delta\) in the band decomposition
of \(F\). A Hodge polynomial is \emph{diagonal} if all its nonzero
terms have offset zero. Extracting the diagonal band \(\delta=0\),
specializing \(u=v\), and computing the reduced denominator in
\(\QQ[u,v]\) are three distinct operations. For instance,
\(\Phi_2(t)=1+t\) can cancel from the diagonal band and still
divide the reduced denominator of \(\HS(Y;u,v)\).

Batyrev~\cite[Conjecture~3.10]{Bat98} conjectured that stringy Hodge
numbers are nonnegative whenever they are defined.
Satriano--Usatine~\cite{SU26} gave counterexamples, and
Huang--Satriano~\cite[Theorems~A--C]{HS26} classified the universally
nonnegative bidegrees. Nonnegativity holds through dimension~\(4\)
and fails in every dimension \(\ge 5\). Dais~\cite{Dais26} studied
unweighted completions \(\sum s_i g_i+h\) in ordinary projective
space with discrepancy~\(1\) and their products with \((\PP^1)^r\).

We study weighted Brieskorn--Pham--Dais completions of arbitrary log
discrepancy \(A\ge 1\). We seek the exact reduced bivariate denominator
and a description of all smooth connected projective factors \(T\)
that clear it. In particular, we allow factors with nondiagonal Hodge
polynomials, which can mix distinct Hodge bands in the product.

Fix integers \(m\ge 1\), \(\rho\ge m+3\), and exponents
\(\mathbf{a}=(a_1,\dots,a_\rho)\in\ZZ_{\ge 2}^\rho\). Define
\begin{equation}\label{eq:intro-gen-params}
  L:=\lcm(a_1,\dots,a_\rho),\qquad
  w_j:=\frac{L}{a_j},\qquad
  A:=\sum_{j=1}^{\rho}w_j-L,\qquad
  N_{\mathrm{wt}}:=\lcm(w_1,\dots,w_\rho).
\end{equation}
The definition of the weights gives \(\gcd(w_1,\dots,w_\rho)=1\).
Assume \(A\ge 1\) and \(N_{\mathrm{wt}}\mid(m+A)\). Let \(C=(C_{\nu j})\) be a complex
\((m+1)\times\rho\) matrix with all \((m+1)\times(m+1)\) minors nonzero.
Consider the forms \(G_\nu(z):=\sum_{j=1}^{\rho}C_{\nu j}z_j^{a_j}\)
(\(0\le\nu\le m\)) on the smooth tame weighted projective stack
\(\mathcal{P}_{\mathbf{w}}=[\AAsp^\rho\setminus\{0\}/\GGm]\) with coarse space
\(\PP_{\mathbf{w}}:=\PP(w_1,\dots,w_\rho)\). Suppose that \(P(z)\)
is a weighted homogeneous polynomial of degree \(L+1\) such that
\(\mathcal{Z}:=V(G_0,\dots,G_m)\) and
\(\mathcal{Z}':=V(G_0,\dots,G_m,P)\) are quasismooth weighted complete
intersections in \(\mathcal{P}_{\mathbf{w}}\) of the expected codimensions
\(m+1\) and \(m+2\), respectively. Denote their coarse spaces by \(Z\)
of dimension \(r:=\rho-m-2\ge 1\) and \(Z'\) of dimension \(r-1\ge 0\).
The \emph{weighted Brieskorn--Pham--Dais completion} is the hypersurface
\begin{equation}\label{eq:intro-YP}
  Y_P:=V\!\left(\sum_{\nu=0}^{m}s_\nu G_\nu(z)+P(z)\right)
  \subset\PP(1^{m+1},\mathbf{w}),
  \qquad \dim Y_P = n_Y := m+\rho-1,
\end{equation}
where \(s_0,\dots,s_m\) have weight~\(1\). Set
\(p_g(Z):=h^{r,0}(Z)=[u^r v^0]\HH(Z;u,v)\). When \(r=1\), \(Z\) is a smooth
connected projective curve and \(p_g(Z)=g(Z)\) is its genus.
We call a smooth connected projective variety \(T\) a \emph{clearing
factor} for \(Y_P\) if \(\HS(Y_P\times T)\) is a polynomial.

\begin{theorem}[Denominators and clearing factors for weighted completions]
\label{thm:general-main}
Suppose the hypotheses above hold. In particular, \(A\ge 1\),
\(N_{\mathrm{wt}}\mid(m+A)\), all maximal minors of \(C\) are nonzero,
and \(\mathcal{Z},\mathcal{Z}'\) are quasismooth.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Geometry and numerator.} The variety \(Y_P\) is irreducible,
normal, projective, and Gorenstein canonical of dimension \(n_Y=m+\rho-1\),
with Cartier canonical class \(K_{Y_P}=\mathcal{O}_{Y_P}(-(m+A))\). The log-stack
formula of Theorem~\ref{thm:weighted-yh} gives its stringy \(E\)-function
with polynomial numerator
\(\mathcal{N}:=[A]_t\HS(Y_P)\in\ZZ[u,v]\) as in~\eqref{eq:N-split}.
\item \emph{The crepant case \(A=1\).} If \(A=1\), the weighted blowup
stack \(\mathcal{K}\to Y_P\) is crepant and \(\HS(Y_P;u,v)\in\ZZ_{\ge 0}[u,v]\).
This polynomial is diagonal when \(r=1\). Moreover,
\(\HS(Y_P\times T;u,v)\) is a polynomial with nonnegative coefficients
for every smooth projective variety \(T\).
\item \emph{Persistence and minimum dimensions for \(A\ge 2\) and
\(p_g(Z)>0\).} Suppose \(A\ge 2\) and \(p_g(Z)>0\). In the curve case
\(\rho=m+3\), the genus condition is \(g(Z)>0\). The reduced
bivariate denominator of \(\HS(Y_P;u,v)\) in \(\QQ[u,v]\) is exactly \([A]_{uv}\).
For every smooth connected projective variety \(T\), the following hold.
\begin{itemize}
\item \(\HS(Y_P\times T;u,v)\) is a polynomial if and only if
\([A]_{uv}\mid\HH(T;u,v)\) in \(\QQ[u,v]\).
\item If \([A]_{uv}\mid\HH(T;u,v)\), then
\(B(u,v):=\HH(T;u,v)/[A]_{uv}\) belongs to \(\ZZ_{\ge 0}[u,v]\).
Set \(\Delta:=\max\{\delta\ge 0:B_\delta(t)\ne 0\}\). The two outermost bands
\(p-q=\pm(\Delta+r)\) of \(\HS(Y_P\times T)\) satisfy
\begin{equation}\label{eq:intro-outer-band}
  \bigl(\HS(Y_P\times T)\bigr)_{\pm(\Delta+r)}(t)
  =-p_g(Z)\,t^{m+1}[A-1]_t\,B_\Delta(t),
\end{equation}
so every nonzero coefficient in either band is strictly negative.
\item Every clearing factor \(T\) satisfies \(\dim T\ge A-1\),
with equality if and only if \(\HH(T;u,v)=[A]_{uv}\). Taking
\(\PP^{A-1}\) gives equality and product dimension \(2m+r+A\).
Among clearing factors with nondiagonal Hodge polynomial, the
minimum dimension is \(A\), attained by \(\PP^{A-1}\times C_1\)
for any elliptic curve \(C_1\).
\end{itemize}
\item \emph{Existence of \(P\) and limits of persistence.}
If \(r=1\) and some weight equals \(1\), an explicit Vandermonde
matrix \(C\) and a degree-\((L+1)\) form \(P\) give quasismooth
complete intersections \(\mathcal{Z},\mathcal{Z}'\)
(Proposition~\ref{prop:curve-existence}). Without the hypothesis
\(p_g(Z)>0\), persistence can fail even for \(r=2\).
For general \(C,P\) with \(\mathbf{a}=(2,2,2,2,2)\), \(m=1\),
\(A=3\) and \(p_g(Z)=0\), the product
\(Y_P\times\PP^2\) has \(\hst^{3,3}=\hst^{4,4}=-1\),
whereas \(Y_P\times\PP^2\times\PP^2\) has nonnegative
stringy Hodge numbers (Proposition~\ref{prop:sharpness}(1)).
\end{enumerate}
\end{theorem}

In Theorem~\ref{thm:general-main}(3), the condition \(\HH(T)=[A]\)
characterizes the factors of minimum dimension by their Hodge
polynomials. We make no claim of uniqueness up to isomorphism for \(T\).

The general formula presupposes a degree-\((L+1)\) form \(P\) that cuts
\(\mathcal Z\) transversely. Section~\ref{subsec:curve-invariants} gives
arithmetic obstructions to quasismoothness and constructs a curve
example with no weight-\(1\) coordinate
(\(\mathbf{a}=(3,3,3,2,2,2)\), \(m=3\), \(A=9\), \(g=28\)).

For the \emph{two-weight multi-light} family, an explicit projective
toroidal complete exceptional-SNC resolution gives an independent
calculation of the stringy invariant and sharp dimension bounds.
Fix integers \((n,\ell,a,d)\) satisfying
\begin{equation}\label{eq:two-weight-admissible}
  n\ge 1,\quad \ell\ge 2,\quad a\ge 2,\quad d\ge 2,\qquad
  A:=\ell+d(n-a)\ge 1,\qquad
  q:=\frac{n+2\ell-3}{d}\in\ZZ_{>0},
\end{equation}
and set \(m:=n+\ell-3\), \(N:=2m+2\), \(c:=n-a\), \(L:=ad\),
\(\mathbf{a}=(a^n,L^\ell)\), \(\mathbf{w}=(d^n,1^\ell)\), so that
\(\rho=n+\ell=m+3\) and \(r=1\). Put
\begin{equation}\label{eq:two-weight-invs}
  D_{\mathrm{cov}}:=a^n L^{\ell-1},\quad
  g:=1+\frac{D_{\mathrm{cov}}}{2}\left(n+\ell-2-\frac{n}{a}-\frac{\ell}{L}\right),\quad
  M:=(L+1)a^n L^{\ell-2},\quad
  \Sigma(t):=\sum_{i=1}^{d-1}t^{\ell+ic}.
\end{equation}

\begin{theorem}[Toroidal resolution, poles, and dimension bounds for the two-weight family]
\label{thm:two-weight-main}
Suppose \((n,\ell,a,d)\) satisfies~\eqref{eq:two-weight-admissible} and
all maximal minors of \(C\) are nonzero. Then \(m\ge 1\), \(g\ge 9\),
and a general degree-\((L+1)\) form \(P\) cuts \(Z\) transversely.
For the Vandermonde matrix, the transverse form \(P=y_1G_{m+1}\)
also preserves the analytic Brieskorn--Pham germ of the total space
along the singular center (Proposition~\ref{prop:curve-Z}(2)).
The following assertions hold for \emph{every} transverse completion
\(Y=Y_P\subset\PP(1^{m+1+\ell},d^n)\).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Toroidal resolution.} The variety \(Y\) admits an explicit
projective complete exceptional-SNC resolution \(f\colon\widetilde{Y}\to Y\).
Its exceptional locus is the disjoint union of a chain of \(d\) smooth
prime divisors \(V_0,\dots,V_{d-1}\) and a projective bundle.
The adjacent intersections are \(V_i\cap V_{i+1}\cong Q\times\PP^{\ell-1}\),
where \(Q\) is the \(\PP^{m-1}\)-bundle over \(\PP^{n-1}\) of
Proposition~\ref{prop:graph-and-resolution}(1). The log discrepancies
along the chain are \(\lambda_i=A-ic\ge 1\), with \(\lambda_i\ge 2\) for \(i\ge 1\).
The remaining component is a \(\PP^{m+\ell-1}\)-bundle
\(F\to\PP^{n-1}\) of log discrepancy \(\lambda_F=q\ge 1\)
(Proposition~\ref{prop:graph-and-resolution}).
\item \emph{Bivariate formula.} Summing the contributions of the strata
of \(f\), independently of Theorem~\ref{thm:weighted-yh}, gives
\begin{equation}\label{eq:two-weight-Hst}
\begin{aligned}
  \HS(Y;u,v)
  &=M t^{m+1}+t^{m+2}[m+1]+[n]\sum_{i=1}^{d-1}t^{iq}\\
  &\quad +\frac{[m+1][m+2]+[m][n]\,\Sigma(t)-g t^{m+1}[A-1](u+v)}{[A]}.
\end{aligned}
\end{equation}
For \(A\ge 2\) and \(T=\PP^{A-1}\), the product has precisely the
negative stringy Hodge numbers \(\hst^{m+2+j,m+1+j}=\hst^{m+1+j,m+2+j}=-g\)
for \(0\le j\le A-2\).
\item \emph{Diagonal cancellation.} If \(2\mid A\), the factor
\(\Phi_2(t)=1+t\) cancels from the diagonal band
\(\HS(Y)^{\diag}(t)\), while \([A]_{uv}\) remains the exact reduced
bivariate denominator (Proposition~\ref{prop:diag-cyclotomic}).
\item \emph{The case \(A=1\) and sharp dimension bounds.}
We have \(A=1\) if and only if \(\ell\ge 3\), \(d\mid(\ell-1)\),
\(d\mid(n-1)\), and \(a=n+(\ell-1)/d\). In this case \(Y\times T\)
has nonnegative stringy Hodge numbers for every smooth projective \(T\).

Consider all admissible two-weight models with \(A\ge 2\) and all smooth
connected projective clearing factors \(T\). We distinguish two classes
according to the number of weight-one coordinates and give the minimum
dimension of a product with a negative stringy Hodge number in each.
\begin{itemize}
\item The minimum is \(5\) among models with \(\ell=2\). Equality holds precisely for
\((n,\ell,a,d)=(2,2,2,3)\) (exponents \((2,2,6,6)\), \(A=2,q=1,g=9\))
with \(\HH(T)=[2]\).
\item The minimum is \(7\) among models with \(\ell\ge 3\). Equality holds precisely for
\((n,\ell,a,d)=(1,4,2,2)\) (exponents \((2,4,4,4,4)\), \(A=2,q=3,g=97\))
with \(\HH(T)=[2]\).
In this range, the minimum for a fixed seed is~\(8\) precisely for
\((2,3,2,5)\) (exponents \((2,2,10,10,10)\), \(A=3,q=1,g=341\)),
and the factors attaining it are exactly those with \(\HH(T)=[3]\).
\end{itemize}
\end{enumerate}
\end{theorem}

The two outermost bands in~\eqref{eq:intro-outer-band} also give a
lower bound for the \emph{all-copy original Gysin rank} \(R_-(f')\)
(Definition~\ref{def:gysin-carriers}). This rank is the sum of the
odd-depth homology ranks of Deligne's Gysin complexes over all
\(Q_{f'}(1)=\prod_i\lambda'_i\) literal discrepancy copies of a
projective complete exceptional-SNC resolution \(f'\colon M'\to Y_P\times T\).

\begin{theorem}[Resolution-independent odd-depth Gysin lower bounds]
\label{thm:gysin-bounds-main}
In parts~(1) and~(2), let \(Y_P\) satisfy the hypotheses of
Theorem~\ref{thm:general-main}(3), including \(A\ge 2\) and \(p_g(Z)>0\),
and let \(T\) be a smooth connected projective clearing factor with
\(B=\HH(T)/[A]\) and \(\Delta=\max\{\delta\ge 0:B_\delta\ne 0\}\).
\begin{enumerate}[label=(\arabic*)]
\item Every projective complete exceptional-SNC resolution
\(f'\colon M'\to Y_P\times T\) satisfies
\begin{equation}\label{eq:intro-R-bound}
  R_-(f')\ge 2\,p_g(Z)\,(A-1)\,B_\Delta(1)\,Q_{f'}(1)\ge 4\,p_g(Z).
\end{equation}
\item For the two-weight family of Theorem~\ref{thm:two-weight-main}
with \(A\ge 2\), the uniform lower bound in~(1) improves to
\(R_-(f')\ge 8g\ge 72\) (Corollary~\ref{cor:two-block-floor}).
\item The following estimates are independent of the hypotheses of
parts~(1) and~(2). Let \(Y^{\mathbf a}\) denote a transverse two-weight
completion with the indicated exponents, and let \(R_-^{\min}(X)\)
be the minimum of \(R_-(f')\) over all projective complete exceptional-SNC
resolutions of \(X\). The last equality concerns the case \(A=1\).
\[
  144\le R_-^{\min}\bigl(Y^{(2,2,6,6)}\times\PP^1\bigr)\le 148,\qquad
  3{,}502\le R_-^{\min}\bigl(Y^{(2,4,4,4,4)}\times\PP^1\bigr)\le 3{,}512,\qquad
  R_-^{\min}\bigl(Y^{(2,4,4,4)}\bigr)=1.
\]
\end{enumerate}
\end{theorem}

The upper bounds \(148\) and \(3{,}512\) in
Theorem~\ref{thm:gysin-bounds-main}(3) are the ranks of the designated
toroidal product resolutions \(f\times\mathrm{id}_{\PP^1}\). It remains
open whether \(148\) and \(3{,}512\) are minimal for their respective targets.
Our explicit resolutions and exact computations of \(R_-\) are confined
to the two-weight curve family. We do not attempt to classify all
varieties with negative stringy Hodge numbers, whether products or
otherwise.

\subsection{Relation to Dais and other prior work}
\label{subsec:literature}

We claim no priority for counterexamples to Batyrev's conjecture, the
global minimum dimension~\(5\), local Brieskorn formulas, bandwise
cyclotomic division, or the value \(-9\) in dimension~\(5\).
Table~\ref{tab:lit-diff} places the weighted results in this context.
The assertions there about the exact denominator, persistence, and
minimum dimensions of clearing factors assume \(A\ge 2\), \(p_g(Z)>0\),
and smooth connected projective factors.

\begin{table}[htbp]
\centering
\caption{Scope of the weighted results in relation to prior work.}
\label{tab:lit-diff}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Prior work & Relevant results & Results here\\
\midrule
Batyrev~\cite{Bat98}; Schepers--Veys~\cite{SV09} &
Stringy invariants, local Brieskorn contributions, and an application
to nonnegativity in the projective case. &
Global numerator with inner and outer sectors
(Theorem~\ref{thm:weighted-yh}), and a two-weight resolution
(Proposition~\ref{prop:graph-and-resolution}).\\[3pt]
Satriano--Usatine~\cite{SU26}; Huang--Satriano~\cite{HS26} &
Counterexamples, classification of universally nonnegative bidegrees,
and failure in every dimension \(\ge 5\), including the unweighted
fivefold with \(\hst^{3,2}=-1\). &
Exact bivariate denominator \([A]_{uv}\) and characterization of
clearing factors for the weighted completions
(Theorem~\ref{thm:general-main}(3)).\\[3pt]
Dais~\cite{Dais26} (\texttt{arXiv:2609.06829v2}) &
Unweighted completions \(\sum s_i g_i+h\), a blowup along a linear center
with discrepancy~\(1\), and products with \((\PP^1)^r\). &
Weighted projective spaces and variable log discrepancy. The least
dimension of a clearing factor is \(A-1\) in general and \(A\) for
nondiagonal Hodge polynomials.\\[3pt]
Kim~\cite{Hex1397} (\texttt{Hexagon:2612.01397v1}) &
Terminal \(12\)-fold cone over two quadrics in \(\PP^8\) with
\(\hst^{6,6}=-6\) and \(R_-(f_0)=0\) on a designated resolution. &
Persistent bands force \(R_-(f')\ge 4p_g(Z)>0\) on every projective
complete exceptional-SNC resolution (Theorem~\ref{thm:res-indep-lower}).\\[3pt]
Kim~\cite{Hex1667} (\texttt{Hexagon:2612.01667v1}) &
Extreme bidegrees and minimum clearing dimensions for symmetric
powers. For \(d=4,n=1\), taking a further product with an elliptic
curve after clearing with \(\PP^1\) removes negativity. &
Negativity persists even for factors with nondiagonal Hodge
polynomial. It can disappear when \(p_g(Z)=0\)
(Proposition~\ref{prop:sharpness}(1)).\\[3pt]
Kim~\cite{Hex2025} (\texttt{Hexagon:2612.02025v1}) &
Varying fivefold targets with the minimum number of exceptional
primes and bandwise cyclotomic division for fixed maps. &
Bounds on \(R_-^{\min}\) for fixed targets and exact ranks for
specified resolutions (Theorem~\ref{thm:gysin-bounds-main}(3)).\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:key-models} compares six examples. The supplement
lists four cone constructions
(\hyperlink{table.bp.supp.1}{Table~S1}), discusses the comparison
twelvefold (\hyperlink{theorem.bp.supp.1.4}{Remark~S1.4(d)}), and
computes the ranks for the designated two-weight resolution and its
point blowups (\hyperlink{theorem.bp.supp.2.2}{Theorem~S2.2},
\hyperlink{theorem.bp.supp.2.3}{Proposition~S2.3}, and
\hyperlink{table.bp.supp.2}{Table~S2}).

\begin{table}[htbp]
\centering
\caption{Six completions and their products with a clearing factor \(T=\PP^{A-1}\) of minimum dimension.}
\label{tab:key-models}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllrrrcl@{}}
\toprule
Exponents \(\mathbf{a}\) & Weights \(\mathbf{w}\) & Branch & \(A\) & \(p_g(Z)\) & \(T\) & \(\dim\) & Negative entries (or sign)\\
\midrule
\((2,4,4,4)\) & \((2,1,1,1)\) & 2-wt curve (\(q=2\)) & \(1\) & \(13\) & pt & \(4\) & none (nonnegative)\\
\((2,2,6,6)\) & \((3,3,1,1)\) & 2-wt curve (\(q=1\)) & \(2\) & \(9\) & \(\PP^1\) & \(5\) & \(-9\) at \((3,2),(2,3)\)\\
\((2,4,4,4,4)\) & \((2,1,1,1,1)\) & 2-wt curve (\(q=3\)) & \(2\) & \(97\) & \(\PP^1\) & \(7\) & \(-97\) at \((4,3),(3,4)\)\\
\((2,2,10,10,10)\) & \((5,5,1,1,1)\) & 2-wt curve (\(q=1\)) & \(3\) & \(341\) & \(\PP^2\) & \(8\) & \(-341\) at \((4,3),(5,4)\) \& transp.\\
\((2,2,4,8)\) & \((4,4,2,1)\) & 3-wt curve (\(m=1\)) & \(3\) & \(5\) & \(\PP^2\) & \(6\) & \(-5\) at \((3,2),(4,3)\) \& transp.\\
\((2,2,4,4,4)\) & \((2,2,1,1,1)\) & 2-wt surface (\(m=1\)) & \(3\) & \(3\) & \(\PP^2\) & \(7\) & \(-3\) at \((4,2),(5,3)\) \& transp.; \(-28\) at \((3,3),(4,4)\)\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:logstack} derives the global log-stack formula and
examines when a transverse form exists. Section~\ref{sec:denominator}
uses hard Lefschetz to control the signs after division and treats a
surface example with \(p_g(Z)=0\), completing the proof of
Theorem~\ref{thm:general-main}. In Section~\ref{sec:two-weight} the
toroidal resolution gives an independent derivation of
\eqref{eq:two-weight-Hst} and leads to the proof of
Theorem~\ref{thm:two-weight-main}. Section~\ref{sec:gysin} combines
bounds valid for every resolution in the stated class with three
direct rank computations to prove Theorem~\ref{thm:gysin-bounds-main}
and concludes with open problems. Section~\ref{sec:diagnostics}
describes the arithmetic checks and discloses the use of AI.

\section{Weighted completions and the global log-stack numerator}
\label{sec:logstack}

\subsection{The weighted blowup stack}
\label{subsec:weighted-setup}

Fix \(m\ge 1\), \(\rho\ge m+3\), and exponents
\(\mathbf{a}=(a_1,\dots,a_\rho)\in\ZZ_{\ge 2}^\rho\). Define
\(L,w_j,A,N_{\mathrm{wt}}\) by~\eqref{eq:intro-gen-params}. If a prime
divided all \(w_j=L/a_j\), the quotient \(L/p\) by that prime would be a
common multiple of the \(a_j\), contradicting \(L=\lcm(a_j)\). Thus
\(\gcd(w_1,\dots,w_\rho)=1\). Assume \(A\ge 1\) and
\(N_{\mathrm{wt}}\mid(m+A)\).

The weighted projective stack
\(\mathcal{P}_{\mathbf{w}}:=[\AAsp^\rho\setminus\{0\}/\GGm]\) has coarse
space \(\PP_{\mathbf{w}}:=\PP(w_1,\dots,w_\rho)\). The ambient stack
\(\mathcal{P}:=[\AAsp^{m+1+\rho}\setminus\{0\}/\GGm]\) has coordinates
\((s_0,\dots,s_m;z_1,\dots,z_\rho)\) of weights \((1^{m+1},\mathbf{w})\) and
coarse space \(\PP(1^{m+1},\mathbf{w})\). Let \(C=(C_{\nu j})\) be an
\((m+1)\times\rho\) complex matrix with all \((m+1)\times(m+1)\) minors
nonzero. Set \(G_\nu(z):=\sum_{j=1}^{\rho}C_{\nu j}z_j^{a_j}\)
(\(0\le\nu\le m\)). Suppose \(P(z)\) is a weighted homogeneous polynomial of
degree \(L+1\) such that \(\mathcal{Z}:=V(G_0,\dots,G_m)\) and
\(\mathcal{Z}':=V(G_0,\dots,G_m,P)\) are quasismooth weighted complete
intersections in \(\mathcal{P}_{\mathbf{w}}\) of the expected codimensions
\(m+1\) and \(m+2\), respectively. Write \(Z,Z'\subset\PP_{\mathbf{w}}\) for
their coarse spaces and set \(r:=\dim Z=\rho-m-2\ge 1\). The hypersurface
stack \(\mathcal{Y}_P:=V(F_P)\subset\mathcal{P}\) is defined by
\[
  F_P(s,z):=\sum_{\nu=0}^{m}s_\nu G_\nu(z)+P(z)=0,
\]
and has coarse space \(Y_P\subset\PP(1^{m+1},\mathbf{w})\).

Consider the stacky weighted blowup
\(\widetilde{\mathcal{P}}\to\mathcal{P}\) along the vertex locus
\(\mathcal{L}_{\mathrm{vert}}:=\{z_1=\cdots=z_\rho=0\}\cong\PP^m\) with
normal weights \(\mathbf{w}\). Here \(\widetilde{\mathcal{P}}\) is the
quotient of \((\AAsp^{m+2}\setminus\{0\})\times(\AAsp^\rho\setminus\{0\})\),
with coordinates \((s_0,\dots,s_m,u_0;\bar{z}_1,\dots,\bar{z}_\rho)\), by
\(\GGm^{(1)}\times\GGm^{(2)}\) acting via
\begin{equation}\label{eq:blowup-torus}
  (\lambda,\mu)\cdot(s_0,\dots,s_m,u_0;\bar{z}_1,\dots,\bar{z}_\rho)
  =(\lambda s_0,\dots,\lambda s_m,\lambda\mu^{-1}u_0;
    \mu^{w_1}\bar{z}_1,\dots,\mu^{w_\rho}\bar{z}_\rho),
\end{equation}
where the map to \(\mathcal{P}\) is given by \(z_j=u_0^{w_j}\bar{z}_j\).
Removing the factor \(u_0^L\) from \(F_P(s,u_0^{\mathbf{w}}\bar{z})\) gives
the strict transform
\(\mathcal{K}:=V(\widetilde{F}_P)\subset\widetilde{\mathcal{P}}\), where
\[
  \widetilde{F}_P(s,u_0;\bar{z}):=\sum_{\nu=0}^{m}s_\nu G_\nu(\bar{z})+u_0 P(\bar{z}),
\]
and the horizontal exceptional divisor is
\(\mathcal{E}:=\{u_0=0\}\subset\mathcal{K}\). Denote the respective coarse
spaces by \(K,E\) and the induced birational morphism by
\(\pi\colon\mathcal{K}\to Y_P\).

By~\eqref{eq:blowup-torus}, the ambient stack is the projective bundle
\(\underline{\Proj}_{\mathcal P_{\mathbf w}}\operatorname{Sym}^{\bullet}
(\mathcal O^{\oplus(m+1)}\oplus\mathcal O(1))\) in the quotient convention.
The bundle and its closed substacks \(\mathcal K,\mathcal E\) are proper
over a proper base. Thus \(\pi\) is proper since \(Y_P\) is separated.

The proper map from the coarse ambient space to
\(\PP(1^{m+1},\mathbf w)\times\PP_{\mathbf w}\) given by
\(([s:(u_0^{w_j}\bar z_j)_j],[\bar z])\) is injective on geometric points.
After matching the two scalings, \(u_0\) is determined up to the stabilizer
of \(\bar z\). The map is therefore finite, so \(K\) is projective.

\begin{proposition}[Smoothness of \(\mathcal{K}\), canonical class, and discrepancies]
\label{prop:stack-geometry}
Assume the hypotheses above.
\begin{enumerate}[label=(\arabic*)]
\item Both \(\mathcal{K}\) and \(\mathcal{E}\) are smooth, proper, tame
Deligne--Mumford stacks with trivial generic stabilizer. On both
\(\mathcal{K}\) and \(\mathcal{Y}_P\) the locus of nontrivial stabilizers
has codimension at least~\(2\).
\item \(Y_P\) is an irreducible normal projective Gorenstein canonical
variety of dimension \(n_Y=m+\rho-1\) with Cartier canonical class
\(K_{Y_P}=\mathcal{O}_{Y_P}(-(m+A))\).
\item We have \(K_{\mathcal{K}}=\pi^*K_{Y_P}+(A-1)\mathcal{E}\) on the
stack, or equivalently \(K_K=\pi^*K_{Y_P}+(A-1)E\) on the coarse space. Thus
\(\mathcal{E}\) has log discrepancy \(A\ge 1\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Along \(\mathcal{E}=\{u_0=0\}\), the derivatives
\(\partial_{s_\nu}\widetilde{F}_P=G_\nu(\bar{z})\) (\(0\le\nu\le m\)) vanish
simultaneously only if \(\bar{z}\in\mathcal{Z}\). Since any \(m+1\) columns
of \(C\) are linearly independent, every \(\bar{z}\in\mathcal{Z}\) has at
least \(m+2\) nonzero coordinates. The vanishing of
\(\partial_{\bar{z}_j}\widetilde{F}_P|_{u_0=0}=a_j\bar{z}_j^{a_j-1}\sum_{\nu=0}^{m}C_{\nu j}s_\nu\)
for all \(j\in\operatorname{supp}(\bar{z})\) would then force
\(s_0=\cdots=s_m=0\), impossible on \(\{u_0=0\}\). Thus \(\mathcal{E}\) and
\(\mathcal{K}\) are smooth along \(\mathcal{E}\).

On \(\{u_0\ne 0\}\cong\mathcal{Y}_P\setminus\mathcal{L}_{\mathrm{vert}}\),
normalize \(u_0=1\) using \(\GGm^{(2)}\). The residual action satisfies
\(\mu=\lambda\). If all the derivatives
\(\partial_{s_\nu}\widetilde{F}_P=G_\nu(\bar{z})\) vanish, then
\(\widetilde{F}_P=0\) forces \(\bar{z}\in\mathcal{Z}'\), where
quasismoothness of \(\mathcal{Z}'\) rules out
\(\sum_\nu s_\nu dG_\nu(\bar{z})+dP(\bar{z})=0\). Thus \(\mathcal{K}\) is
smooth everywhere, and \(\mathcal{Y}_P\) is smooth away from
\(\mathcal{L}_{\mathrm{vert}}\), which has codimension
\(\rho-1\ge m+2\ge 3\). All stabilizers are finite and hence tame in
characteristic zero.

The projection of \(\mathcal E\) to \(\mathcal P_{\mathbf w}\) is a
\(\PP^{m-1}\)-bundle away from \(\mathcal Z\). The fiber dimension increases
by one over \(\mathcal Z\), a locus of codimension \(m+1\ge2\), so no
additional component occurs. The stabilizer is trivial over the dense
coordinate torus.

To locate nonidentity stabilizer elements \((\lambda,\mu)\ne(1,1)\) on
\(\mathcal{K}\), observe that on \(\{u_0\ne 0\}\) with some \(s_\nu\ne 0\),
the conditions \(\lambda=1\) and \(\lambda\mu^{-1}=1\) force
\((\lambda,\mu)=(1,1)\). Thus the generic stabilizer is trivial. A
nonidentity element has order \(e\ge 2\) dividing some \(w_j\) and fixes
precisely those \(\bar{z}_j\) with \(j\in I_\theta:=\{j:e\mid w_j\}\). Since
\(\gcd(w_1,\dots,w_\rho)=1\), we have \(\mu_\theta:=|I_\theta|\le\rho-1\).
\begin{itemize}
\item If \(s\ne 0\), then \(\lambda=1\) and \(\mu\ne 1\). Thus
\(\lambda\mu^{-1}=\mu^{-1}\ne 1\) forces \(u_0=0\), placing the fixed locus
in \(\mathcal{E}\). The column condition on \(C\) implies that
\((G_0|_{I_\theta},\dots,G_m|_{I_\theta})\) is not identically zero. The
fixed locus
\(\{\sum_\nu s_\nu G_\nu|_{I_\theta}=0\}\subset\PP^m\times\mathcal{P}_{I_\theta}\)
therefore has dimension \(m+\mu_\theta-2\) and codimension
\((m+\rho-1)-(m+\mu_\theta-2)=\rho-\mu_\theta+1\ge 2\).
\item If \(s=0\), then \(u_0\ne 0\). Normalizing \(u_0=1\) gives
\(\lambda=\mu=e^{2\pi i\theta}\) of order \(e\ge 2\). For any
\(j_0\in I_\theta\), we have \(e\mid w_{j_0}\mid L\), so
\(\deg_{\mathbf{w}}(P)=L+1\equiv 1\pmod{e}\). Every monomial of \(P\) must
involve a coordinate outside \(I_\theta\). Hence \(P|_{I_\theta}\equiv 0\),
and the fixed locus is \(\mathcal{P}_{I_\theta}\), of dimension
\(\mu_\theta-1\) and codimension
\((m+\rho-1)-(\mu_\theta-1)=m+\rho-\mu_\theta\ge m+1\ge 2\).
\end{itemize}
On \(\mathcal{Y}_P\), each point of \(\mathcal{L}_{\mathrm{vert}}\) has some
\(s_\nu\ne 0\) and hence trivial stabilizer. Only the outer fixed loci
\(\mathcal{P}_{I_\theta}\) occur. Thus both coarse moduli maps
\(\mathcal{K}\to K\) and \(\mathcal{Y}_P\to Y_P\) are unramified in
codimension~\(1\).

(2)--(3) The polynomial \(F_P\) is linear in \((s_0,\dots,s_m)\) with
coefficients \((G_0,\dots,G_m,P)\). A nontrivial factorization would give a
common nonconstant divisor of these coefficients in
\(\CC[z_1,\dots,z_\rho]\), whereas their common zero locus has codimension
\(m+2\ge 3\). Hence \(F_P\) is irreducible. The hypersurface stack
\(\mathcal Y_P\) is Cohen--Macaulay and regular in codimension one, hence
normal. Its coarse space is normal by the local finite quotient description
and projective as a closed hypersurface in weighted projective space.
Adjunction for the local complete intersection \(\mathcal{Y}_P\) in the
smooth stack \(\mathcal{P}\) gives
\[
  \omega_{\mathcal{Y}_P}
  =\mathcal{O}_{\mathcal{Y}_P}\!\left((L+1)-\Bigl(m+1+\sum_{j=1}^{\rho}w_j\Bigr)\right)
  =\mathcal{O}_{\mathcal{Y}_P}(-(m+A)).
\]
Since \(N_{\mathrm{wt}}\mid(m+A)\), every stabilizer acts trivially on
\(\mathcal{O}_{\mathcal{Y}_P}(-(m+A))\). It therefore descends to a line
bundle \(\mathcal{O}_{Y_P}(-(m+A))\) on \(Y_P\). As \(\mathcal{Y}_P\to Y_P\)
is unramified in codimension~\(1\) and \(Y_P\) is normal, reflexive
extension gives \(K_{Y_P}=\mathcal{O}_{Y_P}(-(m+A))\). In particular, the
canonical class is Cartier.

In each chart \(s_{\nu_0}=1\) along \(\mathcal{L}_{\mathrm{vert}}\), the
ambient Jacobian of the weighted blowup \(z_j=u_0^{w_j}\bar{z}_j\) vanishes
to order \(\sum_{j=1}^{\rho}w_j-1\) along \(u_0=0\), while \(F_P\) has
weighted order \(L\). The relative canonical divisor of
\(\mathcal{K}\to\mathcal{Y}_P\) is therefore
\(\bigl((\sum w_j-1)-L\bigr)\mathcal{E}=(A-1)\mathcal{E}\). The absence of
divisorial ramification gives \(K_K=\pi^*K_{Y_P}+(A-1)E\) on the coarse
spaces.

The coarse space \(K\) is \(\QQ\)-factorial because it has finite quotient
singularities. On smooth local covers of \(K\), the pair
\((\mathcal{K},-(A-1)\mathcal{E})\) has smooth boundary with coefficient
\(-(A-1)\le 0\) and log discrepancy \(A\ge 1\), so it is sub-klt. Since
\(\mathcal{K}\to K\) is unramified in codimension~\(1\), the pullback
formula for log discrepancies shows that \((K,-(A-1)E)\) is also sub-klt.
The equality \(K_K-(A-1)E=\pi^*K_{Y_P}\) and the zero boundary of
\((Y_P,0)\) imply that \(Y_P\) is klt. Thus \(Y_P\) has rational
singularities and is Cohen--Macaulay. As \(K_{Y_P}\) is Cartier, the variety
is Gorenstein canonical.
\end{proof}

\subsection{The global log-stack formula}
\label{subsec:logstack-formula}

For each rational angle \(\theta\in(0,1)\cap\QQ\) whose reduced denominator
\(e\ge 2\) divides at least one weight \(w_j\), set
\begin{equation}\label{eq:sector-defs}
  I_\theta:=\{j\in\{1,\dots,\rho\}:e\mid w_j\},\qquad
  \mu_\theta:=|I_\theta|,\qquad
  \sigma_\theta:=\sum_{j=1}^{\rho}\{\theta w_j\},
\end{equation}
where \(\{x\}:=x-\lfloor x\rfloor\in[0,1)\). For each nonempty subset
\(I\subseteq\{1,\dots,\rho\}\), define
\begin{equation}\label{eq:DI-CA-defs}
\begin{aligned}
  Z_I&:=V(G_\nu|_I:0\le\nu\le m)\subset\PP(w_j:j\in I),\qquad
  \mathcal{D}_I:=[m]_t[|I|]_t+t^m\HH(Z_I),\\
  C_A&:=\mathcal{D}_{\{1,\dots,\rho\}}
      +\sum_{\theta}t^{A(1-\theta)+\sigma_\theta}\,\mathcal{D}_{I_\theta},
\end{aligned}
\end{equation}
with the convention \(\HH(\varnothing):=0\). By the condition on maximal
minors, \(Z_I=\varnothing\) whenever \(|I|\le m+1\).

\begin{theorem}[Global log-stack formula]
\label{thm:weighted-yh}
Under the hypotheses of Section~\ref{subsec:weighted-setup}, the sector
shifts \(A(1-\theta)+\sigma_\theta\) and \(m\theta+\sigma_\theta\) are
positive integers, and
\begin{equation}\label{eq:weighted-logstack}
  \HS(Y_P;u,v)
  =\frac{C_A}{[A]_t}
   +t^m\bigl([\rho]_t-\HH(Z)\bigr)
   +t^{m+1}\HH(Z')
   +\sum_{\theta}t^{m\theta+\sigma_\theta}[\mu_\theta]_t.
\end{equation}
Equivalently, the polynomial numerator
\(\mathcal{N}:=[A]_t\HS(Y_P)\in\ZZ[u,v]\) is given by
\begin{equation}\label{eq:N-split}
\begin{split}
  \mathcal{N}(u,v)={}&[m]_t[\rho]_t+[A]_t t^m[\rho]_t+[A]_t t^{m+1}\HH(Z')\\
      &+\sum_{\theta}t^{A(1-\theta)+\sigma_\theta}\mathcal{D}_{I_\theta}
       +[A]_t\sum_{\theta}t^{m\theta+\sigma_\theta}[\mu_\theta]_t
       -t^{m+1}[A-1]_t\HH(Z).
\end{split}
\end{equation}
\end{theorem}

\begin{proof}
Write \(\theta=u/e\) with \(\gcd(u,e)=1\) and \(e\mid w_{j_0}\) for some
\(j_0\in I_\theta\). Then \(e\mid w_{j_0}\mid L\) and
\(e\mid N_{\mathrm{wt}}\mid(m+A)\). It follows that
\[
  \sigma_\theta=\sum_{j=1}^{\rho}\{\theta w_j\}
  \equiv\theta\sum_{j=1}^{\rho}w_j
  =\theta(L+A)\equiv\theta A\pmod{\ZZ},
\]
so \(A(1-\theta)+\sigma_\theta\equiv A\equiv 0\pmod{\ZZ}\) and
\(m\theta+\sigma_\theta\equiv(m+A)\theta\equiv 0\pmod{\ZZ}\). Since
\(A,m\ge 1\), \(\theta,1-\theta>0\), and \(\sigma_\theta\ge 0\), both shifts
lie in \(\ZZ_{\ge 1}\).

By Proposition~\ref{prop:stack-geometry}, \(\pi\colon\mathcal{K}\to Y_P\) is
a proper birational morphism from a smooth tame Deligne--Mumford stack with
trivial generic stabilizer to the Gorenstein canonical variety \(Y_P\). Its
relative canonical divisor is \((A-1)\mathcal{E}\), with \(\mathcal{E}\)
smooth. We apply Yasuda's motivic change of variables for tame
Deligne--Mumford stacks~\cite[Theorem~66 and
Theorem~88]{Yas06}
(Theorems~3.41 and~4.19 in Sections~3.9 and~4.5 of
\texttt{arXiv:math/0312115v5}). The log canonical divisors of \((Y_P,0)\)
and \((\mathcal K,-(A-1)\mathcal E)\) have the same pullback to the smooth
stack \(\mathcal K\) via \(\pi\) and the identity, respectively, by
Proposition~\ref{prop:stack-geometry}(3).

We index each twisted sector by the inverse \(\mu=g^{-1}\) of the monodromy
element \(g\) of the twisted arc space. With this convention, Yasuda's shift
number is the ordinary tangent age \(\operatorname{age}(\mu)\) of the
indexing element.

\emph{1. Untwisted sector \((\lambda,\mu)=(1,1)\).}
Stratify \(\PP_{\mathbf{w}}\) by the coordinate tori
\(T_J:=\{\bar{z}_j\ne 0\iff j\in J\}/\GGm\cong(\GGm)^{|J|-1}\) for nonempty
\(J\subseteq\{1,\dots,\rho\}\). Summing over these tori gives
\(\HH(\PP_{\mathbf{w}})=\sum_{\varnothing\ne J}(t-1)^{|J|-1}=[\rho]_t\), and
likewise \(\HH(\PP(w_j:j\in I))=[|I|]_t\). Set \(d_J:=\gcd(w_j:j\in J)\) and
choose integers \(c_j\) satisfying \(\sum_{j\in J}c_j w_j=d_J\). The Laurent
monomial \(u_J(\bar{z}):=\prod_{j\in J}\bar{z}_j^{c_j}\) has \(\GGm\)-weight
\(d_J\). Since \(d_J\mid w_j\) for all \(j\in J\), the slice
\(\{u_J(\bar{z})=1\}\subset(\GGm)^{|J|}\) meets each \(\GGm\)-orbit in a
unique point. It identifies canonically with \(T_J\), and the residual
stabilizer \(\mu_{d_J}\) acts trivially on \(T_J\).

On the horizontal divisor \(E=\{u_0=0\}\), the group \(\GGm^{(2)}\) acts
trivially on \(s\), and \(\mu_{d_J}\) acts trivially on both \(T_J\) and
\(\PP^m_s\). The coarse preimage of \(T_J\) in \(E\) is
\(\{(\bar{z},[s])\in T_J\times\PP^m:\sum_\nu s_\nu G_\nu(\bar{z})=0\}\).
This is a Zariski-locally trivial \(\PP^{m-1}\)-bundle over
\(T_J\setminus Z\) (solve for \(s_\nu\) wherever \(G_\nu\ne 0\)) and the
product \((T_J\cap Z)\times\PP^m\) over \(T_J\cap Z\). Summing over \(J\)
gives
\[
  \HH(E)=[m]_t\bigl([\rho]_t-\HH(Z)\bigr)+[m+1]_t\HH(Z)
        =[m]_t[\rho]_t+t^m\HH(Z)=\mathcal{D}_{\{1,\dots,\rho\}},
\]
and the boundary coefficient \(-(A-1)\) on the smooth divisor \(\mathcal E\)
supplies the multiplier \(1/[A]_t\) for this stratum.

On the open complement \(K\setminus E=\{u_0=1\}\), normalizing \(u_0=1\)
leaves \(\lambda=\mu\). On the slice \(\{u_J(\bar{z})=1\}\cong T_J\), the
residual group \(\mu_{d_J}\) acts trivially on \(T_J\) and by scalar
multiplication on \((s_0,\dots,s_m)\). If \(d_J=1\), the coarse preimage of
\(T_J\) is a Zariski-locally trivial \(\AAsp^m\)-bundle over
\(T_J\setminus Z\), empty over \(T_J\cap(Z\setminus Z')\), and the product
\((T_J\cap Z')\times\AAsp^{m+1}\) over \(T_J\cap Z'\).

If \(d_J>1\), then \(d_J\mid L\) forces \(P|_{T_J}\equiv 0\), so the
equation \(\sum_\nu s_\nu G_\nu(\bar{z})=0\) is homogeneous in \(s\). Over
\(T_J\setminus Z\), solving locally where \(G_{\nu_0}\ne 0\) gives the
scalar quotient \(\AAsp^m/\mu_{d_J}\) as fiber. Over \(T_J\cap Z'\) the
fiber is \(\AAsp^{m+1}/\mu_{d_J}\). For any \(k\ge 1\), the punctured scalar
quotient \((\AAsp^k\setminus\{0\})/\mu_{d_J}\) is a Zariski-locally trivial
\(\GGm\)-bundle over \(\PP^{k-1}\), namely the complement of the zero
section in \(\mathcal{O}_{\PP^{k-1}}(-d_J)\). Thus
\(\HH(\AAsp^k/\mu_{d_J})=1+[k]_t(t-1)=t^k\). Summing over \(J\) gives the
untwisted open contribution \(t^m([\rho]_t-\HH(Z))+t^{m+1}\HH(Z')\).

\emph{2. Inner twisted sectors (\(s\ne 0\)).}
By Proposition~\ref{prop:stack-geometry}(1), \(\lambda=1\) and the element
\(\mu=e^{2\pi i\theta}\ne 1\) has order \(e\ge 2\) dividing some \(w_j\).
The fixed locus in \(\mathcal{E}=\{u_0=0\}\) over \(\mathcal{P}_{I_\theta}\)
is the incidence hypersurface \(\{\sum_\nu s_\nu G_\nu|_{I_\theta}=0\}\).
Its coarse Hodge--Deligne polynomial in our sign convention is
\(\mathcal{D}_{I_\theta}\) by the same torus calculation restricted to
\(I_\theta\).

Since \(\widetilde{F}_P\) has \(\mu\)-weight \(L\equiv 0\pmod{e}\), the
equation removes an invariant tangent direction. The moving \(\mu\)-angles
are \(1-\theta\) on \(u_0\) and \(\{\theta w_j\}\) on \(\bar{z}_j\)
(\(j\notin I_\theta\)), giving tangent age
\(\operatorname{age}(\mu)=(1-\theta)+\sigma_\theta\). The monodromy element
\(g=\mu^{-1}\) acts on \(u_0\) with eigenvalue \(e^{2\pi i\theta}\). Apart
from the measure-zero set of arcs contained in \(\mathcal E\), each twisted
arc in this sector has fractional contact order
\(\operatorname{ord}(u_0)=k+\theta\) (\(k\in\ZZ_{\ge 0}\)). The first \(k\)
normal Taylor coefficients vanish and the next is nonzero. Integrating
\(\mathbb{L}^{-(A-1)\operatorname{ord}\mathcal{E}}\) over the normal
coordinate \(u_0\) and applying \(\mathbb{L}\mapsto t\) therefore multiplies
the unweighted shift \(t^{(1-\theta)+\sigma_\theta}\) by
\[
  (1-t^{-1})\sum_{k=0}^{\infty}t^{-k-(A-1)(k+\theta)}
  =\frac{(1-t^{-1})t^{-(A-1)\theta}}{1-t^{-A}}
  =\frac{t^{(A-1)(1-\theta)}}{[A]_t}.
\]
The total shift is
\((1-\theta)+\sigma_\theta+(A-1)(1-\theta)=A(1-\theta)+\sigma_\theta\), so
the sector contributes
\(t^{A(1-\theta)+\sigma_\theta}\mathcal{D}_{I_\theta}/[A]_t\).

\emph{3. Outer twisted sectors (\(s=0\), \(u_0\ne 0\)).}
Normalizing \(u_0=1\) gives \(\lambda=\mu=e^{2\pi i\theta}\) of order
\(e\ge 2\) dividing some \(w_j\). This sector is disjoint from
\(\mathcal{E}\). By Proposition~\ref{prop:stack-geometry}(1),
\(P|_{I_\theta}\equiv 0\), so the fixed substack is
\(\mathcal{P}_{I_\theta}\) with coarse Hodge polynomial \([\mu_\theta]_t\).
At any point \((0;\bar{z})\in\mathcal{P}_{I_\theta}\),
\[
  dF_P|_{(0,\bar{z})}
  =\sum_{\nu=0}^{m}G_\nu(\bar{z})\,ds_\nu
   +\sum_{j=1}^{\rho}\frac{\partial P}{\partial\bar{z}_j}(\bar{z})\,d\bar{z}_j.
\]
If all \(G_\nu(\bar{z})=0\), then \(\bar{z}\in\mathcal{Z}'\) since
\(P(\bar{z})=0\), so quasismoothness of \(\mathcal{Z}'\) gives
\(dP(\bar{z})\ne 0\). Hence \(dF_P|_{(0,\bar{z})}\ne 0\) everywhere on
\(\mathcal{P}_{I_\theta}\).

Moreover, \(\partial_{\bar{z}_j}P(\bar{z})\ne 0\) implies
\(\deg_{\mathbf{w}}(\partial_{\bar{z}_j}P)=L+1-w_j\equiv 0\pmod{e}\), or
equivalently \(w_j\equiv 1\pmod{e}\). Thus every nonzero term of
\(dF_P|_{(0,\bar{z})}\) has \(\mu\)-angle \(\theta\). The equation removes
one normal direction of angle \(\theta\) from the space spanned by the
\(m+1\) coordinates \(s_\nu\) and the \(\rho-\mu_\theta\) moving coordinates
\(\bar{z}_j\). The resulting tangent age is \(m\theta+\sigma_\theta\), so
the contribution is \(t^{m\theta+\sigma_\theta}[\mu_\theta]_t\).

Summing over all sectors gives~\eqref{eq:weighted-logstack}. Multiplying by
\([A]_t\) and using \(t^m\HH(Z)-[A]_t t^m\HH(Z)=-t^{m+1}[A-1]_t\HH(Z)\)
yields~\eqref{eq:N-split}.
\end{proof}

\subsection{Curve invariants, quasismoothness, and existence of \texorpdfstring{\(P\)}{P}}
\label{subsec:curve-invariants}

When \(r=\dim Z=1\) (\(\rho=m+3\)), both \(g(Z)\) and \(\HH(Z')\) admit
explicit formulas, and the diagonal part of the numerator has nonnegative
coefficients. For \(1\le i\le\rho\), put \(s_i:=\gcd_{j\ne i}w_j\). Since
\(s_i\mid w_j\mid L=a_i w_i\) for every \(j\ne i\) and
\(\gcd(s_i,w_i)=\gcd(w_1,\dots,w_\rho)=1\), we have \(s_i\mid a_i\). Thus
\(e_i:=a_i/s_i\) is a positive integer. Set
\(D_{\mathrm{cov}}:=(\prod_{i=1}^{\rho}a_i)/L\in\ZZ_{>0}\).

\begin{proposition}[Curve invariants and diagonal nonnegativity]
\label{prop:curve-invariants}
Assume the hypotheses of Section~\ref{subsec:weighted-setup} and suppose
that \(\rho=m+3\) (\(r=1\)).
\begin{enumerate}[label=(\arabic*)]
\item The coarse curve \(Z\) is smooth and irreducible of genus
\begin{equation}\label{eq:gen-curve-genus}
  g:=g(Z)=1+\frac{D_{\mathrm{cov}}}{2}
         \left(\rho-2-\sum_{i=1}^{\rho}\frac{1}{e_i}\right),
\end{equation}
and the \(0\)-dimensional coarse locus \(Z'\) has cardinality
\begin{equation}\label{eq:gen-Zp-count}
  \HH(Z')=D_{\mathrm{cov}}\left(\sum_{i=1}^{\rho}\frac{1}{e_i}+\frac{1-A}{L}\right).
\end{equation}
\item Every nonidentity twisted sector of \(\mathcal{K}\) is purely
diagonal. Thus~\eqref{eq:N-split} takes the form
\begin{equation}\label{eq:curve-branch-N}
  \mathcal{N}(u,v)=R_{\mathrm{gen}}(t)-g t^{m+1}[A-1]_t(u+v)
\end{equation}
with \(R_{\mathrm{gen}}(t)\in\ZZ_{\ge 0}[t]\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Consider the finite morphism
\(\phi\colon\PP_{\mathbf{w}}\to\PP^{\rho-1}\) given by
\([z_1:\cdots:z_\rho]\mapsto[z_1^{a_1}:\cdots:z_\rho^{a_\rho}]\). Since
\(\rk C=m+1=\rho-2\), its restriction to the curve has image
\(\phi(Z)=\PP(\ker C)\cong\PP^1\). If two coordinates of a nonzero vector in
\(\ker C\) vanished, deleting the corresponding columns would give a
vanishing \((m+1)\times(m+1)\) minor of \(C\). Hence \(\phi(Z)\) meets the
\(\rho\) coordinate hyperplanes in \(\rho\) distinct points
\(p_1,\dots,p_\rho\in\PP^1\). At most one coordinate vanishes at any point
of \(Z\).

On the affine cone, the Jacobian of \((G_0,\dots,G_m)\) has \(i\)-th column
\(a_i z_i^{a_i-1}C_{\bullet,i}\). At least \(m+2\) coordinates are nonzero
at each point of \(\mathcal{Z}\), so the Jacobian has full rank \(m+1\).
Thus \(\mathcal{Z}\) is a smooth \(1\)-dimensional Deligne--Mumford stack,
and its coarse curve \(Z\) is smooth.

Over \(\PP^1\setminus\{p_1,\dots,p_\rho\}\) all coordinates are nonzero, and
\(\phi|_Z\) is an abelian Galois cover with deck group
\(G=\bigl(\prod_{i=1}^{\rho}\mu_{a_i}\bigr)/\mu_L^{\diag}\), where
\(\zeta\in\mu_L^{\diag}\) acts as \((\zeta^{w_1},\dots,\zeta^{w_\rho})\).
Since \(\gcd(w_1,\dots,w_\rho)=1\), the diagonal homomorphism defining
\(\mu_L^{\diag}\) is injective, so \(|G|=(\prod a_i)/L=D_{\mathrm{cov}}\). A
small loop about \(p_i\) gives the image in \(G\) of a generator of the
\(i\)-th factor \(\mu_{a_i}\). The images of the \(\mu_{a_i}\) generate
\(G\), so the monodromy is surjective and \(Z\) is connected, hence
irreducible.

An element \(\zeta\in\mu_L^{\diag}\) belongs to
\(\mu_{a_i}\cap\mu_L^{\diag}\) if and only if \(\zeta^{w_j}=1\) for every
\(j\ne i\), or equivalently \(\zeta\in\mu_{s_i}\). Thus the ramification
index of \(Z\to\PP^1\) over \(p_i\) is \(a_i/s_i=e_i\). Riemann--Hurwitz
gives~\eqref{eq:gen-curve-genus}.

Points of \(\mathcal{Z}\) with all coordinates nonzero have trivial
stabilizer, whereas each of the \(D_{\mathrm{cov}}/e_i\) points of
\(Z\cap\{z_i=0\}\) has stabilizer \(\mu_{s_i}\). For \(s_i>1\), the
divisibility \(s_i\mid L\) implies that every monomial \(\prod z_k^{c_k}\)
of weighted degree \(L+1\) satisfies \(c_i w_i\equiv 1\pmod{s_i}\). It
follows that \(z_i\mid P\), so all points of \(Z\cap\{z_i=0\}\) with
\(s_i>1\) lie in \(Z'\). Since \(\mathcal{Z}'\) is quasismooth of
dimension~\(0\), a point of stabilizer order \(s_i\) contributes \(1/s_i\)
to the stacky B\'ezout degree
\((L+1)L^{m+1}/\prod_{i=1}^{\rho}w_i=D_{\mathrm{cov}}(1+1/L)\) and \(1\) to
the coarse cardinality \(\HH(Z')\). Using \(e_i s_i=a_i\) and
\(\sum_{i=1}^{\rho}1/a_i=\sum_{i=1}^{\rho}w_i/L=1+A/L\), we obtain
\[
  \HH(Z')
  =D_{\mathrm{cov}}\left(1+\frac{1}{L}\right)
   +\sum_{i=1}^{\rho}\frac{D_{\mathrm{cov}}}{e_i}\left(1-\frac{1}{s_i}\right)
  =D_{\mathrm{cov}}\left(\sum_{i=1}^{\rho}\frac{1}{e_i}+\frac{1-A}{L}\right).
\]

(2) For any nonidentity angle \(\theta\), we have
\(|I_\theta|\le\rho-1=m+2\). Under the finite power map \(\phi\), the locus
\(Z_{I_\theta}\) is either empty or maps onto a linear subspace of dimension
at most \(|I_\theta|-(m+2)\le 0\). Hence \(\dim Z_{I_\theta}\le 0\) and
\(\HH(Z_{I_\theta})\in\ZZ_{\ge 0}\). Likewise, \(\dim Z'=0\) gives
\(\HH(Z')\in\ZZ_{\ge 0}\). The only possible off-diagonal contribution
to~\eqref{eq:N-split} thus comes from \(\HH(Z)=1+t+g(u+v)\),
giving~\eqref{eq:curve-branch-N}.

In the diagonal part \(R_{\mathrm{gen}}(t)\) of~\eqref{eq:N-split}, all
terms have nonnegative coefficients except \(-t^{m+1}(1+t)[A-1]_t\), which
vanishes for \(A=1\). Suppose \(A\ge 2\). The first two terms
of~\eqref{eq:N-split} combine to give \([m][\rho]+[A]t^m[\rho]=[m+3][m+A]\).
For every integer \(k\) in the support \(m+1\le k\le m+A\) of
\(t^{m+1}(1+t)[A-1]_t\), the coefficient of \(t^k\) in \([m+3][m+A]\) is
\[
  \min(k+1,\;m+3,\;m+A,\;2m+A+2-k)\ge\min(m+2,\;m+3,\;m+A,\;m+2)\ge 3,
\]
because \(m\ge 1\) and \(A\ge 2\). Every coefficient of
\(t^{m+1}(1+t)[A-1]_t\) is at most~\(2\), so
\(R_{\mathrm{gen}}(t)\in\ZZ_{\ge 0}[t]\).
\end{proof}

\begin{remark}[Arithmetic obstructions to quasismoothness of \(\mathcal{Z}'\)]
\label{rem:quasismooth-obstruction}
In the setting of Section~\ref{subsec:weighted-setup}, quasismoothness of
\(\mathcal{Z}'=V(G_0,\dots,G_m,P)\) imposes restrictions whenever some
\(s_i=\gcd_{j\ne i}w_j>1\).
\begin{enumerate}[label=(\alph*)]
\item In the curve case \(r=1\), the congruence
\(c_i w_i\equiv 1\pmod{s_i}\) forces \(z_i^2\mid P\) unless
\(w_i\equiv 1\pmod{s_i}\). Quasismoothness along the nonempty locus
\(\mathcal{Z}\cap\{z_i=0\}\) therefore requires \(w_i\equiv 1\pmod{s_i}\).
\item In higher dimension \(r=\dim Z\ge 2\), quasismoothness of
\(\mathcal{Z}'\) requires \(s_i=1\) for \emph{every} \(i\). Thus
\(\PP_{\mathbf{w}}\) must be well formed. Indeed, if \(s_i>1\), then
\(z_i\mid P\), so \(P=z_i Q\) with
\(\deg_{\mathbf{w}}Q=L+1-w_i\ge L+1-L/2>0\). Since \(Z\cap\{z_i=0\}\) is
projective of dimension \(r-1\ge 1\), it meets the ample hypersurface
\(\{Q=0\}\). At every point of intersection we have
\(dP=Q\,dz_i+z_i\,dQ=0\), contradicting quasismoothness.
\end{enumerate}
\end{remark}

Theorem~\ref{thm:weighted-yh} assumes a transverse form \(P\). For curves, a
coordinate of weight one suffices to construct such a form.

\begin{proposition}[Existence of \(P\) with a weight-\(1\) coordinate]
\label{prop:curve-existence}
Suppose \(\rho=m+3\) (\(r=1\)) and at least one weight equals~\(1\), say
\(w_\rho=1\). Take the Vandermonde matrix \(C_{\nu j}:=j^\nu\)
(\(0\le\nu\le m\), \(1\le j\le\rho\)), set
\(G_{m+1}(z):=\sum_{j=1}^{\rho}j^{m+1}z_j^{a_j}\), and define
\(P(z):=z_\rho G_{m+1}(z)\) of weighted degree \(L+1\). Then \(\mathcal{Z}\)
and \(\mathcal{Z}'\) are quasismooth of dimensions~\(1\) and~\(0\),
respectively, without further assumptions.
\end{proposition}

\begin{proof}
The \((m+1)\times(m+1)\) minors of \(C\) and the \((m+2)\times(m+2)\) minors
of the augmented Vandermonde matrix
\(\widetilde{C}=(j^\nu)_{0\le\nu\le m+1}\) are all nonzero. If a point of
\(\mathcal{Z}\) satisfied both \(z_\rho=0\) and \(G_{m+1}(z)=0\), deleting
the last column of \(\widetilde{C}\) would leave an invertible
\((m+2)\times(m+2)\) matrix annihilating the nonzero vector
\((z_1^{a_1},\dots,z_{m+2}^{a_{m+2}})\). Hence \(\mathcal{Z}'\) is the
disjoint union of \(\mathcal{Z}\cap\{z_\rho=0\}\) and
\(\mathcal{Z}\cap\{G_{m+1}=0\}\).

On \(\mathcal{Z}\cap\{z_\rho=0\}\), we have \(G_{m+1}(z)\ne 0\) and
\(dP=G_{m+1}(z)\,dz_\rho\). The \(z_\rho\)-column of \((dG_0,\dots,dG_m)\)
vanishes because \(a_\rho\ge 2\). The remaining \(m+2\) coordinates are all
nonzero, so the full Jacobian has rank \(m+2\). On
\(\mathcal{Z}\cap\{G_{m+1}=0\}\), the same argument with maximal minors
shows that all \(\rho=m+3\) coordinates are nonzero. Since
\(dP=z_\rho\,dG_{m+1}\), the Jacobian \((dG_0,\dots,dG_m,dP)\) again has
full rank \(m+2\).
\end{proof}

\begin{example}[A curve completion with no weight-\(1\) coordinate]
\label{ex:no-weight-one}
Take \(m=3\), \(\rho=6\), and \(\mathbf{a}=(3,3,3,2,2,2)\). Then \(L=6\),
\(\mathbf{w}=(2,2,2,3,3,3)\), \(A=15-6=9\), \(N_{\mathrm{wt}}=6\), and
\(N_{\mathrm{wt}}\mid(m+A)=12\). We have \(s_i=1\) for every index, so
\(Z\subset\PP_{\mathbf{w},\reg}\). The degree-\(7\) monomials \(z_i^2 z_j\)
(\(i\in\{1,2,3\}\), \(j\in\{4,5,6\}\)) have base locus
\(\{z_1=z_2=z_3=0\}\cup\{z_4=z_5=z_6=0\}\). It is disjoint from \(Z\) since
at most one coordinate vanishes at any point of \(Z\). By Bertini's theorem,
a general degree-\(7\) form \(P\) cuts \(Z\) transversely in
\(M=D_{\mathrm{cov}}(1+1/L)=36\cdot 7/6=42\) smooth points.
Formula~\eqref{eq:gen-curve-genus} gives \(g=1+18(4-3/3-3/2)=28>0\).
\end{example}

\section{Exact reduced denominator, clearing factors, and persistent negativity}
\label{sec:denominator}

\subsection{Cyclotomic divisibility and hard Lefschetz}
\label{subsec:HL-lemma}

One band suffices to rule out cancellation of a cyclotomic factor.
Controlling signs after division requires a second ingredient, the
hard Lefschetz theorem for the clearing factor.

\begin{lemma}[Bivariate irreducibility of cyclotomic factors]
\label{lem:bivar-irred}
For every integer \(e\ge 2\), the cyclotomic polynomial \(\Phi_e(uv)\) is
irreducible in \(\QQ[u,v]\). Consequently, a polynomial
\(F(u,v)=\sum_\delta w_\delta(u,v)F_\delta(t)\in\QQ[u,v]\) is divisible
by \(\Phi_e(uv)\) in \(\QQ[u,v]\) if and only if \(\Phi_e(t)\mid F_\delta(t)\)
in \(\QQ[t]\) for every Hodge band \(\delta\).
\end{lemma}

\begin{proof}
Work first in \(\QQ[u,u^{-1},v]=\QQ[u,u^{-1},t]\), where \(t=uv\).
The polynomial \(\Phi_e(t)\) is irreducible over \(\QQ\) and hence
over \(\QQ(u)\). Since it is monic in \(t\), it is irreducible in
\(\QQ[u,u^{-1},t]\). Thus if \(\Phi_e(uv)=G(u,v)H(u,v)\) in
\(\QQ[u,v]\), one factor, say \(G\), is a unit in
\(\QQ[u,u^{-1},t]\). It follows that \(G=c u^k\) for some \(c\in\QQ^\times\)
and \(k\in\ZZ_{\ge 0}\). Since \(\Phi_e(0)=1\ne 0\), we have \(G(0,0)\ne 0\),
so \(k=0\) and \(G\in\QQ^\times\).

Multiplication by \(\Phi_e(uv)\) preserves each offset \(p-q=\delta\).
Thus \(F=\Phi_e(uv)Q\) in \(\QQ[u,v]\) if and only if
\(F_\delta(t)=\Phi_e(t)Q_\delta(t)\) for every \(\delta\).
\end{proof}

\begin{lemma}[Nonnegativity of the quotient in each band]
\label{lem:HL-quotient}
Let \(T\) be a smooth connected projective complex variety of dimension
\(s\), and let \(A\ge 1\) be an integer such that \([A]_{uv}\mid\HH(T;u,v)\)
in \(\QQ[u,v]\). Then \(B(u,v):=\HH(T;u,v)/[A]_{uv}\) lies in
\(\ZZ_{\ge 0}[u,v]\).
\end{lemma}

\begin{proof}
Fix an offset \(\delta\in\ZZ\). If the \(\delta\)-band \(H_\delta(t)\)
of \(\HH(T;u,v)\) vanishes, then \(B_\delta(t)=0\). Otherwise write
\(H_\delta(t)=\sum_{j=0}^{D}a_j t^j\), where \(D:=s-|\delta|\), and put
\(a_j:=0\) outside \(0\le j\le D\). By Lemma~\ref{lem:bivar-irred},
\([A]_t\) divides \(H_\delta(t)\) in \(\QQ[t]\), so
\(D\ge\deg H_\delta\ge A-1\ge 0\). On the smooth projective variety \(T\) of
dimension \(s\), Hodge symmetry and Poincar\'e duality give
\(a_j=a_{D-j}\) for all \(j\), and hard Lefschetz gives
\(a_j\ge a_{j-1}\) for \(0\le j\le D/2\)~\cite[Section~6.2]{Voi02}.

Since \([A]_t\in\ZZ[t]\) is monic and palindromic of degree \(A-1\),
the quotient \(B_\delta(t)=\sum_{j=0}^{D-A+1}b_j t^j\) has integral
coefficients with \(b_j=b_{D-A+1-j}\), where we pad the coefficient
sequence with zeros as necessary. Comparing coefficients in
\((1-t)\sum a_j t^j=(1-t^A)\sum b_j t^j\) gives
\[
  b_j=b_{j-A}+(a_j-a_{j-1})
  \qquad (j\ge 0,\; b_i:=0\text{ for }i<0).
\]
Since \((D-A+1)/2\le D/2\), we have \(a_j-a_{j-1}\ge 0\) for
\(0\le j\le(D-A+1)/2\). Induction on \(j\) gives \(b_j\ge 0\)
for \(0\le j\le(D-A+1)/2\). The symmetry \(b_j=b_{D-A+1-j}\)
then gives \(b_j\ge 0\) for the remaining indices \(j\).
\end{proof}

\subsection{The reduced denominator and the signs of the outermost bands}
\label{subsec:proof-general-main}

The common denominator in Theorem~\ref{thm:general-main}(1) is
reduced under the hypotheses of part~(3). The same two bands that
rule out cancellation also account for persistence.

\begin{proof}[Proof of Theorem~\ref{thm:general-main}]
Part~(1) follows from Proposition~\ref{prop:stack-geometry} and
Theorem~\ref{thm:weighted-yh}.

\emph{Part~(2).} If \(A=1\), then \([A]_t=1\) and \([A-1]_t=0\).
The only term with a minus sign in~\eqref{eq:N-split} vanishes, leaving
\[
  \HS(Y_P;u,v)
  =[m+1]_t[\rho]_t+t^{m+1}\HH(Z')
   +\sum_{\theta}t^{(1-\theta)+\sigma_\theta}\mathcal{D}_{I_\theta}
   +\sum_{\theta}t^{m\theta+\sigma_\theta}[\mu_\theta]_t.
\]
By hypothesis, \(\mathcal{Z}'\) is a smooth proper Deligne--Mumford
stack. For every \(\theta\) the same holds for
\(\mathcal{Z}_{I_\theta}=V(G_\nu|_{I_\theta})\subset\mathcal{P}_{I_\theta}\).
Indeed, this substack is empty if \(|I_\theta|\le m+1\). Otherwise,
every point has at least \(m+2\) nonzero coordinates in \(I_\theta\)
by the condition on the minors of \(C\), so the Jacobian has rank
\(m+1\). The coarse spaces \(Z'\) and \(Z_{I_\theta}\) are thus
projective with at most finite quotient singularities. Their rational
cohomology is pure, and \(\HH(Z'),\HH(Z_{I_\theta})\in\ZZ_{\ge 0}[u,v]\).

The equality \(K_{\mathcal{K}}=\pi^*K_{Y_P}\) expresses crepancy. Accordingly,
\(\HS(Y_P)\) is the orbifold Hodge polynomial of \(\mathcal{K}\)
by~\cite[Theorem~88]{Yas06} (Theorem~4.19 in
\texttt{arXiv:math/0312115v5}). Thus \(\HS(Y_P)\in\ZZ_{\ge 0}[u,v]\).
For \(r=1\) the polynomial is diagonal, since \(\dim Z'=0\) and \(\dim Z_{I_\theta}\le 0\).
Multiplication by \(\HH(T)\in\ZZ_{\ge 0}[u,v]\) preserves nonnegativity
for every smooth projective \(T\).

\emph{Part~(3).} Suppose \(A\ge 2\) and \(p_g(Z)=h^{r,0}(Z)>0\), with
\(r=\dim Z=\rho-m-2\ge 1\). We first bound the Hodge offsets \(p-q\)
of the terms in~\eqref{eq:N-split}.
\begin{itemize}
\item The terms \([m][\rho]\), \([A]t^m[\rho]\), \([m][\mu_\theta]\),
and \([\mu_\theta]\) have offset \(\delta=0\).
\item The projective variety \(Z'\) has dimension \(r-1\) and at most
finite quotient singularities. Its cohomology is supported in
bidegrees \(0\le p,q\le r-1\), so every term of \(\HH(Z')\) has
\(|p-q|\le r-1<r\).
\item For every nonidentity \(\theta\) we have \(|I_\theta|\le\rho-1\).
The finite power map \(\phi\) sends \(Z_{I_\theta}\), if nonempty, onto a linear
subspace of dimension at most \(|I_\theta|-m-2\le\rho-m-3=r-1\)
(the locus is empty if \(|I_\theta|\le m+1\)). Thus the source is projective
of dimension at most \(r-1\) with at most finite quotient singularities,
and every term of \(\HH(Z_{I_\theta})\) satisfies \(|p-q|\le r-1<r\).
\item The projective variety \(Z\) has dimension \(r\) and at most
finite quotient singularities. Its Hodge polynomial \(\HH(Z)\) is supported
in \(0\le p,q\le r\). Hence the only term of offset \(\delta=r\) is
\(h^{r,0}(Z)u^r=p_g(Z)u^r\), with conjugate term \(p_g(Z)v^r\) of offset \(\delta=-r\).
\end{itemize}
It follows that \(\mathcal{N}(u,v)\) vanishes in every band with
\(|\delta|>r\). Its bands of offsets \(\delta=\pm r\) are
\begin{equation}\label{eq:N-outer-band}
  \mathcal{N}_{\pm r}(t)=-p_g(Z)\,t^{m+1}[A-1]_t.
\end{equation}
We have \([A]_t=\prod_{e\mid A,\,e>1}\Phi_e(t)\),
\([A]_t-t[A-1]_t=1\), \([A]_0=1\), and \(p_g(Z)>0\).
Hence no factor \(\Phi_e(t)\) with \(e\mid A\) and \(e>1\) divides
\(\mathcal{N}_r(t)\). By Lemma~\ref{lem:bivar-irred}, none can cancel
in the bivariate expression \(\HS(Y_P;u,v)=\mathcal{N}(u,v)/[A]_{uv}\).
Unique factorization in \(\QQ[u,v]\) therefore gives the reduced
denominator \([A]_{uv}\). Equivalently, for every nontrivial \(A\)-th root of
unity \(\zeta\), the coefficient of \(u^r\) in \(\mathcal N(u,\zeta/u)\) equals
\(p_g(Z)\zeta^m\ne0\). The pole at the generic point of each divisor
\(uv=\zeta\) is simple.

Let \(T\) be smooth, connected, and projective of dimension \(s\).
By multiplicativity of the stringy \(E\)-function under products with
smooth varieties, \(\HS(Y_P\times T)=\HS(Y_P)\HH(T)\)
is a polynomial if and only if \([A]_{uv}\mid\HH(T;u,v)\) in \(\QQ[u,v]\).
Suppose this divisibility holds and write
\(B(u,v):=\HH(T;u,v)/[A]_{uv}=\sum_\delta w_\delta B_\delta(t)\).
Lemma~\ref{lem:HL-quotient} gives \(B\in\ZZ_{\ge 0}[u,v]\).
Since \(T\) is nonempty and connected, \(h^{0,0}(T)=1\).
Thus \(B_0(0)=1\) and \(\Delta:=\max\{\delta\ge 0:B_\delta(t)\ne 0\}\ge 0\)
is well defined.

Offsets add in the product \(\HS(Y_P\times T)=\mathcal{N}(u,v)B(u,v)\).
The largest offset of \(\mathcal{N}\) is \(r\) and that of \(B\) is \(\Delta\).
Hence the only contribution to the \((\Delta+r)\)-band comes from
\(\mathcal{N}_r\) and \(B_\Delta\), giving
\[
  \bigl(\HS(Y_P\times T)\bigr)_{\Delta+r}(t)
  =-p_g(Z)\,t^{m+1}[A-1]_t\,B_\Delta(t),
\]
with the same formula at offset \(-(\Delta+r)\) by Hodge symmetry.
Since \(p_g(Z)>0\), \(A\ge 2\), and \(B_\Delta\in\ZZ_{\ge 0}[t]\setminus\{0\}\),
both outermost bands are nonzero and all their nonzero coefficients
are strictly negative.

It remains to bound the dimension of a clearing factor. The polynomial
\([A]_t\) divides the diagonal band \(H_0(t)\) of \(\HH(T)\), which has
constant term \(h^{0,0}(T)=1\) and degree \(s=\dim T\). Thus
\(s\ge A-1\). For every nonzero off-diagonal band,
Lemma~\ref{lem:bivar-irred} and the bounds on Hodge bidegrees give
\[
  A-1\le\deg H_\delta\le s-|\delta|\le s-1.
\]
If \(s=A-1\), all off-diagonal bands vanish, and the degree and
constant term force \(H_0=[A]_t\). Conversely, \(\HH(T)=[A]\)
implies \(s=A-1\). The factor \(\PP^{A-1}\) attains this minimum,
giving product dimension \(n_Y+A-1=2m+r+A\).
A clearing factor with nondiagonal Hodge polynomial must satisfy
\(s\ge A\). Equality holds for \(\PP^{A-1}\times C_1\), whose Hodge
polynomial is \([A]_t(1+u+v+t)\) for any elliptic curve \(C_1\).

\emph{Part~(4).} Proposition~\ref{prop:curve-existence} supplies the
curve construction. Proposition~\ref{prop:sharpness}(1) gives a surface
\(Z\) with \(p_g(Z)=0\) for which persistence fails. This example
alone gives no general conclusion when \(p_g(Z)=0\).
\end{proof}

\subsection{The role of geometric genus in the surface case}
\label{subsec:sharpness}

\begin{proposition}[Three surface examples]
\label{prop:sharpness}
Let \(m=1\) and \(\rho=5\), so that \(r=\dim Z=2\) and \(n_Y=5\).
Take a general \(2\times 5\) matrix \(C\) and a general degree-\((L+1)\) form \(P\).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Failure of persistence at \(p_g(Z)=0\).}
For \(\mathbf{a}=(2,2,2,2,2)\) (\(\mathbf{w}=(1^5)\), \(L=2\), \(A=3\)),
the smooth del Pezzo surface \(Z=\mathrm{CI}(2,2)\subset\PP^4\) has
\(\HH(Z)=1+6t+t^2\) and \(p_g(Z)=0\). The curve \(Z'=Z\cap V(P)\) is smooth
of genus \(13\), and
\begin{equation}\label{eq:dp-counterexample}
  [3]_t\,\HS(Y_P)=D(t)+13t^2[3]_t(u+v),\qquad
  D(t):=1+2t+3t^2-t^3-t^4+3t^5+2t^6+t^7.
\end{equation}
The reduced denominator of \(\HS(Y_P)\) is exactly \([3]_t\).
For \(T=\PP^2\) we obtain \(\hst^{3,3}(Y_P\times\PP^2)=\hst^{4,4}(Y_P\times\PP^2)=-1\).
For \(T=\PP^2\times\PP^2\), however, all coefficients are nonnegative.
Indeed, \(\HS(Y_P\times\PP^2\times\PP^2)\in\ZZ_{\ge 0}[u,v]\) has diagonal band
\(1+3t+6t^2+4t^3+t^4+t^5+4t^6+6t^7+3t^8+t^9\), with strictly
positive coefficients, and off-diagonal part \(13t^2[3]_t^2(u+v)\).
\item \emph{Persistence at \(p_g(Z)>0\).}
For \(\mathbf{a}=(2,2,4,4,4)\) (\(\mathbf{w}=(2,2,1,1,1)\), \(L=4\),
\(A=3\), \(N_{\mathrm{wt}}=2\)), the smooth surface \(Z\) has
\(K_Z=\mathcal{O}_Z(1)\), \(p_g(Z)=h^{2,0}(Z)=3\), and \(h^{1,1}(Z)=36\).
The curve \(Z'\) is smooth of genus \(61\), and
\begin{equation}\label{eq:yh-22444}
  [3]_t\,\HS(Y_P)=1+2t+4t^2-28t^3-28t^4+4t^5+2t^6+t^7
  +61t^2[3]_t(u+v)-3t^2[2]_t(u^2+v^2).
\end{equation}
For \(T=\PP^2\) we obtain \(\hst^{4,2}=\hst^{2,4}=\hst^{5,3}=\hst^{3,5}=-3\) and
\(\hst^{3,3}=\hst^{4,4}=-28\). By Theorem~\ref{thm:general-main}(3), every smooth
connected projective clearing factor leaves strictly negative
coefficients in the two bands \(\pm(\Delta+2)\).
\item \emph{A nondiagonal example with \(A=1\).}
For \(\mathbf{a}=(6,6,6,3,3)\) (\(\mathbf{w}=(1,1,1,2,2)\), \(L=6\),
\(A=1\), \(N_{\mathrm{wt}}=2\)), the smooth surface \(Z\) has \(p_g(Z)=50\)
and \(Z'\) is a smooth curve of genus \(379\). We have
\(\HS(Y_P)\in\ZZ_{\ge 0}[u,v]\), with nonzero off-diagonal bands
\(p-q=\pm 1\) contributed by \(t^2\HH(Z')\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The ambient space \(\mathcal{P}_{\mathbf{w}}=\PP^4\) has no twisted sectors.
The smooth intersection of two quadrics \(Z\subset\PP^4\) is a del Pezzo
surface of degree \(4\), isomorphic to the blowup of \(\PP^2\) at \(5\) points.
Thus \(\HH(Z)=1+6t+t^2\). A general cubic \(P\) cuts out a smooth curve
\(Z'\) of degree \(12\) with \(K_{Z'}=\mathcal{O}_{Z'}(2)\).
It follows that \(2g(Z')-2=24\), so \(g(Z')=13\) and
\(\HH(Z')=1+t+13(u+v)\). Substitution in~\eqref{eq:N-split} gives
\[
  \mathcal{N}=[1][5]+[3]t[5]+[3]t^2(1+t+13(u+v))-t^2[2](1+6t+t^2)
  =D(t)+13t^2[3]_t(u+v),
\]
which proves~\eqref{eq:dp-counterexample}. Division of \(D(t)\) by
\([3]_t=1+t+t^2\) leaves the remainder \(-4(1+t)\ne 0\).
Thus \(\Phi_3(t)\nmid D(t)\) and the reduced denominator is \([3]_t\).
Multiplication by \([3]_t\) gives the stringy Hodge polynomial of
\(Y_P\times\PP^2\), with coefficient \(-1\) at the two bidegrees
\((3,3),(4,4)\). Multiplying again by \([3]_t\) gives diagonal band
\(D(t)[3]_t=1+3t+6t^2+4t^3+t^4+t^5+4t^6+6t^7+3t^8+t^9\)
and off-diagonal part \(13t^2[3]_t^2(u+v)\). Hence
\(\HS(Y_P\times\PP^2\times\PP^2)\in\ZZ_{\ge 0}[u,v]\).

(2) On the weight-\(2\) line \(L_2=\{z_3=z_4=z_5=0\}\subset\PP(2,2,1,1,1)\),
the equations \(G_0=G_1=0\) form a nonsingular \(2\times 2\) linear system
in \((z_1^2,z_2^2)\). Thus \(Z\cap L_2=\varnothing\) and \(Z\) is a smooth
projective surface in \(\PP(2,2,1,1,1)_{\reg}\). By adjunction,
\(K_Z=\mathcal{O}_Z(8-7)=\mathcal{O}_Z(1)\). Consequently
\(p_g(Z)=h^0(Z,\mathcal{O}_Z(1))=3\), with basis \(z_3,z_4,z_5\),
and \(h^{1,0}(Z)=0\) by weak Lefschetz. Writing \(\eta:=c_1(\mathcal{O}_Z(1))\),
we have \(\int_Z\eta^2=4^2/(2\cdot 2)=4\). The expansion
\(c(T_Z)=(1+2\eta)^2(1+\eta)^3/(1+4\eta)^2=1-\eta+11\eta^2\)
gives \(e(Z)=44\) and hence \(h^{1,1}(Z)=44-2-6=36\).

Since \(Z\cap L_2=\varnothing\), the system \(|\mathcal{O}_Z(5)|\) is base-point-free.
A general quintic \(P\) therefore cuts out a smooth curve \(Z'\) with
\(\deg\mathcal{O}_{Z'}(1)=20\) and \(K_{Z'}=\mathcal{O}_{Z'}(6)\). Its genus is \(g(Z')=1+60=61\).
The only nonidentity angle is \(\theta=1/2\), for which \(I_{1/2}=\{1,2\}\),
\(Z_{I_{1/2}}=\varnothing\), \(\mathcal{D}_{I_{1/2}}=[2]_t\), and \(\sigma_{1/2}=3/2\).
The inner and outer shifts are \(3(1/2)+3/2=3\) and \(1/2+3/2=2\), respectively.
Substitution in~\eqref{eq:N-split} gives~\eqref{eq:yh-22444}.

(3) On the line \(\{z_1=z_2=z_3=0\}\subset\PP(1,1,1,2,2)\),
the equations \(G_0=G_1=0\) again form a nonsingular \(2\times 2\)
linear system, now in \((z_4^3,z_5^3)\). As in~(2), \(Z\) is a smooth surface
in the smooth locus of the ambient space. Adjunction gives
\(K_Z=\mathcal{O}_Z(12-7)=\mathcal{O}_Z(5)\). The degree is \(\int_Z\eta^2=6^2/(2\cdot 2)=9\),
and counting weighted monomials gives
\(p_g(Z)=h^0(\PP(1,1,1,2,2),\mathcal{O}(5))=21+20+9=50\).
A general degree-\(7\) form \(P\) cuts out a smooth curve \(Z'\) with
\(\deg\mathcal{O}_{Z'}(1)=63\) and \(K_{Z'}=\mathcal{O}_{Z'}(12)\), so its genus is
\(g(Z')=1+12\cdot 63/2=379\). By Theorem~\ref{thm:general-main}(2),
\(\HS(Y_P)\in\ZZ_{\ge 0}[u,v]\). The term \(t^2\HH(Z')\) contributes
\(379t^2(u+v)\) to the bands \(\pm 1\).
\end{proof}

\section{Toroidal SNC resolution and sharp thresholds for the two-weight multi-light family}
\label{sec:two-weight}

For the family \((a^n,(ad)^\ell)\)
of~\eqref{eq:two-weight-admissible}--\eqref{eq:two-weight-invs},
we construct a projective toroidal complete exceptional-SNC resolution
whose strata give an independent derivation of~\eqref{eq:two-weight-Hst}.

\subsection{Parameter arithmetic and the auxiliary curve \texorpdfstring{\(Z\)}{Z}}
\label{subsec:two-weight-curve}

\begin{lemma}[Arithmetic of admissible two-weight parameters]
\label{lem:param-arithmetic}
Suppose that \((n,\ell,a,d)\) satisfies~\eqref{eq:two-weight-admissible},
and write \(\lambda_i:=\ell+(d-i)c=A-ic\) for \(0\le i\le d-1\).
\begin{enumerate}[label=(\arabic*)]
\item \(m=n+\ell-3\ge 1\) and \(N=2m+2\ge 4\).
\item If \(\ell=2\), then \(c=n-a\ge 0\), \(n\ge a\ge 2\), \(m=n-1\ge 1\),
\(A=2+dc\ge 2\), and \(n+1=dq\).
\item We have \(\lambda_0=A\ge 1\) and \(\lambda_i\ge 2\) for all
\(1\le i\le d-1\). Equivalently, every exponent \(\ell+ic\)
(\(1\le i\le d-1\)) in \(\Sigma(t)\) is at least~\(2\).
\item Among \(\lambda_0,\dots,\lambda_{d-1},q\), only \(\lambda_0\) (if
\(A=1\)) and \(q\) (if \(q=1\)) can equal~\(1\). These cases are
mutually exclusive, since \(A=1\implies q\ge 2\).
\item The genus \(g\) in~\eqref{eq:two-weight-invs} is an integer with \(g\ge 9\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) For \(\ell\ge 3\), we have \(m=n+\ell-3\ge 1\).
For \(\ell=2\), the inequality \(c\le -1\) would imply \(A=2+dc\le 0\),
contrary to \(A\ge 1\). Thus \(c\ge 0\), \(n\ge a\ge 2\),
\(m=n-1\ge 1\), \(A=2+dc\ge 2\), and \(m+\ell=n+1=dq\).

(3) If \(c\ge 0\), then \(\lambda_0\ge\cdots\ge\lambda_{d-1}=\ell+c\ge 2\).
If \(c\le -1\), then \(\lambda_0=A<\lambda_1<\cdots<\lambda_{d-1}\), so
\(\lambda_i=A-ic\ge 1+1=2\) for all \(i\ge 1\). Since
\(\{\ell+ic:1\le i\le d-1\}=\{\lambda_{d-1},\dots,\lambda_1\}\), every
exponent of \(\Sigma(t)\) is at least~\(2\).

(4) If \(A=1\), then \(\ell\ge 3\) by~(2), and
\(d(a-n)=\ell-1\ge 2\) implies \(d\le\ell-1\).
It follows that \(dq=n+2\ell-3\ge 2(\ell-1)\ge 2d\), so \(q\ge 2\).

(5) Set
\(K:=D_{\mathrm{cov}}(n+\ell-2)-n(D_{\mathrm{cov}}/a)-\ell(D_{\mathrm{cov}}/L)\).
If \(2\mid a\), then \(2\mid L\) and \(2\mid a^n\), so all three terms
of \(K\) are even. If \(a\) is odd and \(2\mid d\), then \(2\mid L\)
makes the first two terms even. The last term \(\ell a^n L^{\ell-2}\)
is even because either \(\ell=2\) or \(2\mid L^{\ell-2}\). If \(a,d\)
are both odd, then \(D_{\mathrm{cov}}\) is odd and
\(K\equiv(n+\ell-2)-n-\ell=-2\equiv 0\pmod 2\).
Thus \(g=1+K/2\in\ZZ\).

For the bound, use \(1-1/a\ge 1/2\) and \(1-1/L\ge 3/4\).
If \(\ell=2\) and \(n=2\), admissibility forces \(a=2,d=3\), so \(g=9\).
If \(\ell=2\) and \(n\ge 3\), then \(D_{\mathrm{cov}}\ge 2^3\cdot 4=32\)
and \(n+\ell-2-n/a-\ell/L\ge 3/2+3/2-2=1\), whence \(g\ge 17\).
If \(\ell\ge 3\), then \(D_{\mathrm{cov}}\ge 2\cdot 4^2=32\) and the
factor in parentheses in the genus formula is \(\ge 1/2+9/4-2=3/4\), so \(g\ge 13\). In all cases \(g\ge 9\).
\end{proof}

Let \(W:=\PP(d^n,1^\ell)\), with coordinates
\((x_1,\dots,x_n;y_1,\dots,y_\ell)\) of weights \((d^n,1^\ell)\).
Its singular locus
\(W_{\mathrm{sing}}=\{y_1=\cdots=y_\ell=0\}\cong\PP^{n-1}\)
has codimension \(\ell\ge 2\).

\begin{proposition}[Geometry of \(Z\) and germ-preserving completions]
\label{prop:curve-Z}
Suppose that every \((m+1)\times(m+1)\) minor of the
\((m+1)\times(n+\ell)\) matrix \(C\) is nonzero.
\begin{enumerate}[label=(\arabic*)]
\item The curve \(Z=V(G_0,\dots,G_m)\subset W\) is smooth, irreducible,
projective, and contained in \(W_{\reg}\). Its genus is
\(g\) as in~\eqref{eq:two-weight-invs}. The linear system
\(|\mathcal{O}_W(L+1)|_Z|\) is base-point-free. Thus a general
degree-\((L+1)\) form \(P(x,y)\) cuts \(Z\) transversely in
\(M=(L+1)a^n L^{\ell-2}\) reduced points in \(W_{\reg}\).
\item The Vandermonde matrix \(C_{j,r}:=r^j\) and the form
\(P=y_1 G_{m+1}\) of Proposition~\ref{prop:curve-existence} give an
explicit transverse completion. More generally, consider any transverse
completion with \(P(x,y)=\sum_{r=1}^{n+\ell}\ell_r(y)\,z_r^{a_r}\),
where each \(\ell_r(y)\) is linear in \(y_1,\dots,y_\ell\) and
\(z=(x_1,\dots,x_n,y_1,\dots,y_\ell)\). The hypersurface \(Y\)
has, at each point \(p\in\Lambda=\{x=y=0\}\cong\PP^m_s\), the same
analytic germ as the unperturbed Brieskorn--Pham total space
\(\sum_{r=1}^{n+\ell}L_r(s)z_r^{a_r}=0\), where
\(L_r(s):=\sum_{j=0}^{m}C_{j,r}s_j\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since \(\ell\ge 2\), we have \(s_i=\gcd_{j\ne i}w_j=1\) for every
index, as deleting one weight always leaves a weight~\(1\).
Thus \(e_i=a_i\), and \(Z\subset W_{\reg}\) because at most
one coordinate vanishes at any point of \(Z\).
Proposition~\ref{prop:curve-invariants}(1) gives smoothness,
irreducibility, the genus \(g\), and the point count
\(M=(L+1)D_{\mathrm{cov}}/L=(L+1)a^n L^{\ell-2}\).
The sections \(y_1^{L+1},\dots,y_\ell^{L+1}\) have no common zero on \(Z\)
since \(\ell\ge 2\) and at most one coordinate vanishes. Thus
\(|\mathcal{O}_W(L+1)|_Z|\) is base-point-free, and Bertini's theorem
gives transversality for a general \(P\).

(2) Transversality for \(P=y_1 G_{m+1}\) follows from
Proposition~\ref{prop:curve-existence}. Fix \(p\in\Lambda=\PP^m_s\) and
work in a smooth affine chart of weight~\(1\) with \(s_{j_0}=1\).
Let \(I_0:=\{r:L_r(p)=0\}\). Since every \((m+1)\times(m+1)\) minor of
\(C\) is nonzero and \(p\ne 0\), we have \(k:=|I_0|\le m\), and the
\(k\) linear forms \(\{L_r(s)\}_{r\in I_0}\) have linearly independent
differentials at \(p\). Choose local affine coordinates
\((t_1,\dots,t_m)\) on \(\Lambda\) centered at \(p\) with
\(t_\nu=L_{r_\nu}(s)\) for \(I_0=\{r_1,\dots,r_k\}\).
Near \((p,0)\), set \(\tilde{t}_\nu:=t_\nu+\ell_{r_\nu}(y)\)
for \(1\le\nu\le k\), \(\tilde{t}_\nu:=t_\nu\) for \(k<\nu\le m\), and
\(\tilde{z}_r:=z_r\) for \(r\in I_0\). For \(r\notin I_0\), set
\[
  \tilde{z}_r:=\left(\frac{L_r(t)+\ell_r(y)}{L_r(\tilde{t})}\right)^{1/a_r}z_r,
\]
where we take the unique holomorphic \(a_r\)-th root with value~\(1\) at
\((p,0)\). Such a root exists since \(L_r(p)\ne 0\).
At \((p,0)\) the Jacobian is block upper triangular with identity
diagonal blocks, so this is a local holomorphic change of coordinates.
It carries \(\sum_r(L_r(t)+\ell_r(y))z_r^{a_r}=0\) to
\(\sum_r L_r(\tilde{t})\tilde{z}_r^{a_r}=0\).
\end{proof}

\begin{remark}
Proposition~\ref{prop:curve-Z}(2) asserts analytic germ preservation
only for perturbations
\(P=\sum_r\ell_r(y)z_r^{a_r}\), including the Vandermonde example
\(P=y_1 G_{m+1}\). For a transverse degree-\((L+1)\) form
\(P\), the global resolution, stringy \(E\)-function, and Gysin bounds below
require no further condition on \(P\).
\end{remark}

\subsection{Construction of the toroidal resolution}
\label{subsec:toroidal-res}

In the weighted blowup~\eqref{eq:blowup-torus}, the blowup coordinate
\(r\) gives \(x_i^{\mathrm{orig}}=r^d x_i\),
\(y_k^{\mathrm{orig}}=r y_k\), and \(s_j^{\mathrm{orig}}=s_j\).
The bidegrees are \(\deg(s_j)=(1,0)\), \(\deg(r)=(1,-1)\),
\(\deg(x_i)=(0,d)\), and \(\deg(y_k)=(0,1)\). We use the rational classes
\(s:=c_1(\mathcal{O}(d,0))/d\) and \(h:=c_1(\mathcal{O}(0,d))\)
on the coarse space \(K\) of
\(\mathcal{K}=V(\sum_{j=0}^{m}s_j G_j(x,y)+r P(x,y))\).
The horizontal divisor is \(D_0=\{r=0\}\subset K\).

\begin{proposition}[A projective toroidal complete exceptional-SNC resolution]
\label{prop:graph-and-resolution}
Let \((n,\ell,a,d)\) satisfy~\eqref{eq:two-weight-admissible}, and let
\(Y=Y_P\) be a transverse two-weight completion.
\begin{enumerate}[label=(\arabic*)]
\item The locus in \(\mathcal{K}\) with nontrivial stabilizer is the
union of two disjoint smooth substacks over \(\{y_1=\cdots=y_\ell=0\}\).
\begin{itemize}
\item The inner locus \(\mathcal{Q}\subset\mathcal{D}_0\) has coarse
space \(Q=\PP_{\PP^{n-1}}(\mathcal{E}^\vee)\), a \(\PP^{m-1}\)-bundle
over \(\PP^{n-1}_x\), where
\(\mathcal{E}:=\ker(\mathcal{O}_{\PP^{n-1}}^{\oplus(m+1)}\to\mathcal{O}_{\PP^{n-1}}(a))\).
The transverse \(\mu_d\)-quotient has type \(\frac{1}{d}(-1,1^\ell)\)
in the coordinates \((r,y_1,\dots,y_\ell)\).
\item The outer locus \(\mathcal{B}=\{s=0,\,y=0,\,r\ne 0\}\) has coarse
space \(B\cong\PP^{n-1}_x\). The transverse \(\mu_d\)-quotient has type
\(\frac{1}{d}(1^{m+\ell})\), and \(s|_B=h/d\).
\end{itemize}
\item Perform successive star subdivisions of the
\(\frac{1}{d}(-1,1^\ell)\) cone along \(Q\) at the primitive rays
\begin{equation}\label{eq:toric-rays}
  v_i:=\frac{1}{d}(d-i,\underbrace{i,\dots,i}_{\ell})
  \qquad (1\le i\le d-1)
\end{equation}
and blow up the reduced outer center \(B\subset K\).
This gives a projective complete exceptional-SNC resolution
\(f\colon\widetilde{Y}\to Y\) whose exceptional locus
has two disjoint parts.
\begin{itemize}
\item A chain of \(d\) smooth prime divisors \(D=V_0,V_1,\dots,V_{d-1}\)
lies over \(\Lambda\). Here \(V_0=D\) is the strict transform of \(D_0\),
and \(V_1,\dots,V_{d-1}\) lie over \(Q\). Only adjacent divisors meet, with
\(Q_i:=V_i\cap V_{i+1}\cong Q\times\PP^{\ell-1}\) for \(0\le i\le d-2\).
Each map \(V_i\to Q\) for \(1\le i\le d-2\) has fiber
\(\PP(\mathcal{O}_{\PP^{\ell-1}}\oplus\mathcal{O}_{\PP^{\ell-1}}(d-i))\).
Globally, its source is a \(\PP^1\)-bundle over
\(Q\times\PP^{\ell-1}\) with disjoint sections \(Q_{i-1}\) and \(Q_i\).
The last map \(V_{d-1}\to Q\) is a \(\PP^\ell\)-bundle with relative
hyperplane \(Q_{d-2}\).
\item The other component is a smooth \(\PP^{m+\ell-1}\)-bundle
\(F\to B\) with base \(B\).
\end{itemize}
The log discrepancies are \(\lambda_i=\ell+(d-i)c=A-ic\ge 1\)
for \(0\le i\le d-1\) and \(\lambda_F=q=(m+\ell)/d\ge 1\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Proposition~\ref{prop:stack-geometry}(1) applied to
\(\mathbf{w}=(d^n,1^\ell)\), a nonidentity stabilizer element requires
\(y_1=\cdots=y_\ell=0\) and \(\mu=\zeta\in\mu_d\setminus\{1\}\).
Since \(m+1=n+\ell-2\ge n\), the \(n\) heavy columns of \(C\) are linearly
independent. Thus \((G_0(x,0),\dots,G_m(x,0))\ne 0\) everywhere on
\(\PP^{n-1}_x\).

On \(\{r=0,y=0\}\), setting \(s_{j_0}=1\) forces \(\lambda=1\).
The stabilizer \(\mu=\zeta\in\mu_d\) acts on
\((r,y_1,\dots,y_\ell)\) with weights \((-1,1^\ell)\).
The equation \(\sum_j s_j G_j(x,0)=0\) defines
\(Q=\PP_{\PP^{n-1}}(\mathcal{E}^\vee)\) in Grothendieck's quotient
convention. Some \(G_k(x,0)\) with \(k\ne j_0\) is nonzero, since
otherwise the equation would force \(G_{j_0}(x,0)=0\) as well.
We can therefore eliminate \(s_k\) equivariantly.

On \(\{r\ne 0,y=0\}\), setting \(r=1\) forces \(\lambda=\mu=\zeta\),
with fixed locus \(B=\{s=y=0\}\cong\PP^{n-1}_x\).
Since \(P(x,0)\equiv 0\), we can eliminate a coordinate \(s_j\) with
\(G_j(x,0)\ne 0\) equivariantly. The remaining \(m\) coordinates \(s_\nu\)
and \(\ell\) coordinates \(y_k\) all have \(\mu_d\)-weight~\(+1\), so
the transverse quotient is \(\frac{1}{d}(1^{m+\ell})\).
Finally, \(r\ne 0\) on \(B\) implies \(s|_B=h/d\).

(2) To prove projectivity of \(K\), recall that \(\widetilde{\mathcal{P}}\) is the \(\PP^{m+1}\)-bundle
\(\underline{\Proj}_{\mathcal{P}_{\mathbf{w}}}\operatorname{Sym}^\bullet(\mathcal{O}_{\mathcal{P}_{\mathbf{w}}}^{\oplus(m+1)}\oplus\mathcal{O}_{\mathcal{P}_{\mathbf{w}}}(1))\)
over the proper stack \(\mathcal{P}_{\mathbf{w}}\).
Hence \(\widetilde{\mathcal{P}}\) is proper over \(\CC\), and its coarse
moduli space \(\widetilde{P}\) is a proper scheme over \(\CC\), covered by
the affine quotients of the standard coordinate charts.
The \(\GGm^2\)-invariant map \((s,r;x,y)\mapsto([s:r^d x:ry],[x:y])\)
avoids the irrelevant loci because \((s,r)\ne 0\) and \((x,y)\ne 0\).
It descends to a proper morphism
\(\Phi\colon\widetilde{P}\to\PP(1^{m+1},\mathbf{w})\times W\).

To see that \(\Phi\) is injective on points, suppose
\(\Phi(s_1,r_1;x_1,y_1)=\Phi(s_2,r_2;x_2,y_2)\). Then
\((x_2,y_2)=(\beta^d x_1,\beta y_1)\) and
\((s_2,r_2^d x_2,r_2 y_2)=(\alpha s_1,\alpha^d r_1^d x_1,\alpha r_1 y_1)\)
for some \(\alpha,\beta\in\CC^\times\). If \(y_1\ne 0\) or \(r_1=0\),
then \(r_2=\alpha\beta^{-1}r_1\), so \((\alpha,\beta)\) relates the two
representatives. If \(y_1=0\) and \(r_1\ne 0\), then \(x_1\ne 0\) and
\((r_2\beta)^d=(\alpha r_1)^d\). Thus \(r_2=\zeta\alpha\beta^{-1}r_1\)
for some \(\zeta\in\mu_d\), and \((\alpha,\zeta^{-1}\beta)\) relates
the representatives. Hence \(\Phi\) is proper and quasi-finite, so it
is finite. Since \(\PP(1^{m+1},\mathbf{w})\times W\) is projective,
\(\widetilde{P}\) and its closed subvariety \(K\) are projective.
As \(Y\) is separated, \(K\to Y\) is projective.

Along \(B\), blowing up the vertex of the scalar quotient
\(\frac{1}{d}(1^{m+\ell})\) gives the smooth \(\PP^{m+\ell-1}\)-bundle
\(F\to B\). The transverse model is
\(\operatorname{Tot}(\mathcal{O}_{\PP^{m+\ell-1}}(-d))\).
In \(T_0:=\operatorname{Tot}(\mathcal{O}_{\PP^{m+\ell-1}}(-d))\), the
zero section \(F_0\) has normal bundle \(\mathcal{O}_{F_0}(-d)\), so
adjunction gives
\(K_{T_0}|_{F_0}=\mathcal{O}_{F_0}(d-(m+\ell))=(q-1)F_0|_{F_0}\).
The canonical bundle \(K_{\AAsp^{m+\ell}/\mu_d}\) is trivial since
\(d\mid(m+\ell)\). Thus \(F\) has discrepancy \(q-1\) and log discrepancy
\(\lambda_F=(m+\ell)/d=q\ge 1\) (cf.~\cite[Section~11.4]{CLS11}).

Along \(Q\), the transverse cyclic quotient \(\frac{1}{d}(-1,1^\ell)\)
corresponds to the cone \(\sigma_0=\langle v_0,e_1,\dots,e_\ell\rangle\)
in the lattice \(N_{\mathrm{tor}}:=\ZZ^{\ell+1}+\ZZ v_1\).
Here \(v_0=e_0=(1,0^\ell)\) corresponds to \(D_0\), and
\(e_1,\dots,e_\ell\) correspond to \(\{y_k=0\}\). We have
\(v_i=iv_1-(i-1)e_0\in N_{\mathrm{tor}}\) for \(1\le i\le d-1\).
At each step, the residual cone
\(\sigma_{i-1}=\langle v_{i-1},e_1,\dots,e_\ell\rangle\) has normalized
lattice volume \(d-i+1\), and \(v_i\) satisfies the relation
\[
  v_i=\frac{d-i}{d-i+1}\,v_{i-1}+\frac{1}{d-i+1}\sum_{k=1}^{\ell}e_k.
\]
The star subdivision of \(\sigma_{i-1}\) at \(v_i\) gives \(\ell\)
regular cones \(\langle v_{i-1},v_i,e_1,\dots,\widehat{e_k},\dots,e_\ell\rangle\)
of volume \((d-i+1)\cdot\frac{1}{d-i+1}=1\) and the residual cone
\(\sigma_i=\langle v_i,e_1,\dots,e_\ell\rangle\) of volume \(d-i\).
At \(i=d-1\), the cone \(\sigma_{d-1}\) has volume~\(1\). The resulting
fan is smooth, with SNC boundary.

Since \(y_1,\dots,y_\ell\) have the same \(\GGm^2\)-bidegree \((0,1)\),
a change of normalized charts along \(Q\) rescales \(y_1,\dots,y_\ell\)
by a common unit and \(r\) by a unit. The unit multiplying each invariant
monomial is independent of the choice of \(d\)-th root. Thus the toric
subdivisions glue over \(Q\) and, together with the blowup along \(B\),
give a proper modification \(\widetilde{Y}\to K\) with smooth source,
isomorphic over the complement of \(Q\cup B\).

The star relations \(v_{i-1}+v_{i+1}=2v_i\) and
\(\sum_{k=1}^{\ell}e_k=(1-d+i)v_i+(d-i)v_{i+1}\) for \(1\le i\le d-2\),
together with \(v_{d-2}+\sum_{k=1}^{\ell}e_k=2v_{d-1}\), give
\(Q_i=V_i\cap V_{i+1}\cong Q\times\PP^{\ell-1}\)
via \([y_1:\cdots:y_\ell]\). They identify the fibers of the internal
maps \(V_i\to Q\) with
\(\PP(\mathcal{O}_{\PP^{\ell-1}}\oplus\mathcal{O}_{\PP^{\ell-1}}(d-i))\)
and show that \(V_{d-1}\to Q\) is a \(\PP^\ell\)-bundle.

To prove projectivity of \(\widetilde{Y}\to K\), consider the Cartier
divisor \(H_{\mathrm{rel}}:=-\sum_{i=1}^{d-1}c_i V_i-F\) on
\(\widetilde{Y}\), where \(c_i:=i(2d-i)\) and \(c_0:=0\).
Over each \(b\in B\), the restriction
\(H_{\mathrm{rel}}|_{F_b}=-F|_{F_b}\cong\mathcal{O}_{\PP^{m+\ell-1}}(d)\)
is ample. For each \(q\in Q\), the fiber is disjoint from \(F\).
The wall relations above determine the intersections of \(H_{\mathrm{rel}}\)
with the torus-invariant curves in this fiber.

On \(V_i|_q\) for \(1\le i\le d-2\), a \(\PP^1\)-fiber \(f_i\)
satisfies \(V_{i-1}\cdot f_i=V_{i+1}\cdot f_i=1\) and
\(V_i\cdot f_i=-2\). Thus
\(H_{\mathrm{rel}}\cdot f_i=2c_i-c_{i-1}-c_{i+1}=2>0\).
For a line \(L_i\) in the negative section \(Q_i|_q\cong\PP^{\ell-1}\),
we have \(V_i\cdot L_i=d-i-1\) and \(V_{i+1}\cdot L_i=-(d-i)\).
Hence \(H_{\mathrm{rel}}\cdot L_i=c_{i+1}(d-i)-c_i(d-i-1)>0\), since
\(c_{i+1}>c_i\ge 0\) and \(d-i>d-i-1\ge 1\).
Thus \(H_{\mathrm{rel}}|_{V_i|_q}\) is ample.
On \(V_{d-1}|_q\cong\PP^\ell\), a line \(L_{d-1}\) satisfies
\(V_{d-2}\cdot L_{d-1}=1\) and \(V_{d-1}\cdot L_{d-1}=-2\).
Thus \(H_{\mathrm{rel}}\cdot L_{d-1}=2c_{d-1}-c_{d-2}=d^2+2>0\),
and \(H_{\mathrm{rel}}|_{V_{d-1}|_q}\) is ample.

A Cartier divisor on a proper scheme over a field is ample if and only
if it is ample on each irreducible component. Hence \(H_{\mathrm{rel}}\)
is ample on each fiber of the proper morphism \(\widetilde{Y}\to K\)
and therefore relatively ample over \(K\). Since \(K\to Y\) is
projective, so is \(f\colon\widetilde{Y}\to Y\).

The linear functional \(\psi\) on \(N_{\mathrm{tor},\RR}\) giving the
log discrepancies takes the value \(\lambda_0=A\) on \(v_0\) by
Proposition~\ref{prop:stack-geometry}(3) and the value~\(1\) on each
nonexceptional ray \(e_1,\dots,e_\ell\). Thus
\[
  \lambda_i=\psi(v_i)=\frac{(d-i)A+i\ell}{d}
  =\frac{(d-i)(\ell+dc)+i\ell}{d}=\ell+(d-i)c=A-ic\ge 1
\]
by Lemma~\ref{lem:param-arithmetic}(3). Along \(\Lambda\), all first
derivatives of the hypersurface equation vanish in a chart of weight~\(1\).
Along \(B\), the quotient \(\frac{1}{d}(1^{m+\ell})\) is singular
because \(d\ge 2\) and \(m+\ell\ge 3\). Hence
\(\Sing Y=\Lambda\sqcup B\), and \(f\colon\widetilde{Y}\to Y\) is a
projective complete exceptional-SNC resolution.
\end{proof}

\subsection{The stringy numerator from the toroidal resolution}
\label{subsec:independent-num}

We derive~\eqref{eq:two-weight-Hst} by summing over the strata of
\(f\colon\widetilde{Y}\to Y\), independently of Theorem~\ref{thm:weighted-yh}.

\begin{lemma}[Hodge polynomials of the strata]
\label{lem:strata-hodge}
For any admissible \((n,\ell,a,d)\) and the resolution
\(f\colon\widetilde{Y}\to Y\) of Proposition~\ref{prop:graph-and-resolution},
we have
\begin{align}
  \HH(K)&=[m+1][m+3]+Mt^{m+1}, &
  \HH(D_0)&=[m+1][m+2]+g t^m(u+v), \label{eq:H-K-D0}\\
  \HH(Q)&=[m][n], &
  \HH(Q_i)&=[\ell]\HH(Q)\quad (0\le i\le d-2), \label{eq:H-Q-Qi}\\
  \HH(F)&=[m+\ell][n], &
  \HH(D)&=\HH(D_0)+t[\ell-1]\HH(Q), \label{eq:H-F-D}\\
  \HH(V_i)&=[2][\ell]\HH(Q)\quad (1\le i\le d-2), &
  \HH(V_{d-1})&=[\ell+1]\HH(Q), \label{eq:H-Vi}\\
  \HH(\widetilde{Y})&=\HH(K)+(d-1)t[\ell]\HH(Q)+([m+\ell]-1)[n]. \label{eq:H-Ytilde}
\end{align}
\end{lemma}

\begin{proof}
We have \(\HH(W)=[m+3]\). Over \(W_{\reg}\setminus(Z\cap V(P))\), the
map \(K\to W\) has fiber \(\PP^m\). The fiber is \(\PP^{m+1}\) at each of
the \(M\) points of \(Z\cap V(P)\). Over \(W_{\mathrm{sing}}\cong\PP^{n-1}\),
the reduced fiber consists of a closed \(\PP^{m-1}\) at \(r=0\) and its
open complement \(\AAsp^m/\mu_d\) at \(r\ne0\), with total class
\([m]+t^m=[m+1]\). Both strata are locally trivial on charts where a
heavy coordinate and a coefficient \(G_j(x,0)\) are nonzero.
Thus \(\HH(K)=[m+1][m+3]+Mt^{m+1}\). Likewise \(D_0\to W\) has fiber
\(\PP^{m-1}\) outside \(Z\) and \(\PP^m\) over \(Z\), giving
\(\HH(D_0)=[m][m+3]+t^m(1+t+g(u+v))=[m+1][m+2]+g t^m(u+v)\).

The bundle descriptions in Proposition~\ref{prop:graph-and-resolution}(2)
give~\eqref{eq:H-Q-Qi}--\eqref{eq:H-Vi}. In the fiber over any point of
\(Q\), the chain has strata \(Q_0\cong\PP^{\ell-1}\),
\(V_i\setminus Q_{i-1}\) (an \(\AAsp^1\)-bundle over \(\PP^{\ell-1}\)
for \(1\le i\le d-2\)), and \(V_{d-1}\setminus Q_{d-2}\cong\AAsp^\ell\).
Their total class is \([\ell]+(d-2)t[\ell]+t^\ell=1+(d-1)t[\ell]\).
Replacing \(Q\) and \(B\) by their preimages gives~\eqref{eq:H-Ytilde}.
\end{proof}

\begin{proposition}[Stringy contribution of a toric chain fiber]
\label{prop:chain-fibre}
Define the contribution of the toric chain over a point of \(Q\) by
\begin{equation}\label{eq:C-in-def}
  C_{\mathrm{in}}(t)
  :=\sum_{i=1}^{d-2}\frac{t^\ell-1}{[\lambda_i]}
   +\frac{t^\ell}{[\lambda_{d-1}]}
   +\sum_{i=0}^{d-2}\frac{[\ell]}{[\lambda_i][\lambda_{i+1}]}.
\end{equation}
For every admissible \((n,\ell,a,d)\), regardless of the sign of \(c\), we have
\begin{equation}\label{eq:C-in-closed}
  C_{\mathrm{in}}(t)=\frac{1+\Sigma(t)}{[A]},
  \qquad \Sigma(t)=\sum_{i=1}^{d-1}t^{\ell+ic}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{First proof (telescoping the SNC contributions).}
In the fiber over a point of \(Q\), each
\(V_i^\circ=V_i\setminus(Q_{i-1}\cup Q_i)\) for \(1\le i\le d-2\)
is a \(\GGm\)-bundle over \(\PP^{\ell-1}\) of class \((t-1)[\ell]=t^\ell-1\).
The last stratum \(V_{d-1}^\circ\cong\AAsp^\ell\) has class \(t^\ell\),
and each \(Q_i^\circ\cong\PP^{\ell-1}\) has class \([\ell]\). Thus
\eqref{eq:C-in-def} is precisely the SNC sum in~\eqref{eq:Hst-norm} over the fiber.
If \(c=0\), then \(\lambda_i=\ell=A\) for all \(i\), so
\(C_{\mathrm{in}}=((d-2)(t^\ell-1)+t^\ell+(d-1))/[\ell]=(1+(d-1)t^\ell)/[\ell]\).

If \(c\ne 0\), put \([c]:=(1-t^c)/(1-t)\in\QQ(t)^\times\).
The identities \(\lambda_i=\lambda_{i+1}+c\) and
\(t^{\lambda_{i+1}}=1-(1-t)[\lambda_{i+1}]\) give
\[
  \frac{1}{[\lambda_{i+1}]}-\frac{1}{[\lambda_i]}
  =\frac{t^{\lambda_{i+1}}[c]}{[\lambda_i][\lambda_{i+1}]}
  =[c]\left(\frac{1}{[\lambda_i][\lambda_{i+1}]}-\frac{1-t}{[\lambda_i]}\right),
\]
so
\(\frac{[\ell]}{[\lambda_i][\lambda_{i+1}]}=\frac{[\ell]}{[c]}\bigl(\frac{1}{[\lambda_{i+1}]}-\frac{1}{[\lambda_i]}\bigr)-\frac{t^\ell-1}{[\lambda_i]}\).
Substitution in~\eqref{eq:C-in-def} cancels each internal term
\((t^\ell-1)/[\lambda_i]\). The remaining sum telescopes to
\[
  C_{\mathrm{in}}(t)
  =\frac{1-t^\ell-[\ell]/[c]}{[A]}+\frac{t^\ell+[\ell]/[c]}{[\lambda_{d-1}]}
  =\frac{1-t^\ell+([A]-[\ell])/[c]}{[A]}
  =\frac{1-t^\ell+t^\ell\sum_{i=0}^{d-1}t^{ic}}{[A]}
  =\frac{1+\Sigma(t)}{[A]},
\]
since \(t^\ell[c]+[\ell]=[\ell+c]=[\lambda_{d-1}]\) and \(A=\ell+dc\).

\emph{Second proof (Batyrev's toric lattice sum).}
Apply the orbit calculation of~\cite[Theorem~4.3]{Bat98} to the local
pair on \(\frac{1}{d}(-1,1^\ell)\) with \(\psi(e_0)=A\) and
\(\psi(e_j)=1\) for \(1\le j\le\ell\). For every regular cone \(\tau\)
of the subdivision with \(\operatorname{relint}\tau\subset
\operatorname{int}\sigma_0\), the corresponding orbit contributes
\[
 (t-1)^{\ell+1-\dim\tau}\prod_{v\in\tau(1)}[\psi(v)]^{-1}
 =(t-1)^{\ell+1}
 \sum_{\nu\in\operatorname{relint}\tau\cap N_{\mathrm{tor}}}t^{-\psi(\nu)}.
\]
Indeed, each lattice point in the relative interior has a unique
expression as a positive integral combination of the primitive ray
generators, giving one geometric series per ray. These relative interiors
partition \(\operatorname{int}\sigma_0\), so
\(C_{\mathrm{in}}(t)=(t-1)^{\ell+1}\sum_{\nu\in\operatorname{int}(\sigma_0)\cap N_{\mathrm{tor}}}t^{-\psi(\nu)}\).
The \(d\) cosets of \(\ZZ^{\ell+1}\) in \(N_{\mathrm{tor}}\) have
coordinatewise minimal strictly positive representatives
\(\nu_0=(1,\dots,1)\) with \(\psi(\nu_0)=A+\ell\) and \(\nu_i=v_i\)
with \(\psi(v_i)=A-ic\) for \(1\le i\le d-1\). Summing the common
geometric series over \(\ZZ_{\ge 0}^{\ell+1}\) gives
\((t-1)^{\ell+1}/((1-t^{-A})(1-t^{-1})^\ell)=t^{A+\ell}/[A]\), whence
\[
  C_{\mathrm{in}}(t)
  =\frac{t^{A+\ell}}{[A]}\left(t^{-(A+\ell)}+\sum_{i=1}^{d-1}t^{-(A-ic)}\right)
  =\frac{1+\Sigma(t)}{[A]}.\qedhere
\]
\end{proof}

\begin{proof}[Derivation of~\eqref{eq:two-weight-Hst}]
Formula~\eqref{eq:Hst-norm} applied to \(f\colon\widetilde{Y}\to Y\)
gives four contributions. The open stratum \(K\setminus(D_0\cup B)\)
contributes \(\HH(K)-\HH(D_0)-\HH(B)\), and
\(D\setminus Q_0\cong D_0\setminus Q\) contributes
\((\HH(D_0)-\HH(Q))/[A]\). The chain over \(Q\) contributes
\(\HH(Q)C_{\mathrm{in}}(t)=\HH(Q)(1+\Sigma(t))/[A]\).
The disjoint \(\PP^{m+\ell-1}\)-bundle \(F\to B\) has log discrepancy
\(q=(m+\ell)/d\) and contributes
\(\HH(B)[m+\ell]/[q]=[n]\sum_{i=0}^{d-1}t^{iq}\).
Adding these terms and applying Lemma~\ref{lem:strata-hodge}, we obtain
\[
  \HS(Y;u,v)
  =\bigl(\HH(K)-\HH(D_0)\bigr)+\frac{\HH(D_0)+\HH(Q)\Sigma(t)}{[A]}
   +[n]\sum_{i=1}^{d-1}t^{iq},
\]
which simplifies by \(1/[A]-1=-t[A-1]/[A]\) to~\eqref{eq:two-weight-Hst}.

For comparison, in Theorem~\ref{thm:weighted-yh} the weights
\(\mathbf{w}=(d^n,1^\ell)\) give angles \(\theta=u/d\)
for \(1\le u\le d-1\), with \(I_\theta=\{1,\dots,n\}\) and \(\mu_\theta=n\).
Here \(Z_{I_\theta}=\varnothing\) since \(n=m+3-\ell\le m+1\).
Thus \(\mathcal{D}_{I_\theta}=[m][n]\) and \(\sigma_\theta=\ell u/d\).
The inner and outer shifts are \(A(1-\theta)+\sigma_\theta=\ell+(d-u)c\)
and \(m\theta+\sigma_\theta=uq\), respectively.
Substitution in~\eqref{eq:weighted-logstack}
recovers~\eqref{eq:two-weight-Hst}.
\end{proof}

\subsection{Diagonal cancellation and the full bivariate denominator}
\label{subsec:diag-poles}

\begin{proposition}[Diagonal cyclotomic criterion]
\label{prop:diag-cyclotomic}
Let \((n,\ell,a,d)\) be admissible with \(A\ge 2\).
The reduced bivariate denominator of \(\HS(Y;u,v)\) is \([A]_{uv}\).
A cyclotomic factor \(\Phi_e(t)\) with \(e\mid A\) and \(e>1\)
survives in the reduced denominator of the diagonal band
\(\HS(Y)^{\diag}(t)\) if and only if \(\Phi_e(t)\nmid\mathscr{C}_e(t)\)
in \(\ZZ[t]\). Writing \(\bar{k}\in\{0,\dots,e-1\}\) for \(k\bmod e\), we set
\begin{equation}\label{eq:sparse-Ce}
  \mathscr{C}_e(t):=
  \begin{cases}
    (1-t^{\bar{c}})(1-t^{\overline{m+1}})(1-t^{\overline{m+2}})
    +(t^{\overline{\ell+c}}-1)(1-t^{\bar{m}})(1-t^{\bar{n}}), & e\nmid c,\\[3pt]
    (1-t^{\overline{m+1}})(1-t^{\overline{m+2}})
    +(d-1)(1-t^{\bar{m}})(1-t^{\bar{n}}), & e\mid c.
  \end{cases}
\end{equation}
\begin{enumerate}[label=(\alph*)]
\item If \(2\mid A\), then \(\Phi_2(t)=1+t\) always cancels from
\(\HS(Y)^{\diag}(t)\).
\item If \(\ell=2\), the reduced diagonal denominator is
\(\prod\Phi_e(t)\), where the product runs over all \(e\mid A\)
such that \(e>2\), \(e\nmid n\), and \(e\nmid(a-1)\).
\item If \(\ell=3\) and \(3\mid A\), then \(\Phi_3(t)\) always
survives in \(\HS(Y)^{\diag}(t)\).
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(\zeta\) be a primitive \(e\)-th root of unity with \(e\mid A\)
and \(e>1\). Since the denominator is square-free, it suffices to test
the numerator \(N_{\diag}(t):=[m+1][m+2]+[m][n]\Sigma(t)\)
of the fractional term in the diagonal band
at this root. We have
\((1-\zeta)^2 N_{\diag}(\zeta)=(1-\zeta^{m+1})(1-\zeta^{m+2})+(1-\zeta^m)(1-\zeta^n)\Sigma(\zeta)\),
where \(\zeta^\ell=\zeta^{-dc}\) because \(\zeta^A=1\).
If \(e\mid c\), then \(\zeta^c=\zeta^\ell=1\) and \(\Sigma(\zeta)=d-1\),
so the expression equals \(\mathscr{C}_e(\zeta)\).
If \(e\nmid c\), then \(\Sigma(\zeta)=(\zeta^{\ell+c}-1)/(1-\zeta^c)\).
Multiplication by \(1-\zeta^c\ne 0\) gives \(\mathscr{C}_e(\zeta)\),
proving the criterion.

(a) At \(\zeta=-1\), the first term vanishes because one of \(m+1,m+2\)
is even. If \((1-(-1)^m)(1-(-1)^n)\ne 0\), then \(m\) and \(n\)
are odd, so \(\ell=m-n+3\) is odd. Since \(A=\ell+dc\) is even,
both \(d\) and \(c\) must be odd. Hence \(2\nmid c\) and \(\ell+c\)
is even, giving \((-1)^{\ell+c}-1=0\). In either case
\(\mathscr{C}_2(-1)=0\).

(b) For \(\ell=2\), we have \(m=n-1\) and \(A=2+dc\).
If \(e\mid c\) and \(e\mid A\), then \(e\mid 2\), so the factor cancels
by~(a). For \(e>2\) with \(e\nmid c\), factoring out \((1-\zeta^n)\)
gives
\[
  \mathscr{C}_e(\zeta)
  =(1-\zeta^n)\bigl[(1-\zeta^c)(1-\zeta^{n+1})+(\zeta^{c+2}-1)(1-\zeta^{n-1})\bigr]
  =\zeta^c(1-\zeta^n)(1-\zeta^2)(\zeta^{a-1}-1),
\]
where we used \(n-1-c=a-1\). Since \(1-\zeta^2\ne 0\), this expression
vanishes if and only if \(e\mid n\) or \(e\mid(a-1)\).

(c) For \(\ell=3\) and \(e=3\), we have \(m=n\) and \(\zeta^3=1\)
with \(\zeta\ne 1\). For \(n\equiv 0,1,2\pmod 3\), consider
both cases of~\eqref{eq:sparse-Ce}. Since \(\zeta^{c+3}=\zeta^c\), the
two multipliers in the case \(3\nmid c\) are nonzero.
In each residue class exactly one of \((1-\zeta^{n+1})(1-\zeta^{n+2})\)
and \((1-\zeta^n)^2\) vanishes. The multipliers in the other case are
also nonzero since \(d-1\ge 1\), so neither sum vanishes.
\end{proof}

\subsection{Sharp dimension thresholds and the case \texorpdfstring{\(A=1\)}{A=1}}
\label{subsec:dim-thresholds}

\begin{theorem}[The case \(A=1\) and sharp dimension thresholds]
\label{thm:dim-and-A1}
Let \((n,\ell,a,d)\) satisfy~\eqref{eq:two-weight-admissible}.
\begin{enumerate}[label=(\arabic*)]
\item \(A=1\) holds if and only if
\begin{equation}\label{eq:A1-char}
  \ell\ge 3,\qquad d\mid(\ell-1),\qquad d\mid(n-1),\qquad
  a=n+\frac{\ell-1}{d}.
\end{equation}
\item Among admissible quadruples with \(\ell\ge 3\), the only one
with \(m=1\) is \((1,3,2,2)\), for which \(A=1\).
For \(\ell\ge 3\) and a smooth connected projective clearing factor
\(T\), every product \(Y\times T\) with a negative stringy Hodge number
satisfies \(\dim(Y\times T)\ge 2m+A+1\ge 7\). Equality \(\dim=7\)
holds precisely for \((1,4,2,2)\) and \(\HH(T)=[2]\).
For a fixed seed with \(\ell\ge 3\) and \(A\ge 2\), the minimum product
dimension \(2m+A+1\) equals~\(8\) precisely for \((2,3,2,5)\).
For this seed a factor attains the minimum if and only if
\(\HH(T)=[3]\).
\item Every admissible quadruple with \(\ell=2\) satisfies \(A\ge 2\).
For every smooth connected projective clearing factor \(T\), we have
\(\dim(Y\times T)\ge 2n+dc+1\ge 5\). Equality \(\dim=5\) holds precisely
for \((2,2,2,3)\) and \(\HH(T)=[2]\).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lemma~\ref{lem:param-arithmetic}(2), \(A=1\) implies \(\ell\ge 3\).
Now \(A=\ell+d(n-a)=1\iff d(a-n)=\ell-1\). This equation has an integer
solution \(a\ge 2\) precisely when \(d\mid(\ell-1)\), in which case
\(a=n+(\ell-1)/d\) is automatically \(\ge n+1\ge 2\).
Since \(m+\ell=(n-1)+2(\ell-1)\), the condition \(d\mid(\ell-1)\)
gives \(d\mid(m+\ell)\iff d\mid(n-1)\).

(2) For \(\ell\ge 3\), the equality \(m=n+\ell-3=1\) forces
\((n,\ell)=(1,3)\). Then \(A=3-d(a-1)\ge 1\) implies \(d(a-1)=2\),
so \(d=a=2\) and \(A=1\). Thus a polynomial product with a negative
stringy Hodge number and \(\ell\ge 3\) must have \(m\ge 2\) and
\(A\ge 2\). The bound \(\dim(Y\times T)\ge 2m+A+1\ge 7\) follows from
Theorem~\ref{thm:general-main}(3), which also gives the equality
criterion for each fixed seed.

The equality \(2m+A+1=7\) forces \(m=2,A=2\), so
\((n,\ell)\in\{(1,4),(2,3)\}\). The pair \((1,4)\) gives
\(d(a-1)=2\implies d=a=2\), which is admissible since \(2\mid 6\) and
\(q=3\). For \((2,3)\), however, \(d\mid 5\implies d=5\), giving the
impossible equation \(5(a-2)=1\). Similarly, \(2m+A+1=8\) forces
\(m=2,A=3\). Now \((1,4)\) would require \(d(a-1)=1\), whereas
\((2,3)\) gives \(d=5\) and \(a=2\).

(3) For \(\ell=2\), Lemma~\ref{lem:param-arithmetic}(2) gives \(c\ge 0\),
\(n\ge 2\), \(m=n-1\), and \(A=2+dc\ge 2\). Hence
\(\dim(Y\times T)\ge 2m+A+1=2n+dc+1\ge 5\). Equality forces \(n=2,c=0\),
so \(a=2\) and \(d\mid(n+1)=3\), whence \(d=3\). The same equality
criterion applies here.
\end{proof}

The resolution of Proposition~\ref{prop:graph-and-resolution} and the
formula in Section~\ref{subsec:independent-num}, together with
Proposition~\ref{prop:diag-cyclotomic}, Theorem~\ref{thm:dim-and-A1},
and Theorem~\ref{thm:general-main}(3), prove Theorem~\ref{thm:two-weight-main}.

\section{Resolution-independent odd-depth Gysin lower bounds}
\label{sec:gysin}

\subsection{Discrepancy copies, Gysin complexes, and Deligne's spectral sequence}
\label{subsec:gysin-def}

The Euler identity below relates the negative outermost bands of a
clearing product to the odd-depth Gysin homology of any projective
complete exceptional-SNC resolution.

Let \(X\) be a normal irreducible projective variety of dimension \(N_X\)
with Gorenstein canonical singularities. Fix a projective complete
exceptional-SNC resolution \(f\colon M\to X\) with exceptional primes
\(E_1,\dots,E_s\), discrepancies \(\delta_i\in\ZZ_{\ge 0}\), and log
discrepancies \(\lambda_i=\delta_i+1\ge 1\). The list includes all crepant
primes (\(\delta_i=0\)).

\begin{definition}[Literal discrepancy copies, Gysin complexes, and rank \(R_-\)]
\label{def:gysin-carriers}
A \emph{literal discrepancy copy} for \(f\) is a tuple
\(b=(b_1,\dots,b_s)\in\prod_{i=1}^{s}\{0,\dots,\delta_i\}\). Its shift is
\(B_b:=\sum_{i=1}^{s}b_i\), and its set of active indices is
\(S_b:=\{i\in\{1,\dots,s\}:b_i<\delta_i\}\). For a crepant prime,
\(b_i=0\) and the index never belongs to \(S_b\). Write
\(Q_f(t):=\prod_{i=1}^{s}[\lambda_i]_t\). This product clears the
stratum denominators and need not be the reduced denominator of
the stringy invariant. The number of copies is
\(Q_f(1)=\prod_{i=1}^{s}\lambda_i\). For each copy \(b\) and integer
weight \(w\), the \emph{original Gysin complex} \(K_{b,w}^{-\bullet}\)
of pure rational Hodge structures of weight \(w\) has degree-\((-p)\) term
\[
  K_{b,w}^{-p}:=\bigoplus_{\substack{J\subseteq S_b\\ |J|=p}}
    H^{w-2B_b-2p}(E_J,\QQ)(-B_b-p)
  \qquad (p\ge 0),
\]
with differential given by the alternating sum of Gysin pushforwards
along \(E_J\hookrightarrow E_{J\setminus\{j\}}\). For \(p\ge 0\), define
the \emph{depth-\(p\) carrier polynomial} and the \emph{total odd-depth
Gysin rank} by
\begin{equation}\label{eq:carrier-def}
  \mathcal{B}_{f,p}(u,v)
  :=\sum_{b}\sum_{w}\sum_{r+s=w}
    h^{r,s}\bigl(H^{-p}(K_{b,w}^{-\bullet})\bigr)\,u^r v^s
  \in\ZZ_{\ge 0}[u,v],
  \qquad
  R_-(f):=\sum_{\substack{p\ge 1\\ p\text{ odd}}}\mathcal{B}_{f,p}(1,1).
\end{equation}
\end{definition}

\begin{proposition}[Carrier Euler identity, K\"unneth scaling, and Deligne--Poincar\'e duality]
\label{prop:gysin-foundations}
Let \(f\colon M\to X\) be as above.
\begin{enumerate}[label=(\arabic*)]
\item In \(\ZZ[u,v]\) we have
\(\sum_{p\ge 0}(-1)^p\mathcal{B}_{f,p}(u,v)=Q_f(t)\,\HS(X;u,v)\).
\item For any smooth connected projective \(T\), the product resolution
\(f_T:=f\times\mathrm{id}_T\) satisfies
\(\mathcal{B}_{f_T,p}=\HH(T)\,\mathcal{B}_{f,p}\) and
\(R_-(f_T)=b_{\tot}(T)\,R_-(f)\), where \(b_{\tot}(T)=\HH(T;1,1)\).
\item Throughout this section put \(Z_S:=\bigcup_{i\in S}E_i\),
\(Z_\varnothing:=\varnothing\), and \(U_S:=M\setminus Z_S\). We retain
\(E_J=\bigcap_{j\in J}E_j\) for the intersections in
Definition~\ref{def:gysin-carriers}. For each copy \(b\), set
\(S=S_b\) and \(w':=w-2B_b\). Then, as pure Hodge structures of weight \(w\),
\begin{equation}\label{eq:deligne-pd}
  H^{-p}(K_{b,w}^{-\bullet})
  \cong\bigl(\Gr_{w'}^{W}H^{w'-p}(U_S,\QQ)\bigr)(-B_b)
  \cong\bigl(\Gr_{2N_X-w'}^{W}H_c^{2N_X-w'+p}(U_S,\QQ)\bigr)^\vee(-N_X-B_b).
\end{equation}
Thus a class of Hodge type \((p_c,q_c)\) and weight \(w_c=p_c+q_c\) in
the associated graded of \(H_c^k(U_S,\QQ)\) contributes at depth \(p=k-w_c\)
in bidegree \((N_X-p_c+B_b,N_X-q_c+B_b)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For each copy \(b\), additivity of Hodge numbers gives the Euler sum
\[
  t^{B_b}\sum_{J\subseteq S_b}(-t)^{|J|}\HH(E_J).
\]
In the sum over \(b\in\prod_i\{0,\dots,\delta_i\}\), each \(j\in J\)
contributes \(-t[\delta_j]=1-[\lambda_j]\) and each \(i\notin J\)
contributes \([\lambda_i]\). By inclusion--exclusion in~\eqref{eq:Hst-norm},
the result is \(Q_f(t)\HS(X)\).

(2) On \(M\times T\), the strata are \(E_J\times T\) and the Gysin maps
act on the first factor. The K\"unneth formula therefore tensors the
homology, summed over weights at each depth, with \(H^*(T,\QQ)\).

(3) Twisting by \((B_b)\) gives the complex \(K_{b,w}^{-\bullet}(B_b)\),
the weight-\(w'\) Gysin row \(E_1^{-\bullet,w'}(U_S)\) of Deligne's weight
spectral sequence. Degeneration at \(E_2\)~\cite[Section~3.2]{Del71}
gives the first isomorphism after undoing the twist. Poincar\'e
duality on the smooth \(N_X\)-fold \(U_S\) identifies \(H^a(U_S)\)
with \(H_c^{2N_X-a}(U_S)^\vee(-N_X)\)~\cite[Chapter~6]{PS08}. Passing to the
weight-graded pieces gives the second isomorphism in~\eqref{eq:deligne-pd}.
\end{proof}

\subsection{The two outermost bands and forced exceptional divisors}
\label{subsec:lower-bounds}

\begin{theorem}[Odd-depth rank from the two outermost bands]
\label{thm:res-indep-lower}
Suppose \(Y_P\) satisfies the hypotheses of
Theorem~\ref{thm:general-main}(3), in particular \(A\ge 2\) and
\(p_g(Z)>0\). Let \(T\) be a smooth connected projective clearing factor
with \(B=\HH(T)/[A]\) and \(\Delta=\max\{\delta\ge 0:B_\delta\ne 0\}\).
Then every projective complete exceptional-SNC resolution
\(f'\colon M'\to Y_P\times T\) satisfies
\begin{equation}\label{eq:res-indep-bound}
  R_-(f')\ge 2\,p_g(Z)\,(A-1)\,B_\Delta(1)\,Q_{f'}(1)\ge 4\,p_g(Z).
\end{equation}
\end{theorem}

\begin{proof}
Set \(c_{p,q}:=[u^p v^q]\bigl(Q_{f'}(t)\HS(Y_P\times T)\bigr)\).
Since the coefficients of each carrier \(\mathcal{B}_{f',k}\) are
nonnegative, Proposition~\ref{prop:gysin-foundations}(1) bounds the
sum of the odd-depth coefficients at \((p,q)\) from below by
\(\max(0,-c_{p,q})\). Multiplication by \(Q_{f'}(t)\) preserves Hodge
offsets. By~\eqref{eq:intro-outer-band}, the bands
\(p-q=\pm(\Delta+r)\) of \(Q_{f'}\HS(Y_P\times T)\) are
\(-p_g(Z)t^{m+1}[A-1]B_\Delta(t)Q_{f'}(t)w_{\pm(\Delta+r)}\).
Their coefficients are nonpositive by Lemma~\ref{lem:HL-quotient}.
Since \(\Delta+r\ge 1>0\), the bands are disjoint. Summing over both gives
\[
  R_-(f')\ge\sum_{|p-q|=\Delta+r}(-c_{p,q})
  =2\,p_g(Z)\,(A-1)\,B_\Delta(1)\,Q_{f'}(1).
\]
If \(Q_{f'}(1)=1\), every exceptional prime of \(f'\) would be crepant.
Then \(\HS(Y_P\times T)=\HH(M')\in\ZZ_{\ge 0}[u,v]\), contradicting the
negative coefficients in the outermost bands. Thus \(Q_{f'}(1)\ge 2\).
Together with \(A-1\ge 1\) and \(B_\Delta(1)\ge 1\), this proves
\eqref{eq:res-indep-bound}.
\end{proof}

For the two-weight family we can improve the bound by identifying
exceptional divisors that occur on every resolution in question.

\begin{lemma}[Divisors forced over a singular stratum]
\label{lem:forced-valuations}
Let \(X\) be Gorenstein canonical and \(U\subseteq X\) open. Let \(v\) be
a divisorial valuation whose center \(c_X(v)\) lies in \(\Sing(X)\) and
meets \(U\). Suppose that either \(a(v,X)=0\) or both \(a(v,X)=1\) and
\(U\) is terminal. Then \(v\) appears as an exceptional prime on every
complete exceptional-SNC resolution \(f'\colon M'\to X\).
\end{lemma}

\begin{proof}
If \(v\) does not appear as a divisor on \(M'\), its center
\(c_{M'}(v)\) has codimension at least~\(2\). Smoothness of \(M'\) gives
\(a(v,M')\ge 1\). The discrepancy formula is
\[
  a(v,X)=a(v,M')+\sum_i\delta'_i\operatorname{ord}_v(E'_i),
\]
where all summands are nonnegative. This excludes \(a(v,X)=0\).
Suppose \(a(v,X)=1\) and \(U\) is terminal. Since \(f'\) is an
isomorphism over \(X_{\reg}\) and its exceptional locus has pure
codimension~\(1\) with support \(\bigcup E'_i\), we have
\((f')^{-1}(\Sing(X))=\bigcup E'_i\). The irreducible center
\(c_{M'}(v)\) therefore lies in some prime \(E'_i\). Its image
\(f'(E'_i)\supseteq c_X(v)\) meets the terminal open set \(U\).
Gorenstein terminality on \(U\) gives \(\delta'_i\ge 1\), and
\(\operatorname{ord}_v(E'_i)\ge 1\) then forces \(a(v,X)\ge 1+1=2\),
a contradiction.
\end{proof}

\begin{corollary}[The lower bound \(8g\) for the two-weight family]
\label{cor:two-block-floor}
In the two-weight family of Theorem~\ref{thm:two-weight-main}, assume
\(A\ge 2\) and let \(T\) be a smooth connected projective clearing
factor. Every projective complete exceptional-SNC resolution
\(f'\colon M'\to Y\times T\) satisfies \(R_-(f')\ge 8g\ge 72\).
\end{corollary}

\begin{proof}
For \(A\ge 3\), the inequality \((A-1)Q_{f'}(1)\ge 2\cdot 2=4\) gives the
bound \(8g\) by~\eqref{eq:res-indep-bound}. Assume \(A=2\).
Over \(Y\setminus B\), all chain primes in
Proposition~\ref{prop:graph-and-resolution} have positive discrepancies
(\(\delta_0=1\) and \(\delta_i\ge 1\) for \(i\ge 1\)). Thus
\((Y\setminus B)\times T\) is terminal.

If \(q\ge 2\), then \((Y\setminus\Lambda)\times T\) is also terminal,
since \(\delta_F=q-1\ge 1\). Each of the disjoint singular strata
\(\Lambda\times T\) and \(B\times T\) must be dominated by an exceptional
prime of \(f'\). These primes are distinct because each has irreducible
image. Hence \(Q_{f'}(1)\ge 2\cdot 2=4\) and \(R_-(f')\ge 8g\).

If \(q=1\), then \(d=n+2\ell-3\) and \(d(a-n)=\ell-2\). For \(\ell\ge 3\)
we would have \(0<\ell-2<n+2\ell-3=d\), which contradicts divisibility.
Thus \(\ell=2\), \(a=n\), \(c=0\), and \(d=n+1\ge 3\). All \(d\) chain
primes \(V_i\times T\) have discrepancy~\(1\) on the terminal open set
\((Y\setminus B)\times T\). Lemma~\ref{lem:forced-valuations} forces all
\(d\) to appear on \(f'\), so \(Q_{f'}(1)\ge 2^d\ge 8\) and
\(R_-(f')\ge 16g\ge 8g\). Finally, \(g\ge 9\) by
Lemma~\ref{lem:param-arithmetic}(5).
\end{proof}

\begin{lemma}[A second prime over the vertex locus]
\label{lem:second-prime}
In the two-weight family, put \(U:=Y\setminus B\) and \(K_U:=K\times_Y U\).
Let \(T\) be a point or \(\PP^1\). Suppose that a projective resolution
\(g\colon M_U\to U\times T\) with smooth source is an isomorphism over
\((U\times T)_{\reg}\) and extracts \(D_0\times T\). Then it extracts
at least one further exceptional prime over \(\Lambda\times T\).
\end{lemma}

\begin{proof}
The model \(K_U\times T\) extracts only \(D_0\times T\).
It is \(\QQ\)-factorial by its finite quotient charts and singular
along \(Q\times T\), since \(\frac{1}{d}(-1,1^\ell)\) with
\(d,\ell\ge 2\) has no pseudoreflections.

The relative Picard number \(\rho(K_U\times T/U\times T)\) is~\(1\).
Indeed, \(K\setminus K_U=B\) has codimension \(m+\ell\ge 3\) in \(K\), so
\(\operatorname{Cl}(K_U\times T)=\operatorname{Cl}(K\times T)\).
Since \(K\) has finite quotient (hence rational) singularities and
\(\HH(K)=[m+1][m+3]+Mt^{m+1}\) (Lemma~\ref{lem:strata-hodge}), we have
\(H^1(K,\mathcal{O}_K)=0\) and \(b_2(K)=2\). As \(T\) is a point or
\(\PP^1\), we have \(H^1(K\times T,\mathcal{O})=0\). Thus the first Chern class embeds
\(\operatorname{Cl}(K\times T)\otimes\QQ=\operatorname{Pic}(K\times T)\otimes\QQ\)
in \(H^2(K\times T,\QQ)\) of dimension \(2+b_2(T)\). The
pullbacks of an ample class from \(Y\) and, if \(T=\PP^1\), a
point class from \(T\) span a \((1+b_2(T))\)-dimensional subspace of
\(N^1(K\times T)\) numerically trivial on contracted curves. Hence
\(\rho(K_U\times T/U\times T)\le 1\), and a relatively ample divisor gives equality.

Suppose now that \(M_U\) extracts only \(D_0\times T\). Then the
birational map \(\phi\colon K_U\times T\dashrightarrow M_U\)
over \(U\times T\) is an isomorphism in codimension~\(1\). In
particular, its indeterminacy locus \(I(\phi)\) meets \(D_0\times T\)
in a proper closed subset. A general fiber of
\(D_0\times T\to\Lambda\times T\) has dimension \(m+1\ge 2\).
We may thus choose an irreducible curve \(C\) contracted to a point
of \(\Lambda\times T\) that meets the isomorphism locus
\(V\subset K_U\times T\) of \(\phi\) in at least two distinct points
\(x_1,x_2\).

Since \(g\colon M_U\to U\times T\) is projective and
\(U\times T\subset Y\times T\) is quasi-projective, twisting a
\(g\)-very ample Cartier divisor by the pullback of a sufficiently
ample divisor on \(U\times T\) gives a Cartier divisor \(L_M\)
on \(M_U\), globally very ample on \(M_U\) and still \(g\)-very
ample over \(U\times T\). Choose an effective \(H_M\in|L_M|\)
through \(\phi(x_1)\) and avoiding \(\phi(x_2)\). Its effective strict
transform \(H_K:=\phi_*^{-1}H_M\) is \(\QQ\)-Cartier on
\(K_U\times T\). Since \(x_2\in C\setminus H_K\), the curve \(C\) is not
contained in \(\operatorname{Supp}(H_K)\). All local intersection numbers
are nonnegative and the one at \(x_1\in C\cap V\cap H_K\) is
positive. Thus \(H_K\cdot C>0\). Since the relative Picard number is~\(1\),
\(H_K\) is numerically equivalent over \(U\times T\) to a positive
multiple of a relatively ample divisor, hence is relatively ample over
\(U\times T\).

Choose \(k\in\ZZ_{>0}\) such that \(kH_K\) and \(kH_M\) are Cartier.
By normality and the isomorphism in codimension~\(1\), their relative
section algebras agree over every open subset of \(U\times T\). Taking
relative \(\Proj\) gives \(K_U\times T\cong M_U\)~\cite[Tag~0C6J]{Stacks},
contradicting the singularity of \(K_U\times T\) along \(Q\times T\).
\end{proof}

\subsection{Ranks on the designated resolutions and proof of Theorem~\ref{thm:gysin-bounds-main}}
\label{subsec:three-witnesses}

For the upper bounds in Theorem~\ref{thm:gysin-bounds-main}(3), we
compute \(R_-(f)\) without appealing to the supplement.

\begin{proposition}[Ranks on the three designated toroidal resolutions]
\label{prop:three-designated}
On the designated resolution \(f\colon\widetilde{Y}\to Y\) of
Proposition~\ref{prop:graph-and-resolution}, homology vanishes in depths
\(p\ge 2\) in each of the following cases.
\begin{enumerate}[label=(\arabic*)]
\item For \((n,\ell,a,d)=(1,3,2,2)\) (exponents \((2,4,4,4)\)),
\(R_-(f)=1\).
\item For \((n,\ell,a,d)=(2,2,2,3)\) (exponents \((2,2,6,6)\)),
\(R_-(f)=74\), hence \(R_-(f_{\PP^1})=148\).
\item For \((n,\ell,a,d)=(1,4,2,2)\) (exponents \((2,4,4,4,4)\)),
\(R_-(f)=1{,}756\), hence \(R_-(f_{\PP^1})=3{,}512\).
\end{enumerate}
\end{proposition}

\begin{proof}
For all admissible \((n,\ell,a,d)\), the restrictions
\(H^{2*}(K,\QQ)\to H^{2*}(D_0,\QQ)\),
\(H^{2*}(M_0,\QQ)\to H^{2*}(D_0,\QQ)\), and
\(H^{2*}(M_0,\QQ)\to H^{2*}(Q,\QQ)\) are surjective,
where \(M_0\) is the blowup of \(K\) along \(B\).
Indeed, for \(\mathcal{P}_0:=\PP^m_s\times W\) we have
\(H^{2*}(\mathcal{P}_0)=\QQ[s,h]/(s^{m+1},h^{m+3})\).
The hypersurface \(D_0\subset\mathcal{P}_0\) has class \(s+ah\).
Write \(\iota\colon D_0\hookrightarrow\mathcal{P}_0\) for the inclusion.
The classes \(s,h\in H^2(\widetilde{P},\QQ)\) generate
\(H^{2*}(\mathcal{P}_0,\QQ)\) by restriction. Since
\(D_0\hookrightarrow K\hookrightarrow\widetilde{P}\) and
\(D_0\hookrightarrow\mathcal{P}_0\hookrightarrow\widetilde{P}\) have the same composite,
\(\QQ[s,h]\to H^{2*}(D_0,\QQ)\) factors through
\(H^{2*}(\mathcal{P}_0,\QQ)\) and \(H^{2*}(K,\QQ)\). Thus
\(\operatorname{im}(\iota^*)\subseteq\operatorname{im}(H^{2*}(K,\QQ)\to H^{2*}(D_0,\QQ))\).
The projective bundle formula for \(Q\to\PP^{n-1}\) gives
\(H^{2*}(Q,\QQ)=\QQ[s,h]/(h^n,\Psi_m)\) with
\(\Psi_m=\sum_{k=0}^m(-ah)^k s^{m-k}\). Hence \(H^{2*}(K,\QQ)\to
H^{2*}(Q,\QQ)\) is surjective.

Multiplication by
\(s+ah\) from \(H^{2j}(\mathcal{P}_0)\) to \(H^{2j+2}(\mathcal{P}_0)\)
is injective for \(0\le j\le m\). For \(j<m\) there is no truncation.
For \(j=m\), the relation \((s+ah)\gamma=\lambda s^{m+1}\) implies
\(\lambda=\gamma=0\), as one sees by setting \(s=-ah\). The projection
formula \(\iota_*\circ\iota^*=\cdot(s+ah)\) now shows that
\(\iota^*\colon H^{2j}(\mathcal{P}_0)\to H^{2j}(D_0)\) is injective for
\(0\le j\le m\). As \(\dim H^{2j}(D_0)=j+1\)
by~\eqref{eq:H-K-D0}, it is an isomorphism in this range. Hence
\(\iota_*=\cdot(s+ah)\circ(\iota^*)^{-1}\colon H^{2j}(D_0)\hookrightarrow H^{2j+2}(\mathcal{P}_0)\)
is injective for \(0\le j\le m\).

For \(m+1\le k\le 2m+1\), orbifold Poincar\'e duality on
\(\mathcal{P}_0\) (dimension \(2m+2\)) and \(D_0\) (dimension \(2m+1\)) identifies
\(\iota^*\colon H^{2k}(\mathcal{P}_0)\to H^{2k}(D_0)\)
with the dual of the injective Gysin map
\(\iota_*\colon H^{2j}(D_0)\hookrightarrow H^{2j+2}(\mathcal{P}_0)\)
in degree \(2j=2(2m+1-k)\). Hence \(\iota^*\) is surjective in
all even degrees, and so is \(H^{2*}(K,\QQ)\to H^{2*}(D_0,\QQ)\).
Replacing \(B\) by \(F\) gives
\(\HH(M_0)=\HH(K)+([m+\ell]-1)[n]\).
Since \(M_0\) is projective with only finite quotient singularities,
purity and Lemma~\ref{lem:strata-hodge} give
\(H^{\mathrm{odd}}(\widetilde{Y})=H^{\mathrm{odd}}(M_0)=0\).
The group \(H^{\mathrm{odd}}(D_0)=H^{2m+1}(D_0)\) has dimension \(2g\).

Let \(X\subset\widetilde{Y}\) be the strict transform of \(\{y_1=0\}\)
and put \(\eta:=-c_1(\mathcal{O}_F(F))/d\in H^2(F,\QQ)\).
This is the relative hyperplane class of \(F\to B\), since the normal
bundle of \(F\) restricts to \(\mathcal{O}(-d)\) on each fiber. For
\(1\le k\le m+\ell-1\), the Gysin class
\(\iota_{F,*}(\eta^{k-1})\in H^{2k}(\widetilde{Y})\) vanishes on every
chain prime \(V_i\) and restricts to \(-d\eta^k\) on \(F\).

\emph{(1) \((1,3,2,2)\): \(m=1\), \(N=4\), \(A=1\), \(q=2\),
\(\delta_0=0\), \(\delta_1=1\), \(\delta_F=1\).}
Here \(Q=\mathrm{pt}\) and \(B=\mathrm{pt}\). The divisors \(V_1\cong\PP^3\)
and \(F\cong\PP^3\) are disjoint. Since \(D=V_0\) is crepant, the
\(4\) literal copies correspond to the subsets \(S_b\subseteq\{V_1,F\}\),
where we identify primes with their indices. For \(j\ge 1\) we have
\(X^j|_{V_1}=w^j\), a hyperplane power on
\(V_1\cong\PP^3\). Together with the Gysin class
\(\iota_{F,*}(\eta^{j-1})\) supported on the disjoint divisor, this
gives generators for \(H^{2j}(V_1)\oplus H^{2j}(F)\). Hence
\(H^{2j}(\widetilde{Y})\to H^{2j}(Z_{S_b})\) is surjective
for all \(j\ge 1\). For \(j=0\), the map
\(H^0(\widetilde{Y})\to H^0(Z_{S_b})\) is surjective
unless \(S_b=\{V_1,F\}\), in which case its cokernel is \(\QQ(0)\).
The sequence for compact supports gives positive-depth homology
only for \(S_b=\{V_1,F\}\), namely
\(H_c^1(U_{\{V_1,F\}})=\QQ(0)\) (depth~\(1\), rank~\(1\)).
Thus \(R_-(f)=1\).

\emph{(2) \((2,2,2,3)\): \(m=1\), \(N=4\), \(A=2\), \(q=1\), \(g=9\),
\(\lambda=(2,2,2)\), \(\delta=(1,1,1)\), \(\delta_F=0\).}
Since \(q=1\), the divisor \(F\) is crepant and never active. Thus
the \(8\) literal copies correspond bijectively to the \(8\) subsets
\(S\subseteq\{0,1,2\}\). Here \(Q\cong\PP^1_x\), with
\(H^{2*}(Q)=\QQ[h]/(h^2)\) and \(s|_Q=2h\), since
\(\sum_{j=0}^{1}s_j G_j(x,0)=0\) has bidegree \((1,2)\) on
\(\PP^1_s\times\PP^1_x\). The intersections
\(Q_0,Q_1\cong Q\times\PP^1\) have cohomology ring
\(\Redge=\QQ[h,x]/(h^2,x^2)\), where \(x\) is the hyperplane class
from the second factor. Pulling back \(\operatorname{div}(r)\) of class \(s-h/3\)
and \(\operatorname{div}(y_1)\) of class \(h/3\) using the valuations
of \(v_0=(1,0,0)\), \(v_1=(2/3,1/3,1/3)\), and
\(v_2=(1/3,2/3,2/3)\) gives
\[
  3V_0+2V_1+V_2=3s-h,\qquad 3X+V_1+2V_2=h
  \qquad\text{on }\widetilde{Y}\setminus F.
\]
On \(Q_1=V_1\cap V_2\) we have \(V_0=0\), \(s=2h\), and \(X=x\).
Restricting the two relations gives \(2V_1+V_2=5h\) and
\(V_1+2V_2=h-3x\), so \(\alpha_1:=V_2|_{Q_1}=-h-2x\).
On the internal \(\PP^1\)-bundle \(V_1\to Q_1\) with disjoint
sections \(Q_0,Q_1\), eliminating \(V_1\) from the divisor
relations gives
\(V_0|_{V_1}=V_2|_{V_1}+s-h+2x=\xi-\alpha_1\),
where \(\xi:=V_2|_{V_1}\). Since \((V_0|_{V_1})(V_2|_{V_1})=0\),
the projective bundle formula gives
\(H^{2*}(V_1)=\Redge\oplus\Redge\cdot\xi\) with \(\xi(\xi-\alpha_1)=0\).
The restriction map
\(H^{2*}(V_1)\to H^{2*}(Q_0)\oplus H^{2*}(Q_1)\)
is given by \(u+v\xi\mapsto(u,u+v\alpha_1)\). Its cokernel is
\(\Redge/(\alpha_1)=\QQ[h,x]/(h^2,x^2,h+2x)\cong\QQ[x]/(x^2)\),
of dimension~\(2\) with Hilbert series \(1+t\).

For \(S\subseteq\{0,1,2\}\), decompose \(U_S=\widetilde{Y}\setminus Z_S\)
into the open part \(U_{\mathrm{out}}\) (\(M_0\setminus D_0\) if
\(0\in S\), \(M_0\setminus Q\) if \(0\notin S\)) and the closed part
\(Z_{\mathrm{in}}\) over \(Q\). The restriction calculation and the
sequence for compact supports give
\(H_c^{\mathrm{odd}}(U_{\mathrm{out}})=0\). The only positive-depth contribution,
\(\Gr_3^W H_c^4(U_{\mathrm{out}})\cong H^3(D_0)\) of depth~\(1\) and
rank \(2g=18\), occurs when \(0\in S\).

For \(S=\{0,2\}\) we have
\(Z_{\mathrm{in}}=V_1\setminus(Q_0\sqcup Q_1)\). The sequence for
compactly supported cohomology and the cokernel calculation give
\(H_c^{2j+1}(Z_{\mathrm{in}})\cong(\Redge/(\alpha_1))_j\),
of pure weight \(2j\) and depth~\(1\), with total rank~\(2\).
In even degrees we have purity of weight \(2j\) for \(H_c^{2j}\).
For every other \(S\subseteq\{0,1,2\}\), the possibilities for
\(Z_{\mathrm{in}}\) are \(\varnothing\), a compact union of components with pure
Tate cohomology, an affine space bundle over \(Q\) or \(Q_i\), and
\((V_1\cup V_2)\setminus Q_0\). In the last case,
\(H^{2*}(V_1\cup V_2)\to H^{2*}(Q_0)\) is surjective
because \(H^{2*}(V_2)\to H^{2*}(Q_1)\) and
\(H^{2*}(V_1)\to H^{2*}(Q_0)\) are both split surjections.
Thus in all these other cases \(H_c^{\mathrm{odd}}(Z_{\mathrm{in}})=0\) and
\(H_c^{2j}(Z_{\mathrm{in}})\) is pure Tate of weight \(2j\).

In the long exact sequence for \(Z_{\mathrm{in}}\subset U_S\), the
connecting map
\(H_c^{2j+1}(Z_{\mathrm{in}})\to H_c^{2j+2}(U_{\mathrm{out}})\)
vanishes by weight considerations. The source has weight \(2j\),
whereas the target has weights \(2j+2\) and possibly \(2j+1\).
Consequently homology vanishes at depths \(\ge 2\) for all \(8\) copies.
The \(4\) copies with \(0\in S\) contribute \(4\cdot 18=72\),
and \(S=\{0,2\}\) contributes a further \(2\). Thus \(R_-(f)=74\) and
\(R_-(f_{\PP^1})=2\cdot 74=148\).

\emph{(3) \((1,4,2,2)\): \(m=2\), \(N=6\), \(A=2\), \(q=3\), \(g=97\),
\(\delta_0=1\), \(\delta_1=2\), \(\delta_F=2\).}
Since \(d=2\), the chain consists of \(V_0=D\) and \(V_1\).
Here \(B=\mathrm{pt}\), \(F\cong\PP^5\), \(Q\cong\PP^1\), and \(V_1\to Q\)
is a \(\PP^4\)-bundle with relative hyperplane class \(w=X|_{V_1}\).
Several copies can have the same active set. We compute the rank
for each set before counting the copies. With \(F\) inactive, there
are four possibilities for \(S\subseteq\{0,1\}\).
\begin{itemize}
\item For \(S=\varnothing\), the complement \(U_\varnothing=\widetilde{Y}\)
contributes only at depth~\(0\).
\item For \(S=\{1\}\), surjectivity of \(H^{2*}(K)\to H^{2*}(Q)\)
and the identity \(X|_{V_1}=w\) imply that
\(H^{2*}(\widetilde{Y})\to H^{2*}(V_1)\) is surjective in all
degrees. Thus \(U_{\{1\}}=\widetilde{Y}\setminus V_1\) has no positive-depth
homology.
\item For \(S=\{0,1\}\) we have \(U_{\{0,1\}}=M_0\setminus D_0\).
Since \(H^{2*}(M_0)\to H^{2*}(D_0)\) is surjective and
\(H^{\mathrm{odd}}(M_0)=0\), we obtain \(H_c^{\mathrm{odd}}(M_0\setminus D_0)=0\).
The only positive-depth piece is
\(\Gr_5^W H_c^6(M_0\setminus D_0)\cong H^5(D_0)\),
of depth~\(1\) and rank \(2g=194\).
\item For \(S=\{0\}\), the open part of \(U_{\{0\}}\) is
\(M_0\setminus D_0\) and its closed complement is
\(V_1\setminus Q_0\), an \(\AAsp^4\)-bundle over \(Q\). The latter has
\(H_c^{\mathrm{odd}}=0\) and pure weight \(2j\) in \(H_c^{2j}\).
The compactly supported cohomology sequence therefore gives vanishing
in depths \(\ge 2\) and the same contribution from \(H^5(D_0)\) at
depth~\(1\), of rank~\(194\).
\end{itemize}
We now remove \(F\cong\PP^5\) in the copies for which \(F\) is
active. Since \(H^{\mathrm{odd}}(F)=0\), the only additional contribution
comes from the exact sequence for \(F\subset U_S\). It is
\(\coker(H_c^{2j}(U_S)\to H^{2j}(F))\) in
\(H_c^{2j+1}(U_S\setminus F)\), of pure weight \(2j\) and depth~\(1\).
For \(j\ge 1\), the class \(\iota_{F,*}(\eta^{j-1})\) vanishes on
\(V_0\cup V_1\) and hence lifts to \(H_c^{2j}(U_S)\). Its restriction
spans \(H^{2j}(F)\), so the cokernel vanishes. For \(j=0\), the
map \(H_c^0(U_S)\to H^0(F)=\QQ\) is surjective if
\(S=\varnothing\) and zero if \(S\ne\varnothing\). Thus it contributes
rank~\(1\) precisely when \(S\ne\varnothing\).

The condition \(0\in S\) holds for \(\delta_0\lambda_1 q=1\cdot 3\cdot 3=9\)
copies, contributing \(9\cdot 194=1{,}746\). The divisor \(F\) is
active with \(S\ne\varnothing\) in \(\delta_F(\lambda_0\lambda_1-1)=2\cdot 5=10\)
copies, contributing \(10\). We obtain \(R_-(f)=1{,}756\), and
Proposition~\ref{prop:gysin-foundations}(2) gives
\(R_-(f_{\PP^1})=2\cdot 1{,}756=3{,}512\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gysin-bounds-main}]
Theorem~\ref{thm:res-indep-lower} and Corollary~\ref{cor:two-block-floor}
give~(1) and~(2). For~(3), fix any projective complete exceptional-SNC
resolution \(f'\colon M'\to X\) of a listed target \(X=Y\times T\),
with \(T=\mathrm{pt}\) if \(X=Y\). For each copy \(b\), set
\(Z_{S_b}=\bigcup_{i\in S_b}E'_i\) and \(U_{S_b}=M'\setminus Z_{S_b}\).
If the union is disconnected and nonempty, the exact sequence
\(H^0(M')\to H^0(Z_{S_b})\to H_c^1(U_{S_b})\)
gives at least one class of weight~\(0\) in \(H_c^1(U_{S_b})\).
By~\eqref{eq:deligne-pd}, this class contributes in a \emph{diagonal}
bidegree at depth~\(1\), disjoint from the two outermost off-diagonal
bands.

Since \(\Sing(Y\times T)=(\Lambda\times T)\sqcup(B\times T)\) and
each exceptional prime has irreducible image, a copy active over both
\(\Lambda\times T\) and \(B\times T\) has disconnected active
boundary. Let \(L_\Lambda\) and \(L_B\) denote the products of the log
discrepancies of the primes of \(f'\) over \(\Lambda\times T\) and
\(B\times T\), respectively. Then \(Q_{f'}(1)=L_\Lambda L_B\). On each
side precisely one choice of copy coordinates leaves all primes inactive, so
exactly \((L_\Lambda-1)(L_B-1)\) copies are active on both sides.

\begin{itemize}
\item \emph{Dimension~\(5\): \((2,2,2,3)\), \(X=Y\times\PP^1\).}
The three chain primes over \(\Lambda\times\PP^1\) all have discrepancy
\(1\) on the terminal open set \((Y\setminus B)\times\PP^1\). Hence
Lemma~\ref{lem:forced-valuations} gives \(L_\Lambda\ge 2^3=8\). The prime
\(F\times\PP^1\) is crepant, and we use only \(L_B\ge 1\).
With \(g=9\), \(A=2\), and \(B_\Delta=1\), the bound~\eqref{eq:res-indep-bound}
gives \(R_-(f')\ge 2\cdot 9\cdot 1\cdot 1\cdot 8=144\).
Proposition~\ref{prop:three-designated}(2) gives the upper bound \(148\).
\item \emph{Dimension~\(7\): \((1,4,2,2)\), \(X=Y\times\PP^1\).}
Over \(\Lambda\times\PP^1\), the designated resolution has discrepancies
\(1,2\), so the target is terminal there. By
Lemma~\ref{lem:forced-valuations}, all discrepancy-one valuations
over this stratum occur on the designated resolution. Thus the
horizontal prime \(D_0\times\PP^1\)
is the unique valuation of discrepancy~\(1\) there and appears on \(f'\).
Lemma~\ref{lem:second-prime} forces \(f'\) to extract another prime
over \(\Lambda\times\PP^1\) of discrepancy \(\ge 2\) (log discrepancy \(\ge 3\)).
Hence \(L_\Lambda\ge 2\cdot 3=6\).

Over \(B\times\PP^1\) the designated resolution extracts one prime of
discrepancy~\(2\). Any other divisorial valuation centered in
\(B\times\PP^1\) is exceptional over \(\widetilde{Y}\times\PP^1\) with
center in \(F\times\PP^1\), hence has discrepancy \(\ge 1+2=3\).
Thus every prime over \(B\times\PP^1\) has log discrepancy \(\ge 3\),
and \(L_B\ge 3\). Adding the diagonal contributions from disconnected
boundaries to the two outermost bands gives
\[
  R_-(f')\ge 2\cdot 97\cdot L_\Lambda L_B+(L_\Lambda-1)(L_B-1)
  \ge 194\cdot 6\cdot 3+5\cdot 2=3{,}502,
\]
and Proposition~\ref{prop:three-designated}(3) gives the upper bound
\(3{,}512\).
\item \emph{Dimension~\(4\): \((1,3,2,2)\), \(X=Y\).}
Over \(\Lambda\) the unique crepant valuation is \(D_0\), since
\(V_1\) has discrepancy~\(1\) and every valuation exceptional over
\(\widetilde{Y}\) has discrepancy \(\ge 1\). Lemma~\ref{lem:forced-valuations}
forces \(D_0\) to appear on \(f'\), and Lemma~\ref{lem:second-prime}
forces another prime over \(\Lambda\) of discrepancy \(\ge 1\).
Thus \(L_\Lambda\ge 2\). Over \(B\) we have
\(q=2\), so terminality gives \(L_B\ge 2\). Hence
\((L_\Lambda-1)(L_B-1)\ge 1\) and \(R_-(f')\ge 1\).
Proposition~\ref{prop:three-designated}(1) attains this bound, proving
\(R_-^{\min}(Y)=1\).\qedhere
\end{itemize}
\end{proof}

\begin{remark}[The case \(R_-=0\) and dependence on the resolution]
In~\cite[Theorem~A and Section~3]{Hex1397}, a terminal \(12\)-fold Veronese cone over the smooth
intersection of two quadrics in \(\PP^8\) has \(\hst^{6,6}=-6\) and
\(R_-(f_0)=0\) on a designated resolution. See
\hyperlink{theorem.bp.supp.1.4}{Remark~S1.4(d)} in the supplement for the cone
calculation. By Theorem~\ref{thm:res-indep-lower}, such vanishing is
impossible for any clearing product of a weighted BP--Dais completion
with \(A\ge 2\) and \(p_g(Z)>0\). Its persistent off-diagonal bands force
\(R_-(f')\ge 4p_g(Z)>0\) on every projective complete exceptional-SNC
resolution.

The rank \(R_-(f')\) itself depends on the resolution. On the designated
two-weight resolution, blowing up a point of \(F\) strictly increases
\(R_-\) (\hyperlink{theorem.bp.supp.2.3}{Proposition~S2.3} and
\hyperlink{table.bp.supp.2}{Table~S2}). To determine the minima in
\(144\le R_-^{\min}\le 148\) and \(3{,}502\le R_-^{\min}\le 3{,}512\),
one must account for all admissible resolutions.
\end{remark}

\begin{problem}
\label{prob:open}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item \emph{Minima over resolutions.} Determine \(R_-^{\min}(Y\times T)\)
for a fixed target. In particular, does
\(R_-^{\min}(Y^{(2,2,6,6)}\times\PP^1)\) equal \(144\),
\(148\), or an intermediate value? Determine also the minimum for
\(Y^{(2,4,4,4,4)}\times\PP^1\) within \([3{,}502,3{,}512]\).
\item \emph{Explicit SNC resolutions.}
Construct explicit projective complete exceptional-SNC resolutions
and compute their Gysin carriers for multi-weight completions beyond
the two-weight curve family. Examples include the three-weight curve
model \(\mathbf{a}=(2,2,4,8)\) and the surface model \(\mathbf{a}=(2,2,4,4,4)\).
For these models, Theorem~\ref{thm:general-main} gives the exact
stringy \(E\)-function and proves persistence of negativity without
constructing an explicit resolution.
\item \emph{Non-product examples.} Classify the non-product Gorenstein
canonical varieties outside the weighted BP--Dais family whose
stringy Hodge polynomials have negative coefficients.
\end{enumerate}
\end{problem}

\section{Arithmetic checks and disclosure}
\label{sec:diagnostics}

The accompanying script \texttt{verify\_bp\_dais\_mixed.py} checks
finite instances of the formulas in the paper and supplement.
It uses only exact integer and rational arithmetic from the Python
standard library. We ran it with \mbox{\texttt{python3 -B -O}}.
\begin{itemize}
\item The general log-stack numerator~\eqref{eq:N-split} agrees
exactly (\(\text{diff}=0\)) with the two-weight formula
\eqref{eq:two-weight-Hst} in \(42\) common specializations.
\item The script checks the SNC telescoping identity and lattice coset
sums for all \(769\) admissible two-weight quadruples with
\(1\le n\le 10\) and \(2\le\ell\le 7\). It tests \(2{,}063\)
diagonal residues in~\eqref{eq:sparse-Ce}. The \(8g\) bound applies
to the \(739\) tuples with \(A\ge 2\), excluding the \(30\) tuples
with \(A=1\). The dimension search extends through \(m=20\).
\item Further checks cover the \(p_g(Z)=0\) surface
example~\eqref{eq:dp-counterexample} and the \(p_g(Z)>0\)
outermost bands for five models with several weights or an auxiliary
surface, each paired with five clearing factors (including products
with curves and K3 surfaces having nondiagonal Hodge polynomials).
The script also checks three \(A=1\) models (including the nondiagonal
surface case \((6,6,6,3,3)\)), the margin in the curve case for
\(1\le m\le 15\) and \(2\le A\le 15\), the Vandermonde minors (\(155\) exact
determinants), and the discrepancy copies giving the three ranks
\(1,148,3{,}512\) in Proposition~\ref{prop:three-designated}.
\end{itemize}
The supplement lists all seven modules in
\hyperlink{table.bp.supp.3}{Table~S3}. Module~5 sums over supports
to compute the seven rows of \hyperlink{table.bp.supp.2}{Table~S2}.
Module~7 independently enumerates the \(4,8,18\) copies in the three
cases above using the restriction maps computed in
Section~\ref{subsec:three-witnesses}.

\paragraph{AI use and verification disclosure.}
Generative AI assisted with editing, proof review and development of
the verification script. The proofs give the geometric and cohomological
arguments. The script checks finite arithmetic consequences. In particular,
\texttt{weighted\_yh\_N} takes the exponents and \(m\) as input, so it
neither tests transversality for a given \(C,P\) nor constructs a
resolution. The author is responsible for the paper.

\clearpage
\section*{Supplementary Material}
\setcounter{section}{0}
\setcounter{table}{0}
\setcounter{equation}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\thetable}{S\arabic{table}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHsection}{bp.supp.\arabic{section}}
\renewcommand{\theHtable}{bp.supp.\arabic{table}}
\renewcommand{\theHequation}{bp.supp.\arabic{equation}}

\noindent The proofs of the theorems in the
\hyperlink{section.1}{Introduction} are independent of this supplement.
Section~\ref{sec:supp-cones} treats polarized join--Veronese cones.
Section~\ref{sec:supp-gysin} computes Gysin ranks for the designated
toroidal resolution and its point blowups. Section~\ref{sec:supp-diag}
lists the arithmetic checks. We retain the notation \(t=uv\), \([k]_z\),
\(\HH\), \(\HS\), \((n,\ell,a,d)\), and \(m,N,c,L,A,q,g,M,\lambda_i,\delta_i\).

\tableofcontents

\section{Polarized join--Veronese cones and a bandwise cyclotomic criterion}
\label{sec:supp-cones}

\subsection{The cone multiplier and criteria for poles and signs}

Proposition~\ref{prop:supp-cone-mult} alone allows a klt seed with
\(\QQ\)-Cartier canonical divisor. In
\hyperlink{equation.1.2}{equation~(2) of the main paper}, let \(D\)
clear the denominators of the positive rational log discrepancies
\(\lambda\). Adjoin \(z\) with \(z^D=t=uv\), set \(t^\lambda=z^{D\lambda}\),
and use \((t-1)/(t^\lambda-1)\) for each divisor. The sign change
from \((u,v)\) to \((-u,-v)\) fixes \(z\). Thereafter the canonical
divisors are Cartier and the powers of \(t\) integral.

\begin{proposition}[Cone multiplier for a polarized klt seed]
\label{prop:supp-cone-mult}
Let \(S\) be a normal projective klt variety of dimension \(n_S\ge 1\),
and let \(H\) be an ample Cartier divisor whose section ring
\(R(S,H)=\bigoplus_{r\ge 0}H^0(S,\mathcal{O}_S(rH))\) is generated in
degree~\(1\). Suppose \(-K_S\sim_{\QQ} iH\) for an integer \(i\ge 1\).
Adjoin \(k\ge 1\) degree-\(1\) variables \(z_1,\dots,z_k\)
to form the projective join \(J:=\Proj R(S,H)[z_1,\dots,z_k]\).
Choose \(m_V\ge 1\) with \(b:=(i+k)/m_V\in\ZZ_{>0}\). Adjoining one
more variable of degree~\(1\) to the \(m_V\)-th Veronese subring
\(R(J,m_V\mathcal{O}_J(1))\) gives a projective cone \(X\).
Then \(X\) is a normal projective klt variety of dimension
\(N=n_S+k+1\) with \(-K_X\sim_{\QQ}(b+1)\mathcal{O}_X(1)\),
\begin{equation}\label{eq:supp-kernel}
  \HS(X;u,v)=K_{i,k,m_V,b}(t)\,\HS(S;u,v),\qquad
  K_{i,k,m_V,b}(t):=\frac{[b+1]_t[m_V]_{t^b}}{[i]_t},
\end{equation}
and anticanonical degree
\((-K_X)^N=(b+1)^N m_V^{n_S+k} H^{n_S}\).

\emph{Cartier case.} If \(K_S\sim -iH\) as Cartier divisors, then
\(K_X\sim -(b+1)\mathcal O_X(1)\) as Cartier divisors and \(X\) is
Gorenstein canonical.
\end{proposition}

\begin{proof}
For \(J\), take
\(P:=\PP_S(\mathcal{O}_S^{\oplus k}\oplus\mathcal{O}_S(H))\)
in the quotient convention, with projection \(p\colon P\to S\) and
tautological class \(\xi\). The morphism \(P\to J\) contracts the
horizontal divisor \(E\cong S\times\PP^{k-1}\) of class \(\xi-p^*H\)
to the vertex \(\PP^{k-1}\subset J\) of codimension \(n_S+1\ge 2\)
and is an isomorphism off \(E\). Since \(S\) is normal and \(R(S,H)\)
is the full section ring, \(J\) is normal. The canonical bundle formula
\(K_P\sim_{\QQ}-(i+k)\xi+(i-1)E\) gives
\(K_J\sim_{\QQ}-(i+k)\mathcal{O}_J(1)\) off the vertex and hence everywhere,
with discrepancy \(i-1\ge 0\) (log discrepancy \(i\ge 1\)) along \(E\).
Both formulas hold up to linear equivalence if \(K_S\sim -iH\) as
Cartier divisors.

Pull back \(P\to S\) to a log resolution of \(S\). Smooth base change
preserves the vertical discrepancies, and each vertical exceptional
divisor meets the pullback of \(E\) transversely. Over each open stratum
of the resolution of \(S\), the horizontal divisor is a
\(\PP^{k-1}\)-bundle and its complement is an \(\AAsp^k\)-bundle.
The sum over strata therefore multiplies \(\HS(S)\) by
\(t^k+[k]_t/[i]_t=[i+k]_t/[i]_t\).
Birational change of variables justifies this computation even if the
vertex lies in the smooth locus of \(J\). The relation
\(\xi^{k+1}=\xi^k p^*H\) gives \(\int_P\xi^{n_S+k}=\int_S H^{n_S}\).

The normal graded ring \(R(S,H)[z_1,\dots,z_k]\) is the full section
ring of \(\mathcal{O}_J(1)\), since sections extend across the vertex
of the affine cone, which has codimension at least two. Grouping
the degree-\(1\) generators shows that the \(m_V\)-th Veronese
subring is generated in degree~\(1\). Repeating the construction with
one new variable over \((J,m_V\mathcal{O}_J(1))\), of index \(b=(i+k)/m_V\),
introduces the factor \([b+1]_t/[b]_t\). The identity
\([i+k]_t=[b]_t[m_V]_{t^b}\) now gives~\eqref{eq:supp-kernel}, and
the intersection calculation gives \((-K_X)^N=(b+1)^N m_V^{n_S+k}H^{n_S}\).

Both contractions preserve klt since the vertical log discrepancies
remain positive and the new ones are \(i,b>0\). In the Cartier case
the two linear equivalences make \(K_X\) Cartier. Thus discrepancies
are integral and nonnegative, and klt implies Cohen--Macaulayness.
\end{proof}

\begin{theorem}[Cyclotomic criterion and convolution formula for the signs]
\label{thm:supp-negative}
Let \(S\) be a normal projective Gorenstein canonical seed with
polynomial numerator \(\mathcal{N}:=[A]_t\HS(S)\in\ZZ[u,v]\) for some \(A\ge 1\).
Write \(\mathcal{N}=\sum_\delta w_\delta\mathcal{N}_\delta(t)\), where
\(\mathcal{N}_\delta(t)=\sum_k\nu_{\delta,k}t^k\). Let \(H\) be a normally
generated ample Cartier divisor with \(-K_S\sim iH\) for \(i\ge 1\),
and let \(X\) be the Gorenstein canonical cone of
Proposition~\ref{prop:supp-cone-mult} with parameters \((i,k,m_V,b)\).
For \(e>1\) put
\[
  \epsilon_e:=\mathbf{1}_{e\mid i}+\mathbf{1}_{e\mid A}
              -\mathbf{1}_{e\mid(b+1)}-\mathbf{1}_{e\mid bm_V}+\mathbf{1}_{e\mid b}.
\]
For \(\nu\in\ZZ\), define
\[
  \mathscr{R}(\nu):=\sum_{j=0}^{m_V-1}\#\{(\alpha,\beta)\in\ZZ_{\ge 0}^2:i\alpha+A\beta=\nu-bj\},
  \qquad
  \mathscr{T}(\nu):=\mathscr{R}(\nu)-\mathscr{R}(\nu-1)-\mathscr{R}(\nu-b-1)+\mathscr{R}(\nu-b-2).
\]
Then \(\HS(X;u,v)\) is a polynomial with \(\hst^{p,q}(X)<0\) if and
only if both of the following conditions hold.
\begin{enumerate}[label=(\arabic*)]
\item \(\Phi_e(t)^{\epsilon_e}\mid\mathcal{N}_\delta(t)\) in \(\ZZ[t]\)
for every \(\delta\) with \(\mathcal N_\delta\ne0\), including the diagonal,
and every \(e>1\) with \(\epsilon_e>0\).
\item For \(\delta=p-q\) and \(\nu=\min(p,q)\), we have
\(\sum_{k=0}^{\nu}\nu_{\delta,k}\mathscr{T}(\nu-k)<0\).
\end{enumerate}
To evaluate a summand of \(\mathscr{R}(\nu)\) with \(\mu_j:=\nu-bj\ge 0\),
put \(g_0:=\gcd(i,A)\). The summand vanishes if \(g_0\nmid\mu_j\).
Otherwise it equals
\(\max\bigl(0,\,1+\bigl\lfloor(\lfloor\mu'_j/A'\rfloor-\beta_0)/i'\bigr\rfloor\bigr)\),
where \((i',A',\mu'_j):=(i,A,\mu_j)/g_0\) and \(\beta_0\in\{0,\dots,i'-1\}\)
is the solution of \(A'\beta_0\equiv\mu'_j\pmod{i'}\) (take \(\beta_0:=0\) if \(i'=1\)).
\end{theorem}

\begin{proof}
By~\eqref{eq:supp-kernel},
\(\HS(X)=[b+1]_t[m_V]_{t^b}\mathcal{N}/([i]_t[A]_t)\).
Using \([a]_t=\prod_{e>1,e\mid a}\Phi_e(t)\) and
\([m_V]_{t^b}=(1-t^{bm_V})/(1-t^b)\), we factor the rational function
multiplying the polynomial numerator. The multiplicity of \(\Phi_e(t)\)
in its denominator minus that in its numerator is \(\epsilon_e\). Since
\([i]_t[A]_t\in\ZZ[t]\) is monic and distinct bands cannot cancel
one another, condition~(1) is equivalent to polynomiality.
Expansion at \(t=0\) gives
\[
  \frac{[b+1]_t[m_V]_{t^b}}{[i]_t[A]_t}
  =\frac{(1-t)(1-t^{b+1})}{(1-t^i)(1-t^A)}\sum_{j=0}^{m_V-1}t^{bj}
  =\sum_{\nu\ge 0}\mathscr{T}(\nu)t^\nu,
\]
so convolution with the specified band gives the coefficient in~(2).
The floor formula counts precisely the values
\(\beta=\beta_0+i'\kappa\) with \(\kappa\in\ZZ_{\ge 0}\) and
\(A'\beta\le\mu'_j\).
\end{proof}

\subsection{Explicit cone catalog and comparison twelvefold}

To compute \(\HH(Z)\) and \(\HH(Z')\) for the examples below,
we use the cohomology of weighted projective space~\cite{bp-supp-Dol82}.
Let \(\mathcal Z\) be a quasismooth complete intersection of dimension
\(\nu\) and degrees \(d'_1,\ldots,d'_{c'}\) in the smooth stack
\(\mathcal P_{\mathbf w'}=[(\AAsp^{s'}\setminus\{0\})/\GGm]\)
with arbitrary positive weights \(w'_j\). Put
\(\Gamma(k)=[z^k]\prod_j(1-z^{w'_j})^{-1}\), with value zero for \(k<0\).
Represent \(\mathcal O(-1)\) by \(x\) and extend the Euler characteristic
\(\mathcal L(x^a)=\chi(\mathcal P_{\mathbf w'},\mathcal O(-a))
=\Gamma(-a)+(-1)^{s'-1}\Gamma(a-\sum_j w'_j)\) linearly.
The weighted Euler sequence gives
\(\prod_j(1+yx^{w'_j})/(1+y)\) as the generating series for the
exterior powers of the ambient cotangent bundle. The conormal sequence
divides it by \(\prod_\alpha(1+yx^{d'_\alpha})\) on \(\mathcal Z\).
The Koszul resolution contributes \(\prod_\alpha(1-x^{d'_\alpha})\)
on pushforward. Expanding in \(y\), we obtain
\(\chi_p=\chi(\mathcal Z,\Omega^p_{\mathcal Z})\) and the ordinary
Hodge polynomial of the coarse space as follows.
\[
  \chi_p:=[y^p]\mathcal{L}\!\left(
  \frac{\prod_{j}(1+yx^{w'_j})\prod_{\alpha}(1-x^{d'_\alpha})}
       {(1+y)\prod_{\alpha}(1+yx^{d'_\alpha})}\right),
  \qquad
  \HH=[\nu+1]_t+\sum_{p=0}^{\nu}(-1)^{\nu-p}\bigl(\chi_p-(-1)^p\bigr)u^p v^{\nu-p}.
\]

Indeed, coarse pushforward is exact and takes invariant differentials
on finite quotient charts. These compute the ordinary Hodge components
of the coarse space~\cite[Section~2.5]{bp-supp-PS08}. By weak Lefschetz
and duality, only middle cohomology remains after subtracting the
ambient polynomial \([\nu+1]_t\), whose contribution to
\(\chi_p\) is \((-1)^p\).

\begin{proposition}[Weighted cone catalog]
\label{prop:supp-catalog}
For the four listed weighted BP--Dais seeds \(S=Y_P\) with \(m=1\), take
\(H=\mathcal{O}_{Y_P}(q_H)\) with
\(q_H=N_{\mathrm{wt}}\). In each case the ambient weights form a
divisibility chain and divide \(q_H\). It follows that \(R(Y_P,H)\)
is generated in degree~\(1\) by grouping monomial factors greedily
in decreasing order of weight and applying
Dolgachev's vanishing \(H^1(\PP,\mathcal{O}_{\PP}(k))=0\)~\cite{bp-supp-Dol82}
for surjectivity of restriction.
Proposition~\ref{prop:supp-cone-mult} and Theorem~\ref{thm:supp-negative}
then give the Gorenstein canonical cones in Table~\ref{tab:supp-cones}.
The three curve seeds come from \hyperlink{theorem.2.5}{Proposition~2.5}
of the main paper and the surface seed from
\hyperlink{theorem.3.3}{Proposition~3.3(2)}.
\end{proposition}

\begin{table}[htbp]
\centering
\caption{Weighted BP--Dais Veronese cones (\(m=1\)) and selected negative stringy Hodge numbers.}
\label{tab:supp-cones}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrccr@{}}
\toprule
Model & \(\mathbf{a}\) & \(A\) & \(N_{\mathrm{wt}}\) & \(p_g(Z)\) & \(q_H\) & \((i,k,m_V,b)\); \(\dim X\) & Kernel \(K\) & Sample negative entries & \((-K_X)^N\)\\
\midrule
\(X_6^{(2,2,2,4)}\) & \((2,2,2,4)\) & \(3\) & \(2\) & \(1\) & \(2\) & \((2,1,3,1)\); \(6\) & \([3]_t\) & \(\hst^{3,2}=-1\) & \(155{,}520\)\\
\(X_{12}^{(2,2,4,8)}\) & \((2,2,4,8)\) & \(3\) & \(4\) & \(5\) & \(4\) & \((1,7,4,2)\); \(12\) & \([3]_t[4]_{t^2}\) & \(\hst^{3,2}=-5\) & \(160{,}489{,}808{,}068{,}608\)\\
\(X_6^{(2,2,6,6)}\) & \((2,2,6,6)\) & \(2\) & \(3\) & \(9\) & \(3\) & \((1,1,2,1)\); \(6\) & \([2]_t^2\) & \(\hst^{3,2}=-9\) & \(129{,}024\)\\
\(X_7^{(2,2,4,4,4)}\) & \((2,2,4,4,4)\) & \(3\) & \(2\) & \(3\) & \(2\) & \((2,1,3,1)\); \(7\) & \([3]_t\) & \(\hst^{3,3}=-28,\,\hst^{4,2}=-3\) & \(3{,}732{,}480\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Products, poles, and comparison examples]
\label{rem:supp-comparison}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For \(\mathbf{a}=(2,2,4,4,4)\), the sevenfold cone \(X_7^{(2,2,4,4,4)}\)
and the product \(Y_P\times\PP^2\) have the same stringy Hodge polynomial
\([3]_t\HS(Y_P)\). Their anticanonical degrees differ, since
\((-K_{X_7})^7=3{,}732{,}480\ne 241{,}920=(-K_{Y_P\times\PP^2})^7\)
(the ratio is \(108/7\)).
\item For \(Y_P^{(2,2,4,8)}\) (\(i=1,k=7,A=3\)), changing \((m_V,b)\)
from \((4,2)\) to \((8,1)\) preserves the dimension~\(12\) but replaces the
kernel by \([2]_t[8]_t\). This kernel lacks the factor \(\Phi_3\)
(\(\epsilon_3=1\)), and \(\Phi_3\nmid\mathcal{N}_1=-5t^2[2]_t\).
Consequently, \(\HS\) is not a polynomial.
\item In the unweighted case \(\mathbf{a}=(2,2,2,2)\), \(m=1\),
\(A=2\), we have
\([2]_t\HS(Y_P)=1+2t+14t^2+14t^3+2t^4+t^5-t^2(u+v)\).
This recovers the Huang--Satriano fivefold \(Y_P\times\PP^1\) with
\(\hst^{3,2}=-1\)~\cite[Theorem~6.1]{bp-supp-HS26}.
\item \emph{The comparison \(12\)-fold of~\cite{bp-supp-Hex1397}.}
Let \(S=\mathrm{CI}(2,2)\subset\PP^8\) be smooth, so that \(-K_S=5H\) and \(\HH(S)=[7]+9t^3\).
Taking \((i,k,m_V,b)=(5,5,5,2)\) in Proposition~\ref{prop:supp-cone-mult}
gives the terminal \(12\)-fold cone \(X\) of~\cite[Theorem~A and
Section~3]{bp-supp-Hex1397}. We obtain
\(\HS(X)=([7]+9t^3)(1+t^2-t^3+t^4+t^6)\) and \(\hst^{6,6}=3-9=-6\).
On the two-step bundle resolution \(f_0\), the exceptional divisors have
discrepancies \(4\) and \(1\). Every partial complement is an iterated
\(\PP^5/\AAsp^5\)- and \(\PP^1/\AAsp^1\)-bundle over \(S\).
Its ordinary cohomology is therefore pure, giving \(R_-(f_0)=0\).
\end{enumerate}
\end{remark}

\section{All-copy Gysin homology on the designated toroidal resolution}
\label{sec:supp-gysin}

Fix the toroidal complete exceptional-SNC resolution
\(f\colon\widetilde{Y}\to Y\) of an admissible two-weight model \((n,\ell,a,d)\)
from \hyperlink{section.4}{Section~4}.
Put \(r:=d-1\) and \(u_0:=\min(n,\ell)\). For active, inactive, and unrestricted choices
at each chain vertex, respectively, set
\begin{align*}
  p_i&:=[\delta_i], & z_i&:=t^{\delta_i}, & \Lambda_i&:=[\lambda_i]=p_i+z_i, &
  \Lambda_*&:=\prod_{i=0}^{r}\Lambda_i, & Z_*&:=\prod_{i=0}^{r}z_i,
\end{align*}
and let \(C_{\mathrm{last}}:=p_r\prod_{i=0}^{r-1}\Lambda_i\).
For \(0\le i<j\le r\) with \(j-i\ge 2\), define
\[
  W_{ij}:=p_i p_j\prod_{i<k<j}z_k\prod_{k<i\text{ or }k>j}\Lambda_k,
  \qquad
  \mathcal{G}_1:=\sum_{j-i=2}W_{ij},
  \qquad
  \mathcal{G}_2:=\sum_{j-i\ge 3}W_{ij}.
\]
For \(\ell=2\), the polynomials \(J_k\in\ZZ_{\ge 0}[t]\)
(\(0\le k\le r-1\)) record weighted choices on initial segments of the interior
path with no two consecutive vertices inactive.
Set \(J_0:=1\), \(J_1:=p_1+z_1\) for \(r\ge 2\), and
\(J_k:=p_k J_{k-1}+z_k p_{k-1}J_{k-2}\) for \(2\le k\le r-1\).
Put \(J:=J_{r-1}\) and \(\Pi:=p_0 p_r J\), so \(J=1\) and \(\Pi=p_0 p_1\)
when \(r=1\), equivalently \(d=2\).

\subsection{Divisor classes and the decomposition of cohomology}

Let \(x\) denote the hyperplane class pulled back from \(\PP^{\ell-1}\) to each
\(Q_i=Q\times\PP^{\ell-1}\). The projective bundle formula gives
\[
  R:=H^{2*}(Q,\QQ)=\QQ[s,h]/(h^n,\Psi_m),
  \quad
  \Psi_m(s,h):=\sum_{k=0}^{m}(-ah)^k s^{m-k},
  \quad
  \Redge:=H^{2*}(Q_i,\QQ)=R[x]/(x^\ell),
\]
and we set \(\alpha_i:=h-is-(d-i)x\in\Redge\) for \(0\le i\le r-1\). Let
\(X\subset\widetilde{Y}\) be the strict transform of \(\{y_1=0\}\) and put
\(\eta:=-c_1(\mathcal{O}_F(F))/d\in H^2(F,\QQ)\).

\begin{lemma}[Divisor restrictions and ambient decomposition]
\label{lem:supp-divisors}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item On \(\widetilde{Y}\) we have \(\sum_{i=0}^{r}(d-i)V_i=ds-h\) and
\(dX+\sum_{i=1}^{r}iV_i+F=h\). In particular, \(X|_F=\eta+h/d\).
On each intersection the restrictions are \(V_{i+1}|_{Q_i}=\alpha_i\) and
\(V_i|_{Q_i}=(i+1)s-h+(d-i-1)x\). On an internal component \(V_i\)
(\(1\le i\le r-1\)), set \(\xi_i:=V_{i+1}|_{V_i}\). Then
\(V_{i-1}|_{V_i}=\xi_i-\alpha_i\),
\(V_i|_{V_i}=-2\xi_i-(d-i+1)x+(1-i)s+h\), and \(\xi_i(\xi_i-\alpha_i)=0\).
On the last component \(V_r\), set \(w:=X|_{V_r}\). Then \(V_{r-1}|_{V_r}=w+(d-1)s-h\),
\(V_r|_{V_r}=-2w+(2-d)s+h\), and \(w^\ell(w+(d-1)s-h)=0\).
\item For \(D=V_0\), with \(\pi_D\colon D\to D_0\) and \(j\colon Q_0\hookrightarrow D\),
we have the decomposition
\(H^\nu(D)=\pi_D^*H^\nu(D_0)\oplus\bigoplus_{k=1}^{\ell-1}j_*(x^{k-1}\pi_{Q_0}^*H^{\nu-2k}(Q))\).
The pushforwards satisfy \(\pi_{D,*}(V_1 X^{k-1}|_D)=0\) for \(k<\ell\) and
\(\pi_{D,*}(V_1 X^{\ell-1}|_D)=[Q]_{D_0}=h^\ell/d^{\ell-1}\).
\item For the morphism \(\pi\colon\widetilde{Y}\to K\) we have
\[
  H^{2*}(\widetilde{Y},\QQ)
  =\pi^*H^{2*}(K,\QQ)
   \oplus\bigoplus_{i=1}^{r}\bigoplus_{k=1}^{\ell}
     V_i X^{k-1}\cdot H^{2*-2k}(Q,\QQ)
   \oplus\bigoplus_{k=1}^{m+\ell-1}
     \iota_{F,*}\bigl(\eta^{k-1}\pi_F^*H^{2*-2k}(B,\QQ)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Along \(Q\), the ray \(v_i=\frac{1}{d}(d-i,i^\ell)\) gives
valuation \((d-i)/d\) on the blowup coordinate \(r\) (class \(s-h/d\)) and \(i/d\) on \(y_1\)
(class \(h/d\)). Along \(B\) the quotient of type \(\frac{1}{d}(1^{m+\ell})\) gives
\(\operatorname{ord}_F(r)=0\) and \(\operatorname{ord}_F(y_1)=1/d\).
Clearing denominators yields the global identities. Restricting
\(dX+\sum_{i=1}^r iV_i+F=h\) to \(F\), where \(V_i|_F=0\) and
\(-F|_F/d=\eta\), gives \(X|_F=\eta+h/d\). On \(Q_i\), each internal
\(V_i\), and the last component \(V_r\), we solve the resulting
\(2\times 2\) systems of determinant \(d\).
In particular, adding the relations on \(V_i\) gives
\(V_{i-1}+V_i+V_{i+1}=s-x\), which determines \(V_i|_{V_i}\).
Since \(Q_{i-1},Q_i\) are disjoint, \(\xi_i(\xi_i-\alpha_i)=0\).
The cone \(\sigma_{d-1}\) omits \(v_{d-2}\), so \(w^\ell V_{r-1}|_{V_r}=0\).

(2) Since \(D_0\) has finite quotient singularities, \(\pi_{D,*}\pi_D^*=\mathrm{id}\).
Restriction of \(j_*(x^{k-1}\pi_{Q_0}^*\beta_k)\) to \(Q_0\) multiplies the class inside
the pushforward by \(V_1|_{Q_0}=h-dx\). This gives a triangular system with diagonal
entries \(-d\ne 0\). The summands are thus independent, and the Betti numbers in
\hyperlink{theorem.4.5}{Lemma~4.5} of the main paper show that they span.
Fiber integration gives the pushforwards. Since \(\mathcal{Q}=\{y_1=\cdots=y_\ell=0\}\subset\mathcal{D}_0\) has generic
stabilizer \(\mu_d\), \([Q]_{D_0}=d(h/d)^\ell=h^\ell/d^{\ell-1}\).

(3) The graded dimensions agree by \hyperlink{theorem.4.5}{Lemma~4.5}.
Restrict a linear relation to \(F\). The chain terms vanish, and
the coefficients of \(\eta^k\) isolate the summands supported there.
In top fiber degree \(k=\ell\) on \(V_1,\dots,V_r\) the coefficient matrix is
the negative Cartan matrix of the path, \(-A_r\), of determinant \((-1)^r d\ne 0\).
Descend through \(k=\ell-1,\dots,1\) by comparing the coefficients of \(x^k\)
on pairwise intersections. The resulting systems are lower
triangular with diagonal entries \(-d,\dots,-2\).
Finally, apply \(\pi_*\pi^*=\mathrm{id}\) on \(H^{2*}(K)\).
\end{proof}

\subsection{Carrier formulas and the effect of a point blowup}

\begin{theorem}[All-copy Gysin homology on the designated toroidal resolution]
\label{thm:supp-main-gysin}
Let \((n,\ell,a,d)\) be admissible and let \(f\colon\widetilde{Y}\to Y\)
be the designated toroidal complete exceptional-SNC resolution.
\begin{enumerate}[label=(\arabic*)]
\item For every literal discrepancy copy \(b\), every weight \(w\), and
every \(p\ge 2\), we have \(H^{-p}(K_{b,w}^{-\bullet})=0\). Hence \(\mathcal{B}_{f,p}(u,v)=0\) for all \(p\ge 2\).
\item With
\[
  \mathcal{C}(u,v):=g t^{m+1}(u+v)\,p_0\prod_{i=1}^{r}\Lambda_i
    +t^{m+1}\bigl([n][\ell]-[2]\bigr)\mathcal{G}_1
    +t^{N+1-u_0}[u_0]\mathcal{G}_2,
\]
we have \(\mathcal{B}_{f,1}(u,v)=[q]\,\mathcal{C}(u,v)+\mathcal{F}(t)\)
and \(R_-(f)=\mathcal{B}_{f,1}(1,1)\), where the additional term is as follows.
\begin{itemize}
\item For \(\ell\ge 3\),
\(\mathcal{F}(t)=[q-1]\bigl(t^{N+1-u_0}[u_0](\Lambda_*-Z_*)+t^{N+1-n}[n-u_0]C_{\mathrm{last}}\bigr)\).
\item For \(\ell=2\), we have \(N=2n\), \(u_0=2\), and \(q>1\implies n\ge 3\).
In this case \(\mathcal{F}(t)=0\) if \(q=1\), and
\[
  \mathcal{F}(t)=[q-1]\bigl(t^{2n-1}[2](\Lambda_*-Z_*)
    +t^{n+2}[n-3]C_{\mathrm{last}}+t^{n+1}\Pi\bigr)
  \qquad\text{if }q>1.
\]
\end{itemize}
\item After summation over all copies, the depth-zero carrier
\(\mathcal{B}_{f,0}(u,v)\) is purely diagonal and equals
\(\mathcal{B}_{f,1}^{\diag}(t)+[q]\Lambda_*(t)\HS(Y)^{\diag}(t)\).
\end{enumerate}
\end{theorem}

\begin{proof}
For a copy \(b\) let \(S\) be the active chain indices and put
\(Z_S=\bigcup_{i\in S}V_i\). The full active boundary \(Z_{S_b}\)
is \(Z_S\) if \(F\) is inactive and \(Z_S\sqcup F\) otherwise.
By Deligne--Poincar\'e duality
(\hyperlink{theorem.5.2}{Proposition~5.2(3)} of the main paper),
for \(U=\widetilde{Y}\setminus Z_{S_b}\) each graded piece of Hodge type \((p_c,q_c)\) and weight \(w_c=p_c+q_c\)
in \(H_c^k(U,\QQ)\) contributes at depth \(p=k-w_c\) in bidegree
\((N-p_c+B_b,N-q_c+B_b)\). Thus vanishing in depths \(p\ge 2\)
is equivalent to \(\Gr_{w_c}^W H_c^k(U,\QQ)=0\) for all \(w_c\le k-2\).

\emph{Step 1. The chain.} Suppose \(F\) is inactive. Then
\(U=U_S:=\widetilde{Y}\setminus Z_S\) for \(S\subseteq\{0,\dots,r\}\).
Set \(M_0:=\Bl_B(K)\) and let \(\pi_0\colon\widetilde{Y}\to M_0\) contract
\(\bigcup_{i=1}^r V_i\) onto \(Q\). The space \(U_S\) is the disjoint union of
the open subset \(U_{\mathrm{out}}\), identified with \(M_0\setminus D_0\) if
\(0\in S\) and with \(M_0\setminus Q\) if \(0\notin S\), and the closed subset
\(Z_{\mathrm{in}}:=(\bigcup_{i=1}^r V_i)\setminus Z_S\).

By \hyperlink{theorem.4.5}{Lemma~4.5} and
\hyperlink{theorem.5.7}{Proposition~5.7} of the main paper, \(H^{\mathrm{odd}}(M_0)=0\),
and both \(H^{2*}(M_0)\to H^{2*}(D_0)\) and \(H^{2*}(M_0)\to H^{2*}(Q)\) are surjective.
Moreover, \(H^{\mathrm{odd}}(Q)=0\), whereas \(H^{\mathrm{odd}}(D_0)=H^{2m+1}(D_0)\) has Hodge type
\(g((m+1,m)+(m,m+1))\). The compactly supported cohomology sequence for
\(D_0\subset M_0\) or \(Q\subset M_0\), respectively, gives
\(H_c^{\mathrm{odd}}(U_{\mathrm{out}})=0\). Except in one case, weight~\(2j\) is the only possible weight
in \(H_c^{2j}(U_{\mathrm{out}})\). When \(0\in S\), the group \(H_c^{2m+2}(U_{\mathrm{out}})\) has weights \(2m+1\) and
\(2m+2\), with \(\Gr_{2m+1}^W H_c^{2m+2}(U_{\mathrm{out}})\cong H^{2m+1}(D_0)\).
This piece has depth~\(1\) and contributes \(g t^{m+1}(u+v)\) after
duality and before the copy shift \(t^{B_b}\).

To analyze \(Z_{\mathrm{in}}\), put \(V_{[u,v]}:=\bigcup_{i=u}^v V_i\) for each
interval \([u,v]\subseteq\{1,\dots,r\}\). The components and intersections \(V_i,Q_i\) in this
interval have purely even Tate cohomology. The restriction
\(H^{2*}(V_{k+1})\to H^{2*}(Q_k)\) is surjective. For \(k+1\le r-1\) the section \(Q_k\) gives a splitting,
and for \(k+1=r\) surjectivity follows from \(w|_{Q_{r-1}}=x\).
Induction using Mayer--Vietoris gives \(H^{\mathrm{odd}}(V_{[u,v]})=0\) and the exact
sequences
\[
  0\longrightarrow H^{2j}(V_{[u,v]})
   \longrightarrow \bigoplus_{i=u}^v H^{2j}(V_i)
   \longrightarrow \bigoplus_{k=u}^{v-1} H^{2j}(Q_k)
   \longrightarrow 0.
\]
The connected components of \(Z_{\mathrm{in}}\) are
\(U_I^{\mathrm{in}}:=V_I\setminus B_I\) for maximal intervals
\(I=[a_I,b_I]\subseteq\{1,\dots,r\}\setminus S\), where \(B_I:=V_I\cap Z_S\).
\begin{itemize}
\item If \(B_I=\varnothing\), equivalently \(I=[1,r]\) and \(0\notin S\), then
\(U_I^{\mathrm{in}}=V_{[1,r]}\) satisfies \(H_c^{\mathrm{odd}}(U_I^{\mathrm{in}})=0\) and its even cohomology
is pure of weight~\(2j\) in the corresponding degree.
\item If \(B_I\) consists of one intersection, either \(B_I=Q_{a_I-1}\) with
\(b_I=r\) or \(B_I=Q_{b_I}\) with \(a_I=1,0\notin S\), then
\(H^{2*}(V_I)\to H^{2*}(B_I)\) is surjective. Indeed, for any \(\beta\in(\Redge)_j\),
pull \(\beta\) back to each internal \(V_i\) by taking \(u_i=\beta,v_i=0\)
in the projective bundle decomposition below. These classes agree on
all intersections and extend to \(V_r\) if \(b_I=r\). Thus
\(H_c^{\mathrm{odd}}(U_I^{\mathrm{in}})=0\) and \(H_c^{2j}(U_I^{\mathrm{in}})\) is pure of weight~\(2j\).
\item Suppose \(I=[a_I,b_I]\) is an \emph{internal gap}, so that
\(a_I-1,b_I+1\in S\). This forces \(1\le a_I\le b_I\le r-1\) and \(d\ge 3\).
Here \(B_I=Q_{a_I-1}\sqcup Q_{b_I}\), and every \(V_i\) with \(i\in I\) is an
internal \(\PP^1\)-bundle with \(H^{2*}(V_i)=\Redge\oplus\Redge\cdot\xi_i\).
By Lemma~\ref{lem:supp-divisors}(1), a class \(u_i+v_i\xi_i\in H^{2j}(V_i)\)
restricts to \(u_i\) on \(Q_{i-1}\) and to \(u_i+v_i\alpha_i\) on \(Q_i\).
Compatibility on the intersections gives \(u_{i+1}=u_i+v_i\alpha_i\). Thus the
restriction \(H^{2j}(V_I)\to H^{2j}(Q_{a_I-1})\oplus H^{2j}(Q_{b_I})\)
sends \((u_i+v_i\xi_i)_{i\in I}\) to
\((u_{a_I},u_{a_I}+\sum_{i\in I}v_i\alpha_i)\). The exact sequence for compact supports identifies the
cokernel as
\[
  H_c^{2j+1}(U_I^{\mathrm{in}})\cong\Bigl(\Redge\Big/\sum_{i\in I}\alpha_i\Redge\Bigr)_j
\]
(a pure Tate structure of weight~\(2j\) and depth~\(1\)), whereas
\(H_c^{2j}(U_I^{\mathrm{in}})\) is pure of weight~\(2j\).
\end{itemize}
The Hilbert series of \(A_I:=\Redge/\sum_{i\in I}\alpha_i\Redge\) depends on the length of the gap.
\begin{itemize}
\item \emph{Short gap \(I=\{i\}\) (\(1\le i\le r-1\)).}
Since \(d-i\ge 2\), substituting \(x=(h-is)/(d-i)\) identifies \(A_{\{i\}}\)
with \(B/(\overline{\Psi}_m)\), where \(\varpi:=h-is\), \(s=(h-\varpi)/i\),
and \(B:=\QQ[h,\varpi]/(h^n,\varpi^\ell)\). The ring \(B\) has Hilbert series \([n][\ell]\)
and a \(1\)-dimensional top component
\(B_{m+1}=\QQ\cdot h^{n-1}\varpi^{\ell-1}\), since \(m+1=n+\ell-2\).
In the identity \((s+ah)\Psi_m(s,h)=s^{m+1}-(-ah)^{m+1}\), we have
\(h^{m+1}=0\) in \(B\) because \(m+1=n+\ell-2\ge n\).
Expanding \(s^{m+1}=i^{-(m+1)}(h-\varpi)^{n+\ell-2}\) in \(B_{m+1}\) gives
\[
  (s+ah)\overline{\Psi}_m
  =\frac{(-1)^{\ell-1}}{i^{m+1}}\binom{n+\ell-2}{n-1}h^{n-1}\varpi^{\ell-1}
  \ne 0\qquad\text{in }B_{m+1}.
\]
Thus \(\overline{\Psi}_m\ne 0\) in \(B_m\), and the ideal \((\overline{\Psi}_m)\) contains all of
\(B_{m+1}\). Consequently \((\overline{\Psi}_m)\subset B\) has Hilbert series
\(t^m+t^{m+1}=t^m[2]\). The Hilbert series of \(A_{\{i\}}\) is therefore
\([n][\ell]-t^m[2]\), with Poincar\'e dual
\(t^N P_{A_{\{i\}}}(t^{-1})\) equal to \(t^{m+1}([n][\ell]-[2])\).
\item \emph{Long gap \(|I|\ge 2\) (so \(d\ge 4\)).}
For distinct \(i_1,i_2\in I\) we have
\(\alpha_{i_2}-\alpha_{i_1}=(i_2-i_1)(x-s)\). Hence
\(\sum_{i\in I}\alpha_i\Redge=(s-x,h-dx)\Redge\). Substituting \(s=x\) and
\(h=dx\) gives \(A_I\cong\QQ[x]/((dx)^n,x^\ell,\Psi_m(x,dx))\). Since
\(L=ad\ge 4\), the polynomial
\(\Psi_m(x,dx)=\bigl((1-(-L)^{m+1})/(1+L)\bigr)x^m\) is a nonzero multiple
of \(x^m\). Also, \(d\ge 4\) implies \(n+2\ell-3=dq\ge 4\) and hence
\(m\ge u_0=\min(n,\ell)\). Indeed, for \(\ell\ge 3\) we have \(m=n+\ell-3\ge n\ge u_0\),
while for \(\ell=2\) we have \(n\ge 3\) and \(m=n-1\ge 2=u_0\).
It follows that \(A_I\cong\QQ[x]/(x^{u_0})\) has Hilbert series \([u_0]\), with
Poincar\'e dual \(t^{N+1-u_0}[u_0]\).
\end{itemize}
In the compactly supported cohomology sequence for
\(Z_{\mathrm{in}}\subset U_S\), the connecting map
\(H_c^{2j+1}(Z_{\mathrm{in}})\to H_c^{2j+2}(U_{\mathrm{out}})\) goes from pure
weight~\(2j\) to weights \(\ge 2j+1\) and hence vanishes by strictness.
Since \(H_c^{\mathrm{odd}}(U_{\mathrm{out}})=0\), we obtain \(H_c^{2j+1}(U_S)\cong H_c^{2j+1}(Z_{\mathrm{in}})\), pure of weight~\(2j\)
and of depth~\(1\). Moreover, \(H_c^{2j}(U_S)\) is an extension of
\(H_c^{2j}(Z_{\mathrm{in}})\) by \(H_c^{2j}(U_{\mathrm{out}})\). Thus
all weights in \(H_c^k(U_S)\) are at least \(k-1\), so depths
\(p\ge 2\) vanish for \(U_S\).

Summing the dual depth-\(1\) contributions with the chain shifts gives
\(\mathcal C\). Indeed, copies active at \(0\) have total chain weight
\(p_0\prod_{i=1}^r\Lambda_i\), and a gap with active endpoints
\(i,j\) has weight \(W_{ij}\). Copies with \(F\) inactive contribute
\(t^{q-1}\mathcal C\). The full factor \([q]\) includes those with the divisor
active, of weight \([q-1]\).

\emph{Step 2. The disjoint divisor.}
Suppose \(F\) is active, so \(q\ge2\) and \(U=U_S\setminus F\).
Since \(F\subset U_S\) is closed, \(H^{\mathrm{odd}}(F)=0\), and
weight~\(2j\) is the only possible weight of \(H^{2j}(F)\),
the compactly supported cohomology sequence for
\(F\subset U_S\) breaks up into exact sequences
\[
  0\longrightarrow H_c^{2j}(U_S\setminus F)
   \longrightarrow H_c^{2j}(U_S)
   \xrightarrow{\;\rho_{S,j}\;} H^{2j}(F)
   \longrightarrow H_c^{2j+1}(U_S\setminus F)
   \longrightarrow H_c^{2j+1}(U_S)
   \longrightarrow 0.
\]
By strictness, \(\rho_{S,j}\) vanishes on
\(\Gr_{2j-1}^W H_c^{2j}(U_S)\). Thus \(H_c^{2j}(U_S\setminus F)\) has the same weight-\((2j-1)\)
piece as \(H_c^{2j}(U_S)\) and no weights \(\le 2j-2\).
Moreover, \(H_c^{2j+1}(U_S\setminus F)\) is an extension of \(H_c^{2j+1}(U_S)\) by
\(\coker(\rho_{S,j})\), both pure of weight~\(2j\) and of depth~\(1\).
Hence depths \(p\ge 2\) still vanish,
and each copy with \(F\) active adds exactly
\(t^{B_b}\sum_{j\ge 0}\dim\coker(\rho_{S,j})\,t^{N-j}\) to depth~\(1\).
The common terms have weight
\(t^{q-1}+[q-1]=[q]\) in the \(F\)-coordinate.

Since \(H^{\mathrm{odd}}(\widetilde{Y})=0\) and
\(H^{\mathrm{odd}}(Q_k)=0\) for each intersection \(Q_k\), Mayer--Vietoris gives
an injection \(H^{2j}(Z_S)\hookrightarrow\bigoplus_{i\in S}H^{2j}(V_i)\).
The exact sequence for compact supports now gives
\(\operatorname{im}(H_c^{2j}(U_S)\to H^{2j}(\widetilde{Y}))
=\ker\bigl(H^{2j}(\widetilde{Y})\xrightarrow{\res_S}\bigoplus_{i\in S}H^{2j}(V_i)\bigr)\)
and hence \(\operatorname{im}(\rho_{S,j})=\res_F(\ker\res_S)\).
Using Lemma~\ref{lem:supp-divisors}(3), write
\(H^{2j}(\widetilde{Y})=H^{2j}(\widetilde{Y})_{\mathrm{no\text{-}F}}\oplus W_F\),
where \(W_F:=\bigoplus_{k=1}^{m+\ell-1}\iota_{F,*}(\eta^{k-1}\pi_F^*H^{2j-2k}(B))\).
The subspace \(W_F\) restricts to~\(0\) on every \(V_i\) and maps onto
\(\bigoplus_{k=1}^{m+\ell-1}\eta^k\pi_F^*H^{2j-2k}(B)\subset H^{2j}(F)\)
because \(F|_F=-d\eta\). Thus \(\coker(\rho_{S,j})=0\) for \(j\ge n\),
since \(H^{2j}(B)=H^{2j}(\PP^{n-1})=0\). For \(0\le j\le n-1\),
the space \(H^{2j}(B)=\QQ\cdot h^j\) is \(1\)-dimensional, so \(\dim\coker(\rho_{S,j})\in\{0,1\}\).
The dimension equals~\(1\) if and only if the component of restriction
along the base \(B\), denoted by \(\mathrm{tr}_F\), vanishes on
\(\ker(\res_S|_{H^{2j}(\widetilde{Y})_{\mathrm{no\text{-}F}}})\).

Fix \(0\le j\le n-1\). Since \(j\le n-1\le m\),
\hyperlink{theorem.4.5}{Lemma~4.5} and
\hyperlink{theorem.5.7}{Proposition~5.7} of the main paper give
\(H^{2j}(K)=H^{2j}(D_0)=\QQ[s,h]_j\). Also, \(H^{2j-2k}(Q)\) for \(k\ge 1\)
identifies with \(\QQ[s,h]_{j-k}\) because \(j-k<m\).
Thus every \(\omega\in H^{2j}(\widetilde{Y})_{\mathrm{no\text{-}F}}\) has a unique expansion
\(\omega=\pi^*p(s,h)+\sum_{i=1}^r\sum_{k=1}^\ell V_i X^{k-1}\tau_{i,k}(s,h)\)
with \(p\in\QQ[s,h]_j\) and \(\tau_{i,k}\in\QQ[s,h]_{j-k}\). Since
\(s|_B=\zeta:=h/d\) and \(V_i|_F=0\) for \(i\ge 1\), its \(B\)-trace is
\(\mathrm{tr}_F(\omega)=p(\zeta,h)\).

Put \(\widehat{R}:=\QQ[s,h]\) and \(\widehat{B}:=\widehat{R}[x]/(x^\ell)\). Use the lifted target spaces
\(\widehat{H}^{2j}(D):=H^{2j}(D)\),
\(\widehat{H}^{2j}(V_i):=\widehat{B}_j\oplus\widehat{B}_{j-1}\xi_i\)
for \(1\le i\le r-1\), and
\(\widehat{H}^{2j}(V_r):=\bigoplus_{k=0}^{\min(j,\ell)}\widehat{R}_{j-k}w^k\).
To recover \(H^{2j}(V_i)\) for \(1\le i\le r\), quotient
\(\widehat{H}^{2j}(V_i)\) by the relation given by \(\Psi_m(s,h)\) in the
\(\widehat{R}_j\)-summand. This affects only \(j=m\),
equivalently \(\ell=2,j=n-1\). On \(D\),
Lemma~\ref{lem:supp-divisors}(2) defines the lifted restriction to \(Q_0\)
by
\[
 \pi_D^*p+\sum_{k=1}^{\ell-1}j_*(x^{k-1}\pi_{Q_0}^*\tau_k)
 \longmapsto p+(h-dx)\sum_{k=1}^{\ell-1}x^{k-1}\tau_k
 \quad\text{in }\widehat B_j.
\]
Here \(j_*\) is the pushforward along the inclusion in that lemma.
The representatives are unique in these degrees, and the
formula retains the coefficient of \(\Psi_m\) before reduction.
Let \(\widehat{\mathcal{C}}_j\) consist of tuples
\(\widehat{c}=(\widehat{c}_0,\dots,\widehat{c}_r)\) satisfying
\(\widehat{c}_i|_{Q_i}=\widehat{c}_{i+1}|_{Q_i}\) in \(\widehat{B}_j\)
for \(0\le i\le r-1\), where \(\widehat{c}_r|_{Q_{r-1}}\)
sends \(w\mapsto x\) and \(w^\ell\mapsto 0\).

We use Lemma~\ref{lem:supp-divisors}(1)--(2) and the telescoping identity
\(V_1 X^{\ell-1}|_D=\frac{h^\ell}{d^{\ell-1}}\pi_D^*(1)-\sum_{k=1}^{\ell-1}\frac{h^{\ell-k}}{d^{\ell-k}}j_*(x^{k-1})\).
To verify the latter, apply \(\pi_{D,*}\) and restrict to \(Q_0\) using
\(V_1|_{Q_0}=h-dx\). The formulas for \(\omega|_{V_i}\) define a lifted restriction
\(\widehat{\res}\colon H^{2j}(\widetilde{Y})_{\mathrm{no\text{-}F}}\to\widehat{\mathcal{C}}_j\).
To see that \(\widehat{\res}\) is an isomorphism, suppose
\(\widehat{\res}(\omega)=0\). In descending order
\(k=\min(j,\ell),\dots,1\), compare the coefficients of \(\xi_i x^{k-1}\) on
\(V_i\) for \(1\le i\le r-1\) and of \(w^k\) on \(V_r\).
By Lemma~\ref{lem:supp-divisors}(1) the system at each step is
\((-A_r)(\tau_{1,k},\dots,\tau_{r,k})^{\mathsf T}=0\), where \(-A_r\) is
the \(r\times r\) negative Cartan matrix of the path.
Since \(\det(-A_r)=(-1)^r d\ne 0\), we obtain
\(\tau_{i,k}=0\) for all \(i,k\). Then \(\widehat{c}_0=\pi_D^*p=0\)
implies \(p=0\). With \(a_k:=\dim\widehat{R}_{j-k}\), both
\(H^{2j}(\widetilde{Y})_{\mathrm{no\text{-}F}}\) and
\(\widehat{\mathcal{C}}_j\) have dimension
\(a_0+r\sum_{k=1}^\ell a_k\). Thus \(\widehat{\res}\) is an isomorphism.

Two evaluations of \(\widehat{c}=\widehat{\res}(\omega)\) recover the trace.
Evaluating \(\widehat{c}_r\in\widehat{H}^{2j}(V_r)\) at
\(s=w=\zeta=h/d\) (denoted by \(\widehat{\ev}_{\mathrm{term}}\)) annihilates
\(V_{r-1}|_{V_r}=w+(d-1)s-h\) and \(V_r|_{V_r}=-2w+(2-d)s+h\). Thus
\(\widehat{\ev}_{\mathrm{term}}(\widehat{c}_r)=p(\zeta,h)=\mathrm{tr}_F(\omega)\)
for all \(0\le j\le n-1\). For \(j<\ell\), we can also evaluate
\(\widehat{c}_i|_{Q_i}\in\widehat{B}_j\) at \(s=x=\zeta\), since
\(x^\ell\) cannot occur in degree \(j<\ell\). This evaluation annihilates
\(V_{i+1}|_{Q_i}=\alpha_i\) and \(V_i|_{Q_i}=(i+1)s-h+(d-i-1)x\), so
\(\widehat{\ev}_{\mathrm{edge}}(\widehat{c}_i|_{Q_i})=p(\zeta,h)=\mathrm{tr}_F(\omega)\).

The condition \(q\ge 2\) implies \(u_0=\min(n,\ell)\le m\).
Indeed, for \(\ell\ge 3\) we have \(m=n+\ell-3\ge n\ge u_0\), whereas for \(\ell=2\) the inequality \(n+1=dq\ge 4\)
gives \(n\ge 3\) and \(m=n-1\ge 2=u_0\). We compute
\(\dim\coker(\rho_{S,j})\) in three ranges of \(j\in\{0,\dots,n-1\}\).
\begin{enumerate}[label=(\roman*)]
\item \emph{\(0\le j<u_0\).} Since \(j<\ell\) and \(j<m\), we have
\(\widehat{H}^{2j}(V_i)=H^{2j}(V_i)\). If \(S\ne\varnothing\), choose
\(i\in S\) and an incident edge \(Q_{i'}\subset V_i\). For
\(\omega\in\ker\res_S\) we have \(\widehat{c}_i|_{Q_{i'}}=0\). Thus
\(\mathrm{tr}_F(\omega)=\widehat{\ev}_{\mathrm{edge}}(\widehat{c}_i|_{Q_{i'}})=0\)
and \(\dim\coker(\rho_{S,j})=1\). If \(S=\varnothing\), the class \(\pi^*(h^j)\)
has trace \(h^j\ne 0\), so \(\dim\coker(\rho_{\varnothing,j})=0\).
\item \emph{\(\ell\le j<\min(n,m)\) (possible only for \(\ell<n\)).}
Again \(j<m\), so \(\widehat{H}^{2j}(V_i)=H^{2j}(V_i)\).
If \(r\in S\), then \(\omega\in\ker\res_S\) implies \(\widehat{c}_r=0\). Consequently
\(\mathrm{tr}_F(\omega)=\widehat{\ev}_{\mathrm{term}}(\widehat{c}_r)=0\)
and \(\dim\coker(\rho_{S,j})=1\). If \(r\notin S\), consider
the class \(\omega_0:=X^\ell h^{j-\ell}\in H^{2j}(\widetilde{Y})\).
The strict transforms \(X_1,\dots,X_\ell\) of \(\{y_1=0\},\dots,\{y_\ell=0\}\)
all have cohomology class~\(X\).
No cone in the fan of \hyperlink{theorem.4.4}{Proposition~4.4} of the
main paper contains \(\{v_0,e_1,\dots,e_\ell\}\), so
\(V_0\cap X_1\cap\cdots\cap X_\ell=\varnothing\) and \(X^\ell|_{V_0}=0\).
Likewise, \(X^\ell|_{V_i}=x^\ell=0\) for \(1\le i\le r-1\). By
Lemma~\ref{lem:supp-divisors}(1),
\(\omega_0|_F=(\eta+\zeta)^\ell h^{j-\ell}\equiv d^{-\ell}h^j\pmod{\eta H^{2j-2}(F)}\),
so projecting \(\omega_0\) away from \(W_F\) gives a class in \(\ker\res_S\)
with nonzero \(B\)-trace. Hence \(\dim\coker(\rho_{S,j})=0\).
\item \emph{Boundary case \(\ell=2\), \(q\ge 2\), \(j=n-1=m\) (so
\(n\ge 3,m\ge 2\)).} If \(0\notin S\), then
\(\pi^*\Psi_m(s,h)\in\ker\res_S\) because the relation \(\Psi_m=0\) in \(H^{2m}(Q)\)
pulls back to every component \(V_1,\dots,V_r\).
The \(B\)-trace is
\(\Psi_m(\zeta,h)=d^{-m}h^m(1-(-L)^{m+1})/(1+L)\ne 0\) since \(L=ad\ge 4\).
Thus \(\dim\coker(\rho_{S,m})=0\). If \(r\notin S\), the class
\(\omega_0=X^2 h^{n-3}\) from~(ii) again gives \(\dim\coker(\rho_{S,m})=0\).

Suppose now that \(0,r\in S\). For \(\omega\in H^{2m}(\widetilde{Y})_{\mathrm{no\text{-}F}}\)
with \(\widehat{c}=\widehat{\res}(\omega)\in\widehat{\mathcal{C}}_m\),
the restrictions \(\omega|_{V_i}\) vanish in \(H^{2m}(V_i)\) at all active vertices
if and only if \(\widehat{c}_0=0\) (put \(\kappa_0:=0\)) and
\(\widehat{c}_i=\kappa_i\Psi_m(s,h)\) for some scalar \(\kappa_i\in\QQ\)
at each \(i\in S\setminus\{0\}\). In this case
\(\mathrm{tr}_F(\omega)=\widehat{\ev}_{\mathrm{term}}(\widehat{c}_r)=\kappa_r\Psi_m(\zeta,h)\),
which is nonzero if and only if \(\kappa_r\ne 0\). For adjacent vertices
\(i,i+1\in S\), compatibility on \(Q_i\) forces
\(\kappa_i=\kappa_{i+1}\). On a maximal gap
\(I=[a_I,b_I]\subseteq\{1,\dots,r-1\}\setminus S\) of inactive vertices, write
\(\widehat{c}_i=u_i+v_i\xi_i\) for \(i\in I\). Matching the restrictions along \(I\) gives
\[
  (\kappa_{b_I+1}-\kappa_{a_I-1})\Psi_m(s,h)
  =\sum_{i\in I}v_i\alpha_i\in\sum_{i\in I}\alpha_i\widehat{B}_{m-1}
  \qquad\text{in }\widehat{B}_m=\bigl(\QQ[s,h,x]/(x^2)\bigr)_m.
\]
If \(|I|=1\), say \(I=\{i\}\), then \(\Psi_m\notin\alpha_i\widehat{B}_{m-1}\).
Indeed, otherwise setting \(x=0\) would give \((h-is)\mid\Psi_m(s,h)\) in
\(\QQ[s,h]\), whereas
\(\Psi_m(s,is)=s^m(1-(-ai)^{m+1})/(1+ai)\ne 0\) since \(ai\ge 2\). Thus
\(\kappa_{i+1}=\kappa_{i-1}\). If the path with active set \(S\) has no two
consecutive inactive interior vertices, these equalities propagate from \(0\) to \(r\).
Hence \(\kappa_i=0\) for every \(i\in S\), so \(\mathrm{tr}_F\) vanishes on
\(\ker\res_S\) and \(\dim\coker(\rho_{S,m})=1\).
Conversely, suppose some gap \(I\) has \(|I|\ge 2\), and choose
adjacent indices \(i_0,i_0+1\in I\). In
\(\widehat{B}=\QQ[s,h,x]/(x^2)\) we have \(\alpha_{i_0}-\alpha_{i_0+1}=s-x\) and
\((d-i_0-1)\alpha_{i_0}-(d-i_0)\alpha_{i_0+1}=ds-h\), whence
\((\alpha_{i_0},\alpha_{i_0+1})\widehat{B}=(s-x,h-dx)\widehat{B}\).
This ideal contains every homogeneous polynomial of degree \(m\ge 2\) in
\((s,h)\) because \(s\equiv x\), \(h\equiv dx\), and \(x^2=0\) modulo the ideal.
Write \(\Psi_m=v_{i_0}\alpha_{i_0}+v_{i_0+1}\alpha_{i_0+1}\) in
\(\widehat{B}_m\). Define a compatible tuple \(\widehat{c}\in\widehat{\mathcal{C}}_m\)
by \(\widehat{c}_i:=0\) for \(i<i_0\),
\(\widehat{c}_{i_0}:=v_{i_0}\xi_{i_0}\),
\(\widehat{c}_{i_0+1}:=v_{i_0}\alpha_{i_0}+v_{i_0+1}\xi_{i_0+1}\), and
\(\widehat{c}_i:=\Psi_m\) for \(i>i_0+1\). It lifts under \(\widehat{\res}^{-1}\)
to a class \(\omega\in\ker\res_S\) with \(\kappa_r=1\). Thus
\(\mathrm{tr}_F(\omega)=\Psi_m(\zeta,h)\ne 0\) and
\(\dim\coker(\rho_{S,m})=0\).
\end{enumerate}

Sum \(t^{B_b}\sum_{j=0}^{n-1}\dim\coker(\rho_{S,j})\,t^{N-j}\) over
all copies with \(F\) active. The factor \([q-1]\) accounts for the
\(F\)-coordinate. The chain weights are
\(\Lambda_*-Z_*\) for \(S\ne\varnothing\), \(C_{\mathrm{last}}\) for
\(r\in S\), and \(\Pi=p_0 p_r J_{r-1}\) for \(0,r\in S\) with no two
consecutive inactive interior vertices. The sum is \(\mathcal{F}(t)\),
proving~(1)--(2).

By the carrier Euler identity
(\hyperlink{theorem.5.2}{Proposition~5.2(1)} of the main paper) and
vanishing of \(\mathcal{B}_{f,p}\) for \(p\ge 2\),
\(\mathcal{B}_{f,0}=\mathcal{B}_{f,1}+[q]\Lambda_*\HS(Y)\). Since
\(\Lambda_0=[A]\), the off-diagonal terms
\([q]g t^{m+1}p_0(\prod_{i=1}^r\Lambda_i)(u+v)\) of \(\mathcal{B}_{f,1}\)
and \(-[q]g t^{m+1}[A-1](\prod_{i=1}^r\Lambda_i)(u+v)\) of
\([q]\Lambda_*\HS(Y)\) cancel. Thus \(\mathcal{B}_{f,0}\) is
purely diagonal, proving~(3).
\end{proof}

\begin{proposition}[Point-blowup law and strict resolution dependence of \(R_-\)]
\label{prop:supp-blowup}
Let \(f\colon\widetilde{Y}\to Y\) be the designated resolution. Choose any
point \(p\in F\) and put \(f':=f\circ\sigma\colon\Bl_p(\widetilde{Y})\to Y\).
Then \(f'\) is a projective complete exceptional-SNC resolution.
Its new exceptional divisor \(E_{\mathrm{new}}\cong\PP^{N-1}\) has log
discrepancy \(\lambda_{\mathrm{new}}=q+N-1\ge 4\)
(\(\delta_{\mathrm{new}}=q+N-2\ge 3\)). The homology vanishes in depths \(p\ge 2\), and
\[
  \mathcal{B}_{f',1}=[\lambda_{\mathrm{new}}]\mathcal{B}_{f,1}
    +[\delta_{\mathrm{new}}]t^{\delta_F+N}(\Lambda_*-Z_*),
  \qquad
  R_-(f')=(q+N-1)R_-(f)+(q+N-2)\Bigl(\prod_{i=0}^{r}\lambda_i-1\Bigr)>R_-(f).
\]
\end{proposition}

\begin{proof}
Since \(p\in F\) lies on none of the \(V_i\), we have \(\delta_{\mathrm{new}}=\delta_F+N-1\).
Fix a copy before the blowup and let \(U\) be its complement.
By the preceding proof, contributions to \(H_c^{2j+1}(U)\)
come only from short gaps (\(j\le m\)), long gaps (\(j<u_0\le m\)),
or cokernels of restriction to the disjoint divisor (\(j\le n-1\le m\)).
In each case \(j\le m<N-1=2m+1\), so \(H_c^{2N-1}(U)=0\).

If both \(E_{\mathrm{new}}\) and \(F\) are inactive, the new
complement is \(\Bl_p U\), adding only Tate classes of depth zero.
If \(E_{\mathrm{new}}\) is inactive and \(F\) is active, the old open
complement gains the closed stratum
\(E_{\mathrm{new}}\setminus\widetilde F\cong\AAsp^{N-1}\), where
\(\widetilde F\) is the strict transform. Its compactly supported
class in degree \(2N-2\) survives by the preceding vanishing
and has depth zero.

Suppose \(E_{\mathrm{new}}\) is active. If \(F\) is active, the
complement is unchanged. Otherwise it becomes \(U\setminus\{p\}\).
In this latter case the cokernel
of \(H_c^0(U)\to H^0(\{p\})\) contributes one class of weight zero to \(H_c^1\)
precisely when \(U\) is noncompact, equivalently when \(S\ne\varnothing\).
The dual term \(t^N\) acquires the factors \(t^{\delta_F}\),
\(\Lambda_*-Z_*\), and \([\delta_{\mathrm{new}}]\). The original depth-one
terms acquire the factor \([\lambda_{\mathrm{new}}]\), giving both formulas.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Ranks on the designated seed resolution, its product with
\(\PP^{A-1}\), and its blowup at a point of the disjoint divisor.
Equality of the product rank with \(R_-^{\min}\) is proved in the main paper
only in the case \((1,3,2,2)\).}
\label{tab:supp-ranks}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccccccrrr@{}}
\toprule
\((n,\ell,a,d)\) & Exponents & \((m,c)\) & \((A,q)\) & \(g\) & Min.\ dim & Neg.\ entry & Seed \(R_-\) & Prod.\ \(R_-\) & Blowup \(R_-\)\\
\midrule
\((1,3,2,2)\) & \((2,4^3)\) & \((1,-1)\) & \((1,2)\) & \(13\) & \(4\) (nonneg.) & none & \(1\) & \(1\) & \(9\)\\
\((1,4,2,2)\) & \((2,4^4)\) & \((2,-1)\) & \((2,3)\) & \(97\) & \(7\) (\(\PP^1\)) & \(-97\) & \(1{,}756\) & \(3{,}512\) & \(14{,}083\)\\
\((2,3,2,5)\) & \((2^2,10^3)\) & \((2,0)\) & \((3,1)\) & \(341\) & \(8\) (\(\PP^2\)) & \(-341\) & \(110{,}972\) & \(332{,}916\) & \(667{,}042\)\\
\((3,3,4,2)\) & \((4^3,8^3)\) & \((3,-1)\) & \((1,3)\) & \(5{,}889\) & \(8\) (nonneg.) & none & \(6\) & \(6\) & \(69\)\\
\((2,2,2,3)\) & \((2^2,6^2)\) & \((1,0)\) & \((2,1)\) & \(9\) & \(5\) (\(\PP^1\)) & \(-9\) & \(74\) & \(148\) & \(317\)\\
\((3,2,3,2)\) & \((3^3,6^2)\) & \((2,0)\) & \((2,2)\) & \(136\) & \(7\) (\(\PP^1\)) & \(-136\) & \(1{,}095\) & \(2{,}190\) & \(7{,}683\)\\
\((3,2,2,2)\) & \((2^3,4^2)\) & \((2,1)\) & \((4,2)\) & \(17\) & \(9\) (\(\PP^3\)) & \(-17\) & \(640\) & \(2{,}560\) & \(4{,}546\)\\
\bottomrule
\end{tabular}
\end{table}

\section{Scope of the arithmetic checks}
\label{sec:supp-diag}

The seven modules of \texttt{verify\_bp\_dais\_mixed.py} use exact
integer and rational arithmetic from the Python standard library.
From the directory containing the script, the command
\begin{verbatim}
python3 -B -O verify_bp_dais_mixed.py --write-report verification_report.json
\end{verbatim}
writes a deterministic JSON report with \texttt{status} equal to
\texttt{PASS} and \texttt{diff} equal to zero. It also prints
\texttt{PASS DIFF=0} to standard error.
Table~\ref{tab:supp-diag} lists the checks. All computations assume
transversality and the stated geometry of the resolution. Module~5
computes Table~\ref{tab:supp-ranks} by summing over supports, using
Theorem~\ref{thm:supp-main-gysin} and Proposition~\ref{prop:supp-blowup}.
For each blown-up model it checks each allowed active subset of
\(V_0,\ldots,V_r,F,E_{\mathrm{new}}\) once. Module~7 counts
copies directly in the three cases of
\hyperlink{theorem.5.7}{Proposition~5.7} of the main paper.

\begin{table}[htbp]
\centering
\caption{Finite arithmetic checks in the seven modules of \texttt{verify\_bp\_dais\_mixed.py}.}
\label{tab:supp-diag}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{6.8cm}>{\raggedright\arraybackslash}p{6.8cm}@{}}
\toprule
Module & Exact computation checked & Finite coverage\\
\midrule
1 & Weighted log-stack numerator, cone catalog, HS baseline, comparison 12-fold; cyclotomic multiplicity test vs.\ exact division and \(\mathscr{T}\)-convolution & 4 weighted cones, 42 two-block cross-checks (\(\text{diff}=0\)), 80 seeded trials (seed \(61128\)), double-pole \(\epsilon_2=2\) test, inner-sector odd-sign test\\
2 & SNC telescoping, Batyrev coset sum, sparse diagonal poles \(\mathscr{C}_e\), clearing factors, extreme-band mass, \(8g\) floor, thresholds & 769 two-weight tuples (\(1\le n\le 10, 2\le\ell\le 7\)), 2,063 residues, 46 divisions, 52 band sums, \(8g\) test on 739 with \(A\ge 2\), \(m\le 20\) search\\
3 & Short-gap and long-gap Hilbert series via fraction-free elimination & 91 tuples, 357 short + 844 long gaps, 10,154 matrices\\
4 & Global restriction matrices, \(F\)-trace, Cartan inverse, pushforwards & 22 tuples, 2,584 support/degree checks, 127 horizontal kernels\\
5 & All-copy Gysin carriers, Euler identities, point blowups, three bounds & 260 tuples, 16,080 support sums, 144 joint support checks across 7 blown-up models, 7 rank rows\\
6 & Exact Bareiss determinants of Vandermonde maximal minors & \(4\le n+\ell\le 9\), 155 maximal minors\\
7 & Failure of persistence for the \(p_g(Z)=0\) surface \((2^5)\), clearing factors for \(p_g>0\), \(A=1\), curve dominance, three direct copy counts & 5 \(p_g>0\) models \(\times\) 5 factors (incl.\ \(C_1,C_2,\text{K3}\)), 3 \(A=1\) models, 210 \((m,A)\) pairs (\(1\le m\le 15,2\le A\le 15\)), \(4,8,18\) copies giving ranks \(1,148,3{,}512\) after products\\
\bottomrule
\end{tabular}
\end{table}

\end{document}